\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=161mm,height=239mm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Representing subspaces by subsequences of one unconditional basis},
  pdfauthor={Samir Hamad},pdfsubject={Functional analysis}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks[2]
\title[Subspaces and subsequences of one basis]{Representing subspaces by subsequences of one unconditional basis}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 28, 2026}

\begin{document}
\raggedbottom

\begin{abstract}
We propose a construction of a separable non-Hilbertian real Banach
space $X$ with a normalized $1$-unconditional basis $(e_j)$ such that
every infinite-dimensional closed subspace of $X$ is isomorphic to
the closed linear span of a subsequence of $(e_j)$, with distortion
bounded independently of the subspace. This would give a negative
answer to a question of Oikhberg and Rosendal. The argument rests
on a uniform estimate for finite-dimensional graphs. The same
estimate implies that $X$ is determined by its finite-dimensional
subspaces in the sense of Johnson, Lindenstrauss and Schechtman.

Independently of the graph estimate, we show that $X$ is
asymptotically Hilbertian and has cotype $2$ and type $p$ for
every $1\le p<2$. It fails type $2$ and the weak Hilbert property.
Every normalized $K$-unconditional basic sequence in $X$ is,
up to permutation, $AK$-equivalent to a subsequence of $(e_j)$,
where $A$ is independent of the sequence and $K$. The linear
dependence on $K$ is optimal. The basis is unique up to permutation
and equivalence. Isomorphism of infinite-dimensional closed subspaces
of $X$ is Borel bireducible with the complete $K_\sigma$ equivalence
relation.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

Suppose that every closed subspace of a Banach space admits an
unconditional Schauder basis. Must the space be isomorphic to a
Hilbert space? Oikhberg and Rosendal \cite[p.~3]{OR} asked whether
the conclusion follows if all the subspace bases can be chosen
equivalent to subsequences of a single unconditional basis of the
ambient space. We work over the real field and propose the following
counterexample to both assertions. We write $[e_r:r\in A]$ for the
closed linear span of the indicated vectors.

\begin{mainthm}
There exist a separable real Banach space $X$ not isomorphic to a
Hilbert space, a normalized $1$-unconditional basis $(e_r)$ of $X$
and a constant $C<\infty$ such that for every infinite-dimensional
closed subspace $Y\subset X$ there are a set $A\subset\mathbb N$
and an isomorphism
\[
 T:Y\longrightarrow [e_r:r\in A],\qquad \|T\|\,\|T^{-1}\|\le C .
\]
\end{mainthm}

The range is complemented by a projection of norm one. The assertion
concerns an isomorphic copy of $Y$ and gives no projection onto
$Y$ itself. Pulling back the coordinates in increasing order gives
the basis required in the question of Oikhberg and Rosendal. In
finite dimension equivalence to a finite subsequence is automatic,
with a possibly dimension-dependent constant.

For a basic sequence $(u_j)$ we use the sign convention for the
unconditional constant. Thus the constant is at most $K$ if
\[
 \left\|\sum_j\varepsilon_j a_j u_j\right\|
 \le K\left\|\sum_j a_j u_j\right\|
 \qquad(\varepsilon_j\in\{-1,1\})
\]
for every finitely supported scalar sequence $(a_j)$. Two basic
sequences are $D$-equivalent if the norms of the two sums with
the same coefficients bound each other up to the factor $D$.

\subsection{Earlier results}
The operator space result that motivated the question of Oikhberg
and Rosendal includes a polynomial estimate for completely
unconditional basic sequences \cite[Theorem~1.3]{OR}. Our
Theorem~\ref{seq:classification} gives a linear equivalence bound
for unconditional basic sequences in a class of real Banach spaces.
Johnson and Szankowski \cite[Theorem~4.1]{JS} constructed a separable
non-Hilbertian space that is complementably universal for subspaces
of its quotients. The additional requirement that all subspaces have
unconditional bases is discussed in \cite[Remark~5.9]{OR}.

Johnson \cite[Example~2.2 and the subsequent remarks]{Johnson}
constructed a Banach space containing no copy of $\ell_2$ in which
every subspace of every quotient has a Schauder basis. By a theorem
of Komorowski and Tomczak-Jaegermann \cite{KT,KTerr}, every infinite-dimensional
Banach space containing no copy of $\ell_2$ has a subspace without an
unconditional basis. Consequently a counterexample to the question
above must be $\ell_2$-saturated, meaning that each of its
infinite-dimensional subspaces contains a copy of $\ell_2$.

If $X$ is non-Hilbertian, then $\ell_2(X)$ has a subspace without
local unconditional structure \cite[Corollary~4.5 and Remark~4.6]{KT2}.
We use local unconditional structure in the sense of uniform
factorization of finite-dimensional inclusions through finite-dimensional
spaces with a $1$-unconditional basis. Thus one cannot repeat a
fixed non-Hilbertian space infinitely often in the sum. Our construction
instead uses finite-dimensional blocks of increasing Euclidean
distortion, with tails increasingly close to Euclidean space in any
fixed dimension.

A precedent for the sequence assertion is the universality
observation of Casazza and Kalton following \cite[Theorem~4.3]{CK}.
They constructed a basis in an Orlicz space which represents all
normalized unconditional basic sequences in that space by
subsequences. Their Theorem~4.4 treats mutual embeddability under
an unconditional basis hypothesis.
Casazza and Kalton \cite[Theorem~4.5]{CK} constructed a non-Hilbertian
Orlicz sequence space in which a closed subspace with an unconditional
finite-dimensional decomposition into uniformly Hilbertian blocks
admits an unconditional basis obtained by choosing bases in the blocks.
Here the Euclidean distances of the coordinate blocks are unbounded.
We use the quadratic form contributed by the tail of a subspace
to construct bases after adjoining finite-dimensional Hilbert spaces.

\subsection{Further conclusions}
The space has cotype $2$ and type $p$ for all $1\le p<2$, fails
type $2$ and is asymptotically Hilbertian without being a weak
Hilbert space. For the sums in Section~\ref{sec:geometry},
Theorem~\ref{op:off} gives the estimate
\[
           \gamma_2(T-\textstyle\bigoplus_i T_{ii})\le C\|T\|,
\]
where $\gamma_2$ is the Hilbert space factorization norm. This
reduces embeddability and isomorphism to tests on individual blocks.
Under the graph estimate we also obtain continuum many pairwise
incomparable examples for the basis question and for Conjecture~7.3
of Johnson, Lindenstrauss and Schechtman \cite{JLS}.

\subsection{The finite-dimensional problem}
Write $|x|$ for the Euclidean norm and $x^*$ for the decreasing
rearrangement of the moduli of the coordinates of $x$. Put
\[
 \sigma_k(x)=\inf_{\#\supp y\le k}|x-y|
             =\left(\sum_{i>k}(x_i^*)^2\right)^{1/2}.
\]
For a self-adjoint matrix $A$ put $A[x]=\langle Ax,x\rangle$.
For a matrix $Z$ with columns $z_j$ put
$A[Z]=\tr(Z^*AZ)=\sum_j A[z_j]$. We use $\|A\|$ for the Euclidean
operator norm and $\|A\|_{\HS}$ for the Hilbert--Schmidt norm.

Fix an integer $H>1$. Given $L\ge1$ and integers
$1\le k_0<\cdots<k_{L-1}$, define on any finite coordinate space
\begin{equation}\label{basicgauge}
 \rho(x)^2=|x|^2+\sum_{s=0}^{L-1} H^s \sigma_{k_s}(x)^2,
 \qquad
 \rho_b(x)^2=\rho(x)^2+H^b|x|^2\quad(0\le b\le L).
\end{equation}
We call these functions gauges. We compare them directly, without
assuming the triangle inequality. The gauges used in the construction
of $X$ are uniformly equivalent to norms by Lemma~\ref{smooth}.
For direct sums we take the square root of the sum of squares.
An isomorphism between spaces equipped with gauges is a linear
bijection for which both gauge ratios are bounded. The sign
constant is defined by the same inequality as for norms.

\begin{theorem}[Uniform estimate for graphs]\label{graph}
There are an integer $H>1$ and a constant $C<\infty$ with the
following property. For every $L$ one can choose arbitrarily
separated integers $k_0,\ldots,k_{L-1}$ such that, for every $n$
and every positive contraction $D$ on $\mathbb R^n$, the gauge
\begin{equation}\label{eq:graphgauge}
                 N(x)^2=\rho(x)^2+H^L D[x]
\end{equation}
has the following stabilization. For some finite $r\ge0$ the space
$(\mathbb R^n,N)\oplus_2\ell_2^r$ admits a basis with sign constant
at most $C$.
\end{theorem}

With $H,C$ fixed the quantifiers are
\[
 \forall L\ \forall b_0\ \exists k_0\ge b_0\
 \cdots\ \forall b_{L-1}\ \exists k_{L-1}\ge b_{L-1}\
 \forall n\ \forall D\ \exists r\ \exists\text{ a basis}.
\]
Each $b_t$ is an arbitrary positive integer, allowed to depend on
earlier choices. The $k_t$ are strictly increasing. The term
\emph{graph} refers to the map $x\mapsto (x,H^{L/2}D^{1/2}x)$.
For $D=0$ the coordinate basis already works. For a general $D$,
diagonalizing $D$ may turn a coordinate vector into a vector with
large tails at many of the indices $k_s$.

\subsection{Plan of the proof}
Following the study of subspaces and quotients of sums of
finite-dimensional spaces by Johnson and Zippin \cite{JZ} and
Johnson \cite[Section~2]{Johnson}, we start with an $\ell_2$-sum
$X^0$ of symmetric blocks. Lemma~\ref{split} decomposes a subspace
into finite-dimensional quotients. In the $i$th quotient the
tail after block $i$ contributes an almost Euclidean norm.
Truncating its square at $H^{L_i}$ reduces the problem to
Theorem~\ref{graph}. Section~\ref{sec:sequences} adds diagonal
weights to obtain $X\subset X^0\oplus_2\ell_2$ and proves the
sequence assertion. Together these two steps give the Main Theorem.

For the proposed proof of Theorem~\ref{graph}, write
$\mathcal G=(\mathbb R^n,N)$. The three isomorphisms we need are
\[
\begin{aligned}
 \mathcal G &\simeq (V,G)\oplus_2\mathcal K,\\
 \mathcal K\oplus_2\ell_2^{r_{\rm ext}} &\simeq (U,N_U)\oplus_2\mathcal K',\\
 (V,G)\oplus_2(U,N_U)\oplus_2\ell_2^{r_0}
 &\simeq (V,N_{\rm can})\oplus_2(U,N_U)\oplus_2\ell_2^{r_0}.
\end{aligned}
\]
Here the gauges on $\mathcal K,\mathcal K'$, and the gauges
$N_{\rm can},N_U$, have coordinate sign constant one. The square
of $G$ differs from $N_{\rm can}^2$ by $\sum_t H^t K_t$, where
each $K_t$ acts on earlier coordinates.

For the first line Section~\ref{sec:local} replaces the scalar
recursion $Q_t=HQ_{t+1}(I+HQ_{t+1})^{-1}$, $Q_L=D$, by localized
matrices satisfying two energy inequalities and a trace bound.
Section~\ref{sec:carrier} constructs a complemented family of
columns with coefficient space $\mathcal K$. The estimate for the
successive projections onto their spans is used again on the
complement in Section~\ref{sec:estimates}. In \eqref{trajectory}
the error must be measured in the dimension at the \emph{start}
of the path, even if later dimensions are arbitrarily large.

Theorem~\ref{impulse:theorem} proves the last line by a discrete
change of variables and bounds both the dimension and the weight
of the required groups of $U$. Section~\ref{sec:allocation} compares
these bounds with the available coordinates of $\mathcal K$ to
prove the second line. Thus $r=r_0+r_{\rm ext}$ suffices.

\tableofcontents

\subsection*{Notation for the graph construction}
The following symbols retain their meaning in Sections~\ref{sec:local},
\ref{sec:carrier}, \ref{sec:estimates} and \ref{sec:allocation}.
Section~\ref{sec:impulses} uses separate notation for the discrete recursion.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l@{\qquad}p{.71\linewidth}@{}}
$k_t,\mathcal K_t$ & cut in the gauge and degree bound for the witnesses of $m_t$\\
$Q_t,T_t,W_t$ & energy form, transition operator and $W_t=I-T_t$\\
$M_t$ & Euler form $Q_t-H T_t Q_{t+1}T_t$ on sparse inputs\\
$A_t,a_t$ & low spectral projection of $Q_t$ and its rank\\
$B_t,E_t$ & new columns and accumulated synthesis matrix
$[T_tE_{t-1},B_t]$\\
$L_t,P_t,R_t$ & orthogonal projections onto the carrier space,
the retained part of its complement and the remaining space\\
$p_t,U_t$ & rank of $P_t$ and isometry from the first $p_t$
coordinates onto its range\\
$J$ & delay in the construction of $K_t$
\end{tabular}
\end{center}

\section{Reduction to finite-dimensional graphs}\label{sec:reduction}

For a normed space $Z$, let $c(Z)$ be the least $c\ge1$ such that
\[
 \|x+y\|^2+\|x-y\|^2\le 2c(\|x\|^2+\|y\|^2)\qquad(x,y\in Z).
\]
Replacing $x,y$ by $x+y,x-y$ gives the reverse inequality with
$c^{-1}$ in place of $c$. The quantity $c$ of an $\ell_2$-sum
is the supremum of its values on the summands.

\subsection{Symmetric block norms}

\begin{lemma}\label{smooth}
Fix $H,L$ and $0<\eta<1/4$. With sufficiently large successive
separations of the $k_s$, and for all sufficiently large $n$, there is
a symmetric norm on $\mathbb R^n$ satisfying
\[
 c_H\rho(x)\le \|x\|\le \rho(x),\qquad
 c((\mathbb R^n,\|\cdot\|))\le 1+C\eta ,
\]
where $c_H>0$ depends only on $H$ and $C$ is absolute. Its
Banach--Mazur distance from $\ell_2^n$ is at least
$c'_H H^{(L-1)/2}$.
\end{lemma}

\begin{proof}
For a positive weight $a$ put $|x|_a^2=\sum_{i=1}^n a_i(x_i^*)^2$.
The weight of $\rho$ is $w_i=1+\sum_{s:k_s<i}H^s$.
The ratio at each jump of $w$ is at most $1+H$.
Replace each jump by a finite sequence of smaller jumps of ratio at
most $1+\eta$, with the same product. The first takes place at the
original cut $k_s$ (between indices $k_s$ and $k_s+1$).
Make each successive cut at least twice as large as its predecessor,
including the transition to the first cut of the next sequence.
This is possible since the number of cuts needed per jump is bounded
in terms of $H,\eta$. Take $n$ greater than twice the last cut.
The resulting increasing weight $a$ satisfies
$w/(1+H)\le a\le w$.

Since $1/a$ is decreasing, $|f|_{1/a}$ is the maximum of Euclidean
norms with permuted weights. Define $\|x\|$ to be its dual norm.
Rearrangement and Cauchy--Schwarz give $\|x\|\le |x|_a$.
For the opposite estimate let $u=x^*$ and $f_i=\max_{j\ge i}a_j u_j$.
Then $f$ is decreasing and $\sum_i f_i u_i\ge |x|_a^2$.
For $l>i$ the positive increments of $a_l^2 u_l^2$ are bounded
by $(a_l^2-a_{l-1}^2)u_l^2$. Thus
\[
 |f|_{1/a}^2
 \le |x|_a^2+
 \sum_{j:\,a_j>a_{j-1}}(a_j^2-a_{j-1}^2)u_j^2\sum_{i<j}a_i^{-1}
 \le (1+C\eta)|x|_a^2 .
\]
Indeed, on $2^{-r-1}j\le i<2^{-r}j$ one has
$a_j/a_i\le (1+\eta)^{r+2}$. Summing gives
$\sum_{i<j}a_i^{-1}\le Cj/a_j$. For $j=k+1$ at a cut $k$,
the quantity $ja_j u_j^2$ is bounded by an absolute multiple of
$\sum_{k/2<i\le k}a_i u_i^2$, and these intervals are disjoint.
Testing the dual norm against $f/|f|_{1/a}$ proves the comparison.

To estimate $c$, observe that the union of two supports of size $k$
has size at most $2k$. Applying the parallelogram identity to the
two residual vectors gives
\[
 \sigma_{2k}(x+y)^2+\sigma_{2k}(x-y)^2
 \le 2\sigma_k(x)^2+2\sigma_k(y)^2 .
\]
Expand $|x|_a^2$ into its Euclidean part and the weighted tails at
the cuts. Moving every cut $k$ to $\lfloor k/2\rfloor$ increases
the weight at any one index by a factor at most $(1+\eta)^2$.
The preceding inequality and the dual norm comparison now give
the assertion about $c$.

Finally any quadratic form giving a Euclidean comparison to $\|\cdot\|$
can be averaged over all signed permutations without changing the
comparison bounds. The average is a scalar multiple of the identity.
For the Euclidean unit vector with all entries $n^{-1/2}$ at least
half the squared mass is beyond the last cut, whereas $\|e_1\|=1$.
This proves the distance estimate.
\end{proof}

\subsection{Lifting a finite-dimensional quotient subspace}

\begin{lemma}\label{liftquot}
Given $d\in\mathbb N$ and $\varepsilon>0$, there is a $\delta>0$
with the following property. Let $Z$ be a Banach space with $c(Z)\le1+\delta$,
let $F$ be a closed subspace of $Z$, and let $V\subset Z/F$ be a
subspace of dimension at most $d$.
Then $V$ is $(1+\varepsilon)$-isomorphic to a Euclidean space and
there is a linear lifting $S:V\to Z$ of the quotient map such that
\begin{align*}
 (1+\varepsilon)^{-1}(\|v\|^2+\|f\|^2)
 &\le\|Sv+f\|^2\\
 &\le(1+\varepsilon)(\|v\|^2+\|f\|^2)
 \qquad(v\in V,\ f\in F).
\end{align*}
\end{lemma}

\begin{proof}
Fix $d,\varepsilon$ and suppose there are counterexamples with
$c(Z_i)\to1$. Pass to a subsequence
with $\dim V_i=r\ge1$. Choose Auerbach bases $(v_{ij})_{j=1}^r$
and representatives $z_{ij}\in Z_i$ of norm at most $1+1/i$.
Write $v_i(a)=\sum_j a_j v_{ij}$ and $z_i(a)=\sum_j a_j z_{ij}$.
If the lifting $v_i(a)\mapsto z_i(a)$ violates either inequality,
pick a witness $a_i,f_i$ with $\|v_i(a_i)\|^2+\|f_i\|^2=1$.
Otherwise take $f_i=0$.

The functions
\[
 q_i(a)=\|v_i(a)\|,\qquad p_i(a,t)=\|z_i(a)+t f_i\|
\]
are uniformly Lipschitz on their fixed finite-dimensional domains.
Pass to locally uniform limits $q,p$. Both satisfy the parallelogram
identity, since the upper inequality passes to quotients by taking
almost minimal representatives. Also
\[
 \|a\|_\infty\le q(a)\le p(a,t),\qquad
 q(e_j)=p(e_j,0)=1.
\]
Thus $q$ is Euclidean, and $p$ is induced by a positive semidefinite
form by \cite{JN} applied modulo its kernel. The difference
$p(a,0)^2-q(a)^2$ is a positive semidefinite quadratic form with
zero diagonal, hence zero. Minimization in $t$ at zero now gives
\[
                 p(a,t)^2=q(a)^2+t^2p(0,1)^2 .
\]
Uniform convergence on the unit sphere gives the required Euclidean
comparison for $q_i$ eventually. The witnesses would then have
$\|a_i\|_\infty\le1$ and $p_i(a_i,1)^2=1+o(1)$, a contradiction.
\end{proof}

\subsection{Decomposing subspaces of a sum}

\begin{lemma}\label{split}
Let $G=(\bigoplus_i G_i)_2$ with finite-dimensional summands, and
$Z_i=(\bigoplus_{j>i}G_j)_2$. Let $\alpha_i>0$ satisfy
$\prod_i(1+\alpha_i)=P<\infty$. Assume $c(Z_i)\le1+\delta_i$,
where $\delta_i$ is given by Lemma~\ref{liftquot} for
$d=\max(1,\dim G_i)$ and $\varepsilon=\alpha_i$.
For a closed $Y\subset G$ put
$Y_i=Y\cap(G_i\oplus_2 Z_i)$. Then
\[
                 Y\simeq\Big(\bigoplus_i Y_i/Y_{i+1}\Big)_2
                 \quad\text{with distortion at most }P .
\]
Each quotient on the right is isometric to a subspace $U_i\subset G_i$
given the norm $(\|u\|^2+\|T_i u\|^2)^{1/2}$ for some linear
$T_i:U_i\to Z_i/Y_{i+1}$.
\end{lemma}

\begin{proof}
Let $U_i$ be the image of $Y_i$ in $G_i$. Set $T_i u=z+Y_{i+1}$
for $(u,z)\in Y_i$. Taking the infimum over $z$ gives the quotient
norm in the statement. Lift $T_i U_i$ by Lemma~\ref{liftquot} and
write $J_i u=(u,S_i T_i u)\in Y_i$. For the unique successive
decomposition $y=J_1u_1+\cdots+J_nu_n+y_{n+1}$, $y_{n+1}\in Y_{n+1}$,
that lemma gives by induction
\[
 P^{-1}\|y\|^2\le
 \sum_{i\le n}\big(\|u_i\|^2+\|T_i u_i\|^2\big)+\|y_{n+1}\|^2
 \le P\|y\|^2 .
\]
For finite sums the estimates with $y_{n+1}=0$ give a bounded
below synthesis operator on the $\ell_2$-sum of quotients.
For any $y$ its coefficients are square summable, so its series
converges. The difference lies in $\bigcap_iY_i=\{0\}$.
\end{proof}

If $G$ has infinitely many nonzero terms, it absorbs every separable
Hilbert space $E$ with distortion at most $10$. In each nonzero
$G_i$ fix a unit vector $v_i$ and a norming functional $f_i$.
The maps $x\mapsto (x-f_i(x)v_i,f_i(x))$ onto
$\ker f_i\oplus_2\mathbb R$ have norms at most $\sqrt5$ and
inverse norms at most $\sqrt2$. Sum the maps, use
$\ell_2\oplus_2 E\cong\ell_2$ isometrically, and undo the splitting.

\subsection{Uniform bases in subspaces of the symmetric sum}

\begin{proposition}\label{prop:unweighted}
Assume Theorem~\ref{graph}. For each sequence of positive integers
$L_i\uparrow\infty$ one can choose blocks $X_i$ as in
Lemma~\ref{smooth} such that every infinite-dimensional closed
subspace of $X^0=(\bigoplus_i X_i)_2$ has a normalized unconditional
basis with a common sign bound. Also $X^0\simeq X^0\oplus_2\ell_2$.
The cuts may satisfy additional successive lower bounds depending
on the preceding blocks and on the cuts already chosen. After the
cuts in a block are fixed, its dimension may be taken arbitrarily
large.
\end{proposition}

\begin{proof}
Fix the sequence $(L_i)$ and choose a summable sequence
$0<\varepsilon_i<1$. Apply Theorem~\ref{graph} and Lemma~\ref{smooth}
successively to obtain blocks $X_i$ of dimension $n_i$. After choosing
$X_i$, use Lemma~\ref{liftquot} with $d=n_i$ and $\varepsilon_i$
to fix the upper bound on $c(X_j)$ for \emph{every} $j>i$.
At each stage only finitely many bounds have to be met. Put
\[
 X^0=\Big(\bigoplus_{i\ge1}X_i\Big)_2,\qquad
 Z_i=\Big(\bigoplus_{j>i}X_j\Big)_2 .
\]
The bounds hold for $Z_i$, and the distance assertion in
Lemma~\ref{smooth} rules out an isomorphism of $X^0$ onto a Hilbert
space. Extra lower bounds on the cuts are allowed by the sequential
quantifiers of Theorem~\ref{graph}. The dimension is chosen after
the last cut, using Lemma~\ref{smooth}.

For a closed $Y\subset X^0$ apply Lemma~\ref{split} with
$\alpha_i=\varepsilon_i$ and write $G_i=Y_i/Y_{i+1}$.
The image of $T_i$ is uniformly Euclidean by Lemma~\ref{liftquot}.
Suppressing $i$, we obtain on a subspace $U\subset\mathbb R^{n_i}$
a norm uniformly equivalent to
$(\|u\|_{X_i}^2+A[u])^{1/2}$ for some positive operator $A$ on $U$.
We reduce to a bounded form on the whole coordinate space.
Put $M=H^{L_i}$ and $A'=\min(A,MI)$ by functional calculus. Multiply
the eigenvectors with eigenvalue $\lambda>M$ by
$\sqrt{\lambda/M}$, leaving the other eigenvectors fixed, to obtain
an automorphism $B$ of $U$. Then
\[
 A'[Bu]=A[u],\qquad M|(B-I)u|^2\le A[u].
\]
Since $\|x\|_{X_i}\le C_H\sqrt M\,|x|$, the triangle inequality
in $X_i$ gives the graph comparison in both directions. Extend
$A'$ to $\widetilde A=A'\oplus MI_{U^\perp}$ on $\mathbb R^{n_i}$.
For $u\in U$ and $w\in U^\perp$ the same triangle inequality gives
\[
 \|u+w\|_{X_i}^2+\widetilde A[u+w]
 \asymp_H \|u\|_{X_i}^2+A'[u]+M|w|^2 .
\]
Now use Lemma~\ref{smooth} and Theorem~\ref{graph} with
$D=\widetilde A/M$. We have shown that each $G_i$ admits a uniformly
unconditional basis after adding a finite-dimensional Euclidean space.

If $Y$ is infinite dimensional, infinitely many of the quotients
$G_i$ are nonzero. Their sum absorbs the sum of all the Euclidean
stabilizing spaces by the observation after Lemma~\ref{split}.
Concatenation of the stabilized bases and transport to $Y$ give
the assertion, since normalization leaves the sign constant unchanged.
The absorption observation also applies to $X^0$.
\end{proof}

\subsection{Conventions for the finite-dimensional proof}\label{sec:conventions}
For the proof of Theorem~\ref{graph} fix a small $q>0$ and choose $H$ sufficiently
large in terms of $q$. We use indices $0\le t<L$ and the endpoint
conventions $Q_{-1}=I$, $A_{-1}=0$, $Q_L=D$ and $k_L=\infty$.
Implicit constants in norm comparisons are independent of $L$, of
the dimensions and of the $k_t$, unless an additional dependence is
explicitly indicated. The auxiliary errors may be chosen after $L$
is fixed. If a replacement $U\mapsto U'$ satisfies
$\|U-U'\|_{\HS}\le u\sqrt m$ and $\|V\|_{\HS}\le C\sqrt m$,
then $|\tr V^*(U-U')|\le Cu m$. In particular this estimate applies
to a bounded $V$ of rank $O(m)$. For $\|U\|,\|U'\|\le C$, the
replacement in a product of $r$ such factors costs at most
$r\max(1,C)^{r-1}u\sqrt m$ in Hilbert--Schmidt norm by telescoping
if the same error bound holds for every factor. We specify $m$ in
each use. A finite list of errors $a_j u_j$ with predetermined
coefficients can be made to sum to at most $\epsilon$ by taking
$u_j\le 2^{-j}\epsilon/(1+|a_j|)$ for $j\ge1$.

We shall use the discrete Hardy inequality
\begin{equation}\label{hardy}
 \sum_t H^t\Big(\sum_{j\ge t}a_j\Big)^2
 \le (1-H^{-1/2})^{-2}\sum_j H^j a_j^2 .
\end{equation}
It follows by summing the $\ell_2$ norms of the translates of
$(H^{j/2}a_j)_j$ with coefficients $H^{-l/2}$, $l\ge0$.
Let $x_t$ be nested best $k_t$-term approximations to $x$ and $x_L=x$.
Then $\sum_{t<L}H^t|x_{t+1}-x_t|^2\le\rho(x)^2$. Conversely, for
any sequence with the same support bounds and endpoint,
\eqref{hardy} controls the tail part of $\rho(x)^2$ by this sum up to
a constant. Replacing the support bound $k_t$ by $k_{t+1}$ costs a
factor $H$ in this comparison, with the first tail bounded by $|x|$.

For a partition into $m$ coordinate groups write $x^{(j)}$ for
the restrictions of $x$. If $k_{t+1}\ge m k_t$ then
\[
 \sigma_{k_{t+1}}(x)^2
 \le\sum_{j=1}^m\sigma_{k_t}(x^{(j)})^2
 \le\sigma_{k_t}(x)^2 .
\]
For the first inequality unite the supports of the separate best
approximations. For the second, restrict a common approximation.
Thus $\rho(x)^2\asymp_H\sum_j\rho(x^{(j)})^2$ even for a number
of groups depending on $L$, provided that number is bounded before
the cuts are chosen.

A matrix has \emph{degree at most $d$} if each row and each column
has at most $d$ nonzero entries. A vector is $k$-sparse if it has
at most $k$ nonzero coordinates.
A sparse test at level $t$ has a prescribed support bound, which may
be much greater than $k_t$. This bound is fixed before constructing
the operators at that level. We use \emph{early} for such a test.
For an operator of degree $d$, applying it to a $k$-sparse vector
increases the support bound to at most $dk$. Operator norm approximation
gives the corresponding assertion up to a small Euclidean error.
The enlarged bounds are used at later levels. The distinction between
the order in which the bounds are fixed and the order in which the
matrices are constructed is detailed in Section~\ref{sec:order}.

\begin{lemma}[An isometry with small coordinate restrictions]\label{walsh}
For integers $N,k\ge1$ let $p$ be the least power of two with
$p\ge k$, and let $m=p^N$.
There is an isometry $R:\mathbb R^m\to\mathbb R^{Nm}$ of degree
at most $Np$ such that
\[
             |R^*x|^2\le (2/N)|x|^2\qquad (|\supp x|\le k).
\]
\end{lemma}

\begin{proof}
Index the domain by $\{1,\ldots,p\}^N$. For each of the $N$
coordinate directions take the orthonormal basis formed by the
normalized Walsh basis on every parallel line. Its coefficient
matrix $U_j$ is orthogonal. Stack the $N$ matrices $U_j/\sqrt N$.
Rows from different directions meet in at most one position,
so the Gram matrix of any $k$ rows has diagonal $1/N$ and
off-diagonal entries of modulus at most $1/(Np)$. Its norm is at
most $(1+(k-1)/p)/N$ by the row sum bound.
\end{proof}

\section{Localization and selection of the subspaces}\label{sec:local}

We work in finite-dimensional real coordinate spaces except in the
limit argument of Lemma~\ref{loc-common}. We identify a subspace
with its orthogonal projection in inequalities between projections.
A family of matrices is
\emph{localized} if its operator norms are uniformly bounded and,
for every $\eta>0$, each member is within $\eta$ in operator norm
of a matrix of degree at most $d(\eta)$. The bound $d(\eta)$ may depend
on the parameters already fixed, but is independent of the numbers
of rows and columns. Localization is preserved by sums, products
and adjoints, and by continuous functional calculus for self-adjoint
matrices with spectra in a fixed compact interval. The last assertion
follows by polynomial approximation. An orthonormal basis of a
subspace is \emph{localized} if its synthesis matrix is localized.
All statements about localization are uniform over matrices with
the specified bounds. For example, the polar factor of a localized
matrix $M$ with $M^*M\ge bI$, $b>0$, is localized since it equals
$M(M^*M)^{-1/2}$.

\begin{lemma}[Column selection and orthonormal completion]\label{loc-ri}
Let $C$ be a localized contraction with $N$ columns and
$\tr(C^*C)\ge aN$, where $0<a\le1$. One can select at least
$c(a)N$ columns whose Gram matrix lies between $aI/4$ and $I$.
The isometry obtained by taking the polar factor of the selected
matrix is localized. Moreover, for every $b>0$, finitely many
such selections give a localized isometry $U$ with range in
$\operatorname{ran}C$ such that
\[
 \|(I-UU^*)C\|_{\HS}^2\le bN .
\]
The number of selections depends only on $b$.

Suppose that $m-r\ge am$. For each $\lambda>0$ every localized
matrix $M\colon\ell_2^r\to\ell_2^m$ admits a localized perturbation
$M'$ with $\|M'-M\|\le\lambda$ and $|M'x|\ge c(a)\lambda |x|$.
Every localized isometry
$J\colon\ell_2^r\to\ell_2^m$ extends to a localized unitary matrix.
\end{lemma}

\begin{proof}
At least $aN/2$ columns of $C$ have squared norm at least $a/2$.
Normalize these columns individually. Their Gram matrix has norm at
most $2/a$ and diagonal entries equal to one. Apply the paving
theorem of Marcus, Spielman and Srivastava~\cite{MSS} to the
difference between this Gram matrix and the identity. It gives a
partition into a number of classes depending only on $a$, on each
of which the compressed difference has norm at most $1/2$. Take
the largest class and undo the normalization. The lower bound is
then $aI/4$, and the upper bound follows from $\|C\|\le1$.
The column bound uses only contractivity and the trace hypothesis.
The polar factor is localized if $C$ is. Starting with the empty
isometry $U$, apply this selection to $(I-UU^*)C$ while its squared
Hilbert--Schmidt norm exceeds $bN$. Each step adds at least $c(b)N$
orthogonal dimensions in $\operatorname{ran}C$.

For $r=0$ the remaining assertions are immediate. For $r>0$
apply the column bound to the projection $P$ onto
$(\operatorname{ran}M)^\perp$. Since $\tr P\ge am$, we can choose a
coordinate isometry $W$ with at least $c(a)m$ columns and
$W^*PW\ge (a/4)I$. For a restriction $R$ to any group of at most
this many domain coordinates, shorten $W$ accordingly. For $u>0$,
\[
 |(M+uWR)x|\ge c_1(a)(|Mx|+u|Rx|).
\]
Indeed applying $P$ first bounds $u|Rx|$ by $2/\sqrt a$ times the
left side, and the triangle inequality then bounds $|Mx|$.
Partition the input coordinates into $n_0\le C(a)$ such groups.
Repeat the estimate with a fresh $W$ for the current matrix at
each step and $u=\lambda/n_0$. With $c_1(a)\le1$ the final lower
bound is $c_1(a)^{n_0}u\sum_R |Rx|\ge c_1(a)^{n_0}u|x|$.
The perturbations have bounded degree.

If $\|M\|\le1$ and $\lambda\le1$, the polar factor $J$ of $M'$
satisfies
\begin{equation}\label{loc-polar}
 |(J-M)x|\le |(I-(M')^*M')x|+\lambda |x|
           \le |(I-M^*M)x|+4\lambda|x|.
\end{equation}
The first inequality follows from $|1-s|\le |1-s^2|$ for $s\ge0$.
In particular, for localized isometries $A:\ell_2^r\to\mathcal H$
and $B:\ell_2^m\to\mathcal H$, take $M=B^*A$ and
$\lambda=\min(1,\eta/4)$ for $\eta>0$. Since
$I-M^*M=A^*(I-BB^*)A$, the orthogonal splitting along $\operatorname{ran}B$
gives $|BJx-Ax|\le\sqrt2\,|(I-BB^*)Ax|+\eta|x|$.

To complete an isometry, map successive blocks of its columns
onto coordinate vectors. Let $U$ be the remaining isometry on the
remaining coordinate space, of dimension $m'$. The codimension
is still $m-r\ge am'$. Apply the column bound to $I-UU^*$ to
choose a coordinate isometry $W$ with at least $c(a)m'$ columns
and $\|U^*W\|\le\sqrt{1-a/4}$. Retain as many columns as possible up to
the number still to be mapped, and let $V$ be the corresponding
initial block of $U$. Put
\[
 D=V-W,\qquad G=I-W^*V,\qquad O=I-DG^{-1}D^* .
\]
Then $D^*V=G$ and $D^*D=G+G^*$, so $OV=W$ and $O^*O=I$.
The Neumann series for $G^{-1}$ converges uniformly, hence $O$
is localized. Extend $O$ by the identity on the previously fixed
coordinates. Unless this finishes the construction, we have fixed
at least $c(a)m'\ge a c(a)m$ further columns. After a bounded
number of steps a product of localized orthogonal maps sends the
original isometry to a coordinate isometry. Inverting the product
and completing the coordinate isometry by a permutation proves
the assertion.
\end{proof}

\begin{lemma}[Block QR factorization]\label{loc-qr}
Let $C\colon\ell_2^r\to\ell_2^m$ be a localized contraction,
$r\le m$, and suppose that $m-r\ge am$ for a fixed $a>0$ or that $m$ is bounded.
Decompose the domain into a fixed finite number of consecutive
coordinate blocks, and let $Z_i$ be the sum of the first $i$ blocks.
For every $\eta>0$ there is a localized isometry $J$ admitting a
localized unitary completion such that
\[
 \operatorname{dist}(Cx,JZ_i)\le\eta |x| \quad (x\in Z_i),
 \qquad
 |(J-C)x|\le |(I-C_1^*C_1)x|+\eta |x|
 \quad (x\in Z_1),
\]
where $C_1=C|_{Z_1}$. In particular the defect term is at most
$(|x|^2-|Cx|^2)^{1/2}$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{loc-ri}, perturb $C$ by at most
$\min(1,\eta/4)$ to a matrix $C'$ with a fixed lower bound $b>0$.
When $m$ is bounded, use a singular value decomposition and raise
all singular values below $b$ to $b$. Take the polar factor on the
first block. On each subsequent block subtract from $C'$ its
projection onto the span of the columns already constructed and take
the polar factor of the remainder. The lower bound stays at least
$b$, since for $x$ in the new block
\[
 \inf_{z\in Z_{i-1}} |C'(x-z)|\ge b |x|.
\]
Thus $JZ_i=C'Z_i$, proving the distance estimate. Apply
\eqref{loc-polar} on the first block and use
$(I-C_1^*C_1)^2\le I-C_1^*C_1$. Lemma~\ref{loc-ri} provides the
completion, with an arbitrary completion in bounded dimensions.
\end{proof}

\subsection{Simultaneous approximation on sparse vectors and in trace pairings}

The next lemma is used with the same operator on several nested
coordinate sets. The approximation in trace may be tested against
matrices constructed from the outputs of the lemma.

\begin{lemma}[Local functional calculus]\label{loc-common}
Let $0\le E\le BI$ on $N\ge1$ coordinates, $B>0$, and let $E_a$
be its compressions to a fixed finite number of coordinate sets.
On each set prescribe finitely many continuous real functions
$f_j$ on $[0,B]$, allowing the list to depend on $a$.
Consider a finite list of inequalities on each set of the form
\[
                 p(E_a,Y_1,\ldots,Y_l)[x]\le0 .
\]
Here $p$ is a self-adjoint noncommutative polynomial. Each monomial
contains at most one occurrence of $E_a$. Assume the left side is
convex in the self-adjoint tuple $Y$ for fixed $x,E_a$, and that
the inequalities hold at $Y_j=f_j(E_a)$ for all $0\le E_a\le BI$
in every finite dimension.

Given $k\ge 1$ and $\delta>0$, there are localized self-adjoint tuples
$Y_{a,j}$ satisfying these inequalities with right side $\delta|x|^2$
on all $k$-sparse vectors. They retain every affine order bound involving only the $Y_{a,j}$
that holds for the scalar tuple on $[0,B]$. In addition there is a localized
$0\le B_0\le BI$ such that, writing $B_a'$ for its compressions,
\[
 \|Y_{a,j}-f_j(B_a')\|_{\HS}\le\delta\sqrt N,\qquad
 |\tr Z(E-B_0)|\le\delta N.                                      \tag{F}
\]
The trace bound holds for every contraction $Z$ of degree at most
$\Phi(d)$, for an arbitrary function $\Phi:\mathbb N\to\mathbb N$
specified in advance. Here $1\le d\le d_{\max}$. For a candidate
$d$ the localization bounds of the outputs are fixed independently
of $\Phi$. The number $d_{\max}$ may depend on $\Phi,B,k,\delta$,
the number of sets and the prescribed functions and inequalities,
but is independent of $N,E$ and the sets themselves.
\end{lemma}

\begin{proof}
For $r\in\mathbb N$ let $T_r$ be $E$ with entries of modulus below
$1/r$ set to zero. Write $c(u)=\min(B,\max(0,u))$, and put
\[
 B_r=c(T_r),\qquad Y^{(r)}_{a,j}=f_j(c((T_r)_a)).
\]
Here $(T_r)_a$ denotes compression. The degree of $T_r$ is at most
$B^2r^2$ and $\|T_r\|\le B^2r$ by the row sum bound. We seek
$B_0=B_d$ and $Y$ in the convex hull of $Y^{(r)}$ for $1\le r\le d$.
This gives the affine bounds by functional calculus and fixes the
localization bounds by polynomial approximation.

Suppose that for each $n$ there is an input for which this choice
fails for every $d\le n$. We suppress the index $n$ on the matrices.

\paragraph{Limits at marked coordinates.}
Mark at most $k$ coordinates and a unit vector on them in each
input. Starting from the marks, enumerate the neighbors reachable
in at most $s$ steps along entries of modulus at least $1/s$, for
$s=1,2,\ldots$. These nested sets have uniformly bounded size for
each $s$. Pass to a diagonal subsequence fixing their identifications,
memberships in the compression sets and threshold decisions for
$r\le s$, and along which the marked coefficients and all entries
on each finite set converge. The limiting entries define
$0\le E_\infty\le BI$ on the countable union, by testing on finitely
supported vectors. At each fixed $r$ the threshold decisions define
$T_{r,\infty}$, including the decisions at ties.

Products of finitely many fixed truncations applied to a marked
vector are supported in one of these finite sets. Thus all their
pairings converge, including pairings with one unmodified $E$
between two such products. The same holds for the compressions and,
by uniform approximation at fixed thresholds, for continuous
functions of the truncated matrices. This is where the restriction
on the monomials enters.

As $r\to\infty$, $T_{r,\infty}x\to E_\infty x$ on finitely supported
vectors by square summability of the columns. For $b\in[0,B]$,
$|c(u)-b|\le|u-b|$ gives
\[
 \limsup_r |(c(T_{r,\infty})-E_\infty)x|
       \le 2|(E_\infty-bI)x|.
\]
The bound extends by density to all $x$ since the clipped operators
are uniformly bounded. Split $x$ into the spectral components of
$E_\infty$ for a partition of $[0,B]$ into $l$ equal intervals. Apply the bound
to each component with $b$ the midpoint of its interval. Summing
and using Cauchy--Schwarz bounds the same upper limit by
$B|x|/\sqrt l$. Thus the clipped operators converge strongly to
$E_\infty$. The argument applies to every compression. Continuous
functions on $[0,B]$ preserve this strong convergence.

We also use limits of averages over arbitrary distributions of marks.
Record the scalar quantities to be averaged, for all fixed indices
$r,r'$ at once, in a countable product of compact intervals. Their
distributions have a weakly convergent subsequence. The limit is
supported on the intersection of the closures of the sets of possible
records on each tail. Every point of this intersection is a limit of
records along a subsequence and hence has the countable model above.
Thus for each fixed index the averages converge to integrals in the
limit distribution. For quantities bounded uniformly in the indices
we can then use bounded convergence in that distribution.

\paragraph{Trace estimates.}
First mark one coordinate uniformly. Write $|A|_2=\|A\|_{\HS}/\sqrt N$
and extend matrices on subsets by zero. The squares of the following
quantities are averages of squared column norms, bounded uniformly
in $r,r'$,
\[
 |T_r-B_r|_2,\qquad |B_r-B_{r'}|_2,\qquad
 |Y_{a,j}^{(r)}-f_j((B_{r'})_a)|_2 .
\]
For the first bound use $|T_r e_i|\le B$. Along a single subsequence
each quantity has a limit in $n$ for every fixed pair of indices.
Those limits tend to zero as $\min(r,r')\to\infty$, by the column
convergence for $T_{r,\infty}$ and the strong convergence just proved.
For fixed $d$ and $p=\Phi(d)$ we have, for every $r'>d$,
\[
 \sup_{\deg Z\le p,\ \|Z\|\le1} N^{-1}|\tr Z(E-B_d)|
 \le p/r'+|T_{r'}-B_{r'}|_2+|B_{r'}-B_d|_2 .
\]
Indeed $Z$ has at most $pN$ nonzero entries, each of modulus at
most one, and
$|Z|_2\le1$. Taking first the upper limit in $n$ and then
$r'\to\infty$ removes the term involving $p$. Hence one can fix
$d_0$ so that for each fixed $d\ge d_0$, \textup{(F)} holds
eventually for every convex combination from $[d_0,d]$. For example,
make the three preceding limiting norms smaller than $\delta/4$
whenever both indices are at least $d_0$.

\paragraph{Sparse tests.}
Take $d=d(n)\le n$ tending to infinity so slowly that the preceding
conclusion holds. For each unit sparse test, including the choice
of set and inequality, form the vector of its left sides at
$Y^{(r)}$, $d_0\le r\le d$. No probability vector on these indices
has pairing at most $\delta$ with every test vector, since convexity
would then give the desired tuple. By finite-dimensional minimax
on the simplex and the compact convex hull of the test vectors,
there is a distribution of tests with mean left side greater than
$\delta$ at every such $r$. Pass to the marked limit for these
distributions. For each fixed $r\ge d_0$ the limiting mean is at
least $\delta$. Yet as $r\to\infty$ it tends to a nonpositive
number. Indeed all left sides are uniformly bounded, and in each
model the tuples converge strongly to $f_j((E_\infty)_a)$.
The prescribed inequalities hold there by finite coordinate
compression and strong continuity on bounded sets. This contradiction
proves the lemma.
\end{proof}

Consider the step from level $t+1$ to level $t$. Write $D_+=Q_{t+1}$,
where $0\le D_+\le I$ and $Q_L=D$ at the start of the backward
construction. The \emph{early} support bound $k$ at level $t$ is
$k_t$, enlarged if necessary to cover the prescribed tests. It is
fixed before we choose $K=\mathcal K_t$. An early test ranges over all $x$ with
$|\supp x|\le k$. Put $\Delta=1/10$. The reference dimension
$m=m_t$ is the largest possible number of columns of a matrix $V$
of degree at most $K$ such that
\[
 \|V^*V-I\|\le .01,\qquad
 D_+[v]\le\Delta/H\quad\text{for every column $v$ of $V$}.
\]
Fix constants $0<\gamma<\Delta_0<\Delta$ with
$8q<\gamma/(1+\gamma)$. Let $f,\varphi\colon[0,1]\to[0,1]$ be
piecewise linear cutoffs with
\[
 \begin{array}{lll}
 f=1\ \text{on }[0,q/4], && f=0\ \text{on }[q/2,1],\\
 \varphi=1\ \text{on }[0,q/2], && \varphi=0\ \text{on }[q,1].
 \end{array}
\]

\begin{lemma}[Simultaneous localization]\label{loc-minimax}
For every $\xi>0$ and all sufficiently large $K$, there are
localized self-adjoint matrices $Q=Q_t$ and $T=T_t$ satisfying
\[
 0\le Q\le I,\qquad 0\le T\le I-Q,\qquad
 R'_t=I-T-Q\ge0,\qquad W_t=I-T\le C_q Q.
\]
On early tests we have
\begin{align}
 Q[x]&+c_q\bigl(R'_t[x]+|W_t x|^2+|Qx|^2\bigr)
                \le H D_+[x]+\xi |x|^2,\label{loc-q-comparison}\\
 Q[x]-H D_+[Tx]&\ge c_q\bigl(R'_t[x]+|W_t x|^2+|Qx|^2\bigr)
                  -\xi |x|^2 .\label{loc-euler}
\end{align}
Put $\widehat F_t=\varphi(Q)$ and $A^+=1_{[0,4q]}(Q)$. Then
\[
 \rank A^+\le C m,\qquad
 \|T-f(Q)(I-Q)\|_{\HS}^2\le \xi m.
\]
There is a localized positive contraction $C_t$ of rank at most $Cm$
equal to the identity on $\operatorname{ran}A^+$ and satisfying
$Q\ge c(I-C_t)$ for some $c>4q$. For a coordinate projection
$J$ we can require
\[
 Q=JQJ+c_0(I-J),\quad T=JTJ,\quad \rank J\le d m,\quad
 c_0=\Delta_0/(1+\Delta_0),
\]
where $d$ is independent of the dimension. Thus all
spectral projections of $Q$ below $c_0$ are supported on $J$.
In fact $\rank 1_{[0,7q]}(Q)\le Cm$, with $C$ independent of
$H,k,K,d,\xi$.

Let $h$ extend $u/(1-u)$ continuously from $[0,6q]$ to $[0,1]$
and let $\psi$ equal one on $[0,5q]$, decrease linearly to zero at
$6q$, and vanish thereafter. For localized contractions $Z$ supported
on both sides in $1_{[0,5q]}(Q)$ we can arrange
\[
 \big|\tr Z(H D_+-h(Q))\big|\le \xi m. \tag{L}
\]
More generally, \textup{(L)} holds with $\psi(Q)Z\psi(Q)$ in place
of $Z$ for localized contractions without the support condition.
Only degree bounds for approximations of $Z$ must be specified
beforehand, as functions of the output bounds for $Q,T$.
The matrices $Z$ themselves may be chosen afterwards. The output
bounds and the lower bound on $K$ depend on this prescription,
$H,k,q,\xi$ and the fixed cutoffs, independently of $n,D_+$.
\end{lemma}

\begin{proof}
Put $E=HD_+$ and $b(u)=u/(1+u)$. The model functions are
$b$ and $a=(1-b)f(b)$. With $v=b(u)$,
\[
 u-v\ge v^2,\qquad v-u a(u)^2
    =v^2+(1-f(v)^2)v(1-v)\ge v^2 .
\]
Since $f=1$ up to $q/4$, $v^2$ dominates a fixed positive multiple
of $1-a(u)-v+(1-a(u))^2+v^2$. Both inequalities of the lemma
follow for the model by functional calculus. Their violations are
convex in $(Q,T)$, and all the order bounds are affine.
We may also include $(I-\widehat F_t)[x]$ on the left of
\eqref{loc-q-comparison} with a smaller coefficient, since
$I-\widehat F_t\le4q^{-2}Q^2$.

\paragraph{Nested coordinate sets.}
Choose a maximal disjointly supported family of $k$-sparse unit
vectors of $E$-energy at most $\Delta_0$. For $K\ge k$ there
are at most $m$ such vectors. Their joint support $J_1$ has size
at most $km$. On early vectors outside $J_1$ the constant pair
$(c_0 I,0)$ satisfies the two inequalities with zero error by
$c_0<\Delta_0$, decreasing $c_q$ if necessary. If $J_1$ is empty
this pair works everywhere with $J=C_t=0$ and $d=1$, so suppose $J_1\ne\varnothing$.

Identify coordinate sets with their projections. Form $J_{i+1}$
by adding to $J_i$ all indices joined to it by entries of $E$
of modulus at least $\alpha$. Take $M$ such sets. Then
\[
 N=\rank J_M\le k(1+H^2/\alpha^2)^M m=:D_*m .
\]
Apply Lemma~\ref{loc-common} on $J_M$ with the compressions to
all $J_i$, using the two model functions above. Extend the resulting
pairs $(Q_i',T_i')$ by $(c_0 I,0)$ outside $J_i$. For the average
over any $l$ consecutive indices, convexity gives the two sparse
estimates with error at most
\[
                       \delta+k(\alpha+H/l).
\]
Indeed the only discrepancy is the cross term of $E$ across
$J_i$ in \eqref{loc-q-comparison}. Each entry of modulus at least
$\alpha$ crosses at most one boundary, and $\|x\|_1^2\le k|x|^2$.
Take $\alpha$ small and $l$ large so that $k(\alpha+H/l)\le\xi/2$,
and require $\delta\le\xi/2$.

Write $B_i'$ for the compressions in \textup{(F)}, and put
$\bar Q_i=b(B_i')$, $\bar T_i=a(B_i')$, extended by the same
constant pair. Both differences from the primed pair have
Hilbert--Schmidt norm at most $\delta\sqrt{D_*m}$. The choice of $M$
will use only a rank constant independent of $D_*$, after which we
fix $D_*$ and take $\delta$ sufficiently small. In particular we may
make this error at most $\epsilon\sqrt m$ and the pairing error in
\textup{(F)} at most $\epsilon m$, for arbitrarily small $\epsilon$.

\paragraph{A uniform bound on the low spectrum.}
On the coordinates $J_i$ we claim
\[
                     \rank 1_{[0,\gamma]}(B_i')\le C m
\]
with $C$ independent of $D_*,k,M$. Choose $\gamma<\gamma'<\gamma''<\Delta$
and a continuous cutoff equal to one up to $\gamma$, vanishing
from $\gamma'$ onwards and taking values in $[0,1]$. Apply
Lemma~\ref{loc-ri} to this function of $B_i'$ with $b=1/D_*$.
The squared Hilbert--Schmidt norm of the remainder is at most $m$.
If the asserted rank were $>Cm$, the resulting localized isometry
$U$ would have $r>(C-1)m$ columns in $B_i'\le\gamma'$, since the
squared Hilbert--Schmidt norm captured by $UU^*$ is at most $r$.
By \textup{(F)} tested on $UU^*$,
\[
                   E[U]\le\gamma'r+\epsilon m .
\]
The number of columns of energy at most $\gamma''$ is at least
$(1-\gamma'/\gamma'')r-\epsilon m/\gamma''$. For $\epsilon\le1$
and $C$ large in terms of $\gamma',\gamma''$ this exceeds $m$.
Approximate their synthesis matrix in operator norm by
a bounded-degree matrix, closely enough to give Gram error below
$.01$ and energies below $\Delta$. For all sufficiently large $K$
this contradicts the definition of $m$.

In using \textup{(F)} here and below, an operator norm error $u$
on $J_M$ costs at most $2HuD_*m$ in the pairing. Thus it suffices
to approximate the indicated tests at accuracy $\epsilon/(8HD_*)$
and rescale to contractions, allowing the other half of the error
for \textup{(F)}. For each candidate index of Lemma~\ref{loc-common},
the degrees for $U$ are determined by that index and $D_*$.
The final approximation to its synthesis matrix needs accuracy
$\rho$ with $2\rho+\rho^2<\min(.01,(\Delta-\gamma'')/H)$.
Choose $K$ to cover this last degree for every index in the
finite range supplied by the lemma.

\paragraph{Choosing the interval of averaging.}
Extend $G_i=(\gamma I-B_i')_+$ by zero. For $i\le j$ compression gives
\[
 \tr G_iG_j\ge\tr G_i(\gamma I-B_j')=\tr G_i^2,\qquad
 \|G_i-G_j\|_{\HS}^2\le\tr G_j^2-\tr G_i^2 .
\]
Thus $\tr G_i^2$ is nondecreasing and bounded by $C m$. Given $0<\lambda<1$,
take $M$ so large in terms of $l,C,\lambda$ that some $l$
consecutive indices ending at $j$ have
$\|G_i-G_j\|_{\HS}\le\lambda\sqrt m$. This follows by partitioning
into disjoint intervals of length $l$.

Let $Q,T$ be the averages of $Q_i',T_i'$ on this interval. Write
$\langle\,\cdot\,\rangle$ for the average over $i$ and put
\[
 c=b(\gamma),\quad R_i=cI-\bar Q_i,\quad V_i=(R_i)_+,\quad
 V=(cI-Q)_+ .
\]
For any Lipschitz function $u$ on the spectra of $A,B$,
\[
 \|u(A)-u(B)\|_{\HS}\le\operatorname{Lip}(u)\|A-B\|_{\HS},
\]
by expanding in the two eigenbases with weights the squared
overlaps. Both $V_i$ and $\bar T_i$ are Lipschitz functions of
$G_i$ vanishing at zero. Consequently
\[
 \|V_i-V_j\|_{\HS}+\|\bar T_i-\bar T_j\|_{\HS}
       \le C_q\lambda\sqrt m .
\]

For any self-adjoint $R$, the convex function
\[
 \mathcal E(R)=\tr R_+^2+\tr V_j^2-2\tr V_jR
\]
dominates $\|R_+-V_j\|_{\HS}^2$. Indeed $\tr R_+^2$ is the squared
distance to the negative cone, and $\tr V_j(R_+-R)\ge0$. Since
$\tr V_iR_i=\tr V_i^2$ and $\rank(V_i-V_j)\le 2Cm$, we get
\[
 \mathcal E(R_i)=\tr(V_j^2-V_i^2)+2\tr(V_i-V_j)R_i
       \le C_q\lambda m
\]
by Cauchy--Schwarz and $\|V_i-V_j\|_1\le\sqrt{2Cm}\|V_i-V_j\|_{\HS}$,
where $\|\cdot\|_1$ denotes trace norm. Apply convexity at
$\langle R_i\rangle$ and use the Hilbert--Schmidt contraction of
the positive part to obtain
\[
 \|V-V_j\|_{\HS}+\|T-\bar T_j\|_{\HS}
       \le C_q(\sqrt\lambda+\epsilon)\sqrt m .
\]
For $C_q(\sqrt\lambda+\epsilon)\le c$, we have
$\|V\|_{\HS}\le (1+\sqrt C)c\sqrt m$ and hence
$\rank 1_{[0,7q]}(Q)\le 64(1+\sqrt C)^2m$ as $c-7q>c/8$. A cutoff equal to one up to $4q$ and decreasing linearly
to zero at $7q$ supplies $C_t$, with $Q\ge7q(I-C_t)$.
Take $J=J_j$ and $d=D_*$. Each pair in the average is block
diagonal with respect to $J$ and equals $(c_0 I,0)$ on its
complement.

Each function $u=(1-\mathrm{id})f,\psi,h\psi$ vanishes from $6q$
onwards, so $u(Q)=u(cI-V)$ with $u$ evaluated on $[0,c]$. Thus
\[
 \|u(Q)-u(\bar Q_j)\|_{\HS}\le C_q(\sqrt\lambda+\epsilon)\sqrt m .
\]
This gives the assertion for $T$. In the trace pairing with the
two cutoffs each outer factor has Hilbert--Schmidt norm at most
$C_q\sqrt m$. Replacing $\psi(Q),(h\psi)(Q)$ by the corresponding
functions of $\bar Q_j$ therefore costs at most
$C_{H,q}(\sqrt\lambda+\epsilon)m$. On $J_j$,
\[
       \psi(\bar Q_j)(B_j'-h(\bar Q_j))\psi(\bar Q_j)=0.
\]
Use \textup{(F)} with $\psi(\bar Q_j)Z\psi(\bar Q_j)$ to replace
$B_j'$ by $E$ in this pairing at cost $\epsilon m$. These bounds
prove \textup{(L)}. An additional trace norm error $u m$ in $Z$
between the cutoffs costs at most $(H+\sup_{[0,6q]}|h|)u m$.

Choose $\lambda$ first, then $M$ and hence $D_*$, then
$\epsilon,\delta$. For each candidate index in Lemma~\ref{loc-common}
the degree prescription $\Phi$ covers both the selection test $UU^*$
and the products with $Z$ above, at the stated accuracy on $J_M$.
None of these bounds uses $m$ or $K$. This permits the final choice
of $K$ after obtaining the uniform upper bound for the index.
\end{proof}

\begin{lemma}[Choice of threshold and mixed trace tests]\label{loc-threshold}
One can choose $q_t\in[q,2q]$ so that for every $\eta>0$ there is
a localized positive contraction $A_t^0$ supported on
$1_{[0,3q]}(Q_t)$ with
\[
 A_t=1_{[0,q_t]}(Q_t),\qquad
 \rank A_t\le C m_t,\qquad
 \|A_t-A_t^0\|_{\HS}\le \eta\sqrt{m_t}.
\]
In a trace test of Lemma~\ref{loc-minimax}, replacing a fixed
number of factors $A_t$ by $A_t^0$ costs $O_H(\eta)m_t$ if the
other factors have uniformly bounded norm.
\end{lemma}

\begin{proof}
Starting with $[q,2q]$, at each step choose one of two disjoint
closed subintervals of one quarter the current length, both strictly
inside the current interval. Choose the one containing fewer
eigenvalues, breaking ties arbitrarily. After $j$ steps the interval
contains at most $Cm_t/2^j$ eigenvalues. Take $q_t$ in the intersection
of the nested intervals. Linear interpolation across the $j$th
interval has error at most $(Cm_t/2^j)^{1/2}$ in Hilbert--Schmidt
norm and Lipschitz constant $4^j/q$. Choose $j$ so that
$C2^{-j}\le\min(\eta^2,\eta)$. The interpolants admit uniform
polynomial approximation for fixed $j$, by their common Lipschitz
bound. For a trace test replace the projections
one at a time. Each difference has rank at most $Cm_t/2^j$ and
norm at most one, giving the asserted error.
\end{proof}

\subsection{Compressing the images from earlier levels}

\begin{lemma}[Bounding the number of columns]\label{loc-bss}
Let $m\ge1$ be integral. Let $X$ be localized with $\|X\|\le1$,
$\tr(XX^*)\le C m$ and
at most $C_0m$ columns. For every $\rho>0$ there is a localized
matrix $Y$ with $\|Y\|\le2$, $\operatorname{ran}Y\subset
\operatorname{ran}X$, and at most $C_{\rm abs}(C+1)\rho^{-2}m$
columns, such that
\[
 XX^*\le 2 YY^*+\rho^2 I .
\]
Here $C_{\rm abs}$ is an absolute constant. The degree bounds for
$Y$ may depend on $C_0$, whereas the displayed bound on the number
of columns is independent of $C_0$.
\end{lemma}

\begin{proof}
For $\rho\ge1$ take $Y=0$. Otherwise put $X'=X b(X^*X)$, where
$b$ is continuous, $0\le b\le1$, $b=0$ up to $\rho^2/2$ and $b=1$
from $\rho^2$ onwards. Then
\[
 \rank X'\le 2 C m/\rho^2,\qquad
 XX^*\le X'(X')^*+\rho^2 I .
\]
Divide the column indices into at most $m$ groups of size at most
$s=\max(1,\lceil C_0\rceil)$. Append to column $i$ of $X'$ the
vector $s^{-1/2}e_{g(i)}$, where $g(i)$ is its group. The resulting
matrix $Z$ has rank at most $\rank X'+m$.

Apply the spectral sparsification theorem of Batson, Spielman and
Srivastava~\cite[Theorem~3.1]{BSS} to the columns of $Z$ after normalization by
$(ZZ^*)^{-1/2}$ on $\operatorname{ran}Z$. It gives a nonnegative
diagonal matrix $D_0$ with at most $C_{\rm abs}\rank Z$ positive
entries such that
\[
 \tfrac12 ZZ^*\le ZD_0 Z^*\le 2ZZ^* .
\]
On each additional row the upper bound gives
$\sum_{i:g(i)=g}(D_0)_{ii}\le2s$. In particular the individual
weights are bounded by $2s$, which preserves localization.
Retain the nonzero columns of $X'D_0^{1/2}$ to obtain $Y$. The
upper and lower bounds on the original rows give the norm bound
and the desired inequality, after enlarging the absolute constant
in the column count.
\end{proof}

In particular, for $X=u(Q_t)$ with $|u|\le1$ continuous and supported
in $[0,6q]$, Lemma~\ref{loc-minimax} gives $X=XJ$, with
$\rank J\le d m_t$ and $\rank X\le Cm_t$. Delete the zero columns
off $J$ and omit the singular value cutoff in the preceding proof.
After dividing the output by two we obtain a localized contraction
$Y$ with at most $Cm_t$ columns such that $XX^*\le CYY^*$. The count is independent of $d$.

\paragraph{Block selection.}
Fix $k\ge1$ and $0<\eta<1$. Let $U$ be a localized isometry with
$r$ columns and put $S=[I,T]$ for a localized square contraction
$T$ on the range space of $U$.
For every $0\le a\le1$ there is an orthogonal projection $P\le UU^*$
with a localized orthonormal basis such that
\[
 \bigl|P[Sx]-a|U^*Sx|^2\bigr|\le\eta |x|^2
\]
for every $k$-sparse vector $x$ in the doubled coordinate space,
provided $r\ge r_0(k,\eta)$. Its rank lies between $(a-\eta)r$
and $ar$. For any positive test $M\le I$ fixed in advance we can
simultaneously arrange
\[
 \tr M P\le a\,\tr M UU^*+\eta r . \tag{B}
\]
The threshold $r_0$ is independent of the localization degrees of $U,T$.

On a block of length $b$ take
a Haar-distributed projection $P_b$ of rank $\lfloor ab\rfloor$.
For fixed $|v|,|w|\le 2$ and $0<\nu<1$ we have
\[
 {\mathbb P}\bigl\{|\langle (P_b-aI)v,w\rangle|>\nu\bigr\}
 \le C\exp(-c b\nu^2)\qquad(b\ge C/\nu).
\]
Indeed, for a unit vector the squared norm of its random projection
has the law of the sum of the first $\lfloor ab\rfloor$ squared
Gaussian moduli divided by the sum of all $b$ squared moduli.
For $d\le b$ the identity
$\mathbb E e^{t(\chi_d^2-d)}=e^{-td}(1-2t)^{-d/2}\le e^{2bt^2}$
for $|t|\le1/4$ gives tails $2e^{-c b\nu^2}$ at a fixed multiple
of $b\nu$. Apply this to both sums and polarize. The restriction
on $b$ absorbs the rounding of $ab$.

First take one block of length $r$. Since $\|U^*S\|_{\HS}^2\le2r$,
at most $2r/\nu^2$ columns of $U^*S$ have norm greater than $\nu$.
Every pairing with at least one smaller column is bounded
deterministically by $2\nu$. With $\nu=\eta/(20k)$ a union bound
over the remaining pairs shows that for $r\ge r_0(k,\eta)$, with
probability at least $1-\eta/4$, all entries of
$S^*U(P_r-aI)U^*S$ have modulus at most $\eta/k$. On $k$-sparse
vectors the asserted estimate follows from
$\|x\|_1\le\sqrt{k}|x|$.

For arbitrarily large $r$ we also need a uniform degree bound.
Approximate $U^*S$ in operator norm to within $\eta/40$ by a
matrix of degree $d\ge1$. Split the $r$ coordinates into blocks
of lengths between $b$ and $2b$. In each block at most $2bd$
columns are nonzero and each pair of columns occurs together in
at most $d$ blocks. Apply the same estimate separately on each
block with $\nu=\eta/(40kd)$. Choose $b$ in terms of $d,k,\eta$
large enough that each block succeeds with probability at least
$1-\eta/4$ and $1/b\le\eta$. Summing the entrywise bounds over
the blocks and restoring $U^*S$ gives the required accuracy. For
$r<2b$ use the single-block argument. In either case the block
diagonal isometry formed from orthonormal bases of the chosen
ranges has bounded degree. Composing with $U$ gives the required
localized basis. The rank bounds follow by summing the rounded
block ranks, increasing $r_0$ if necessary in the single-block case.

For \textup{(B)}, condition on success separately in each block.
Positivity bounds the conditional expectation of each trace by
its unconditional expectation divided by $1-\eta/4$. The sum of
the unconditional expectations is at most $a\tr M UU^*$ by
unitary invariance. Since $\tr M UU^*\le r$, some successful
choice satisfies \textup{(B)}.

\subsection{Rounding with a prescribed carrier projection}

Let $E_t=[T_tE_{t-1},B_t]$ satisfy $cI\le E_t^*E_t\le CI$ for
fixed $0<c\le C$. Let $L_t$ project
onto its range and put
\[
 S_t=I-L_t,\qquad P_L=I-L_{L-1},\qquad p_j=\rank P_j.
\]
At the step from $t+1$ to $t$ write
\[
 \begin{gathered}
 F=\widehat F_t,\quad A=A_t,\quad A^+=1_{[0,4q]}(Q_t),\quad m=m_t,\\
 L_*=L_t,\quad N=S_t,\quad P_+=P_{t+1},\quad p=p_{t+1}.
 \end{gathered}
\]
Let $A^\natural$ project onto
$\operatorname{ran}A+\operatorname{ran}((A^+-A)B_t)$, so that
$A\le A^\natural\le A^+$ and $\rank(A^\natural-A)\le e_t$,
the number of new columns. Suppose that $L_*$ has a localized
orthonormal basis, $\rank L_*\le n/4$ and
\[
 \tr(I-A^+)L_*+\|(I-A)T_tE_{t-1}\|_{\HS}^2\le\omega m .
\]
Then $\tr(I-A^\natural)L_*\le C\omega m$. Indeed, the part of
$B_t$ outside $A^\natural$ equals $(I-A^+)L_*B_t$, and the lower
singular value bound transfers the estimate to the projection.
Consequently, to obtain both inequalities in \eqref{loc-rsupport}
it suffices to bound $\tr(I-A^\natural)(P_t+L_*)$ by $\eta m$.

\begin{lemma}[Backward step]\label{loc-backward}
Fix $0<\eta<1$, the early support bound $k$ and $c_{\rm rk}>0$.
There is a threshold $M=M(k,\eta)$ independent of the current
localization degrees. After fixing $M$, take $\omega$ and the
accuracy $\xi$ in Lemma~\ref{loc-minimax} sufficiently small.
Suppose $p\ge c_{\rm rk}m$. For $0<m<M$ assume also that
\[
 P_+\text{ is injective on }\operatorname{ran}A^\natural\cap\ker L_* .
 \tag{U}
\]
There is a projection $P_t\le N$ with a localized orthonormal basis
and $p_t\le p$. For $R_t=N-P_t$ we have
\begin{align}
 R_t[z]&\le (I-F P_+ F)[z]+\eta |x|^2,
       \qquad z=x\ \text{or}\ z=T_t x, \label{loc-rsparse}\\
 \tr R_t A&\le \tr\big((I-F P_+ F)N A N\big)+\eta m,
       \label{loc-rtr}\\
 \tr (I-A^+)P_t&\le\eta m,\qquad
 \tr(I-A)(P_t+L_t)\le e_t+\eta m. \label{loc-rsupport}
\end{align}
The first inequality holds on all early tests $x$.
If $m\ge M$, we can require $p_t\le(1-\kappa)p$ and
\[
                   \|(I-P_t) X\|\le\eta  \tag{Z}
\]
for a prescribed localized contraction $X$ into $\ker L_*$ with at
most $bm$ columns. Here $\kappa,b>0$ are independent of $k$.
If $m<M$, we obtain $\|(I-P_t)NT_t\|\le\eta$ instead. For fixed
bounds on the current data and on $X$, the localization bounds of
the basis are uniform over all $P_+$ satisfying the hypotheses.
\end{lemma}

\begin{proof}
\emph{Bounded reference dimension.}
For $m=0$ take $P_t=0$, since $F=T_t=0$. For $0<m<M$ let $P_t$
project onto $\operatorname{ran}A^\natural\cap\ker L_*$. Its rank
is at most $p$ by \textup{(U)}. Every orthonormal family in
$\operatorname{ran}A^+$ is supported on the coordinate set $J$
of Lemma~\ref{loc-minimax}, of size at most $dM$. Thus any
orthonormal basis of the intersection is localized.

Take $C\omega M<1$. Then $A^\natural$ is injective on
$\operatorname{ran}L_*$, since $\|(I-A^\natural)L_*\|_{\HS}^2
\le C\omega m$. Its image there is the orthogonal complement of
$\operatorname{ran}P_t$ in $\operatorname{ran}A^\natural$.
Hence $p_t=\rank A^\natural-\rank L_*$ and
\[
 \|R_t A^\natural\|_{\HS}^2
  =\rank A^\natural-p_t-\tr A^\natural L_*
  =\tr(I-A^\natural)L_*\le C\omega m.
\]
This proves both trace estimates. Since $A^\natural F=F$,
$|Fz|\le |(P_t+L_*)z|+\sqrt{C\omega M}\,|z|$, which gives
\eqref{loc-rsparse} on squaring. Also
$\|R_tT_t\|\le\sqrt{C\omega M}+\sqrt{\xi M}$ by the trace
approximation to $T_t$. All these requirements can be met after
fixing $M$.

\paragraph{A factorization on the complement of the carriers.}
Suppose $m\ge M$. Choose a small $0<\delta<1/2$ independently of
$k$. For any $\zeta>0$ we can find a localized positive contraction
$Y$ supported on the set $J$ of Lemma~\ref{loc-minimax}
such that $D_0=FYF$ satisfies
\[
 \begin{gathered}
 \tr D_0\le p+\zeta m,\qquad
 |(D_0-FP_+F)[z]|\le\zeta |x|^2,\\
 |\tr (D_0-FP_+F)NAN|\le\zeta m .
 \end{gathered}\tag{E}
\]
Here $x,z$ are as in \eqref{loc-rsparse}. Since $F=FJ$, it
suffices to approximate $JP_+J$ on $J$. Take $Y=0$ if $J=0$.
Otherwise apply Lemma~\ref{loc-common}
with the identity function and both signs of the difference
of the quadratic forms. Choose the support bound to cover accurate
sparse approximations of $Fz$, using localization of $F$ and $T_t$.
By \textup{(F)} the error against any prescribed bounded-degree
contraction is at most $2\delta'\rank J$ at accuracy $\delta'$,
using Cauchy--Schwarz for the difference between $Y$ and $B_0$
in that lemma. Test against the identity and $FNANF$, replacing
$A$ first by $A_t^0$ of Lemma~\ref{loc-threshold} and approximating
the product in operator norm on $J$ by a contraction. If the
threshold and operator norm errors are $\lambda\sqrt m$ and
$\lambda$, their cost in the pairing is at most
$\lambda(\sqrt d+d)m$ by $\|Y-JP_+J\|\le1$ and $\rank J\le dm$.
Since $\tr D_0\le\tr Y$ and $\tr JP_+J\le p$, taking $\lambda$
and $\delta'$ sufficiently small proves \textup{(E)}. Here
Lemma~\ref{loc-threshold} permits arbitrary accuracy with the
same $A$.

Put $B=FY^{1/2}$ with domain restricted to $J$ and define
\[
 G=I-(1-\delta)B^*L_*B,\qquad K=NB G^{-1/2},\qquad D=KK^* .
\]
Since $G\ge\delta I$, these are localized. We have
\[
 I-K^*K=G^{-1/2}(I-B^*B+\delta B^*L_*B)G^{-1/2}.
\]
The right hand side is positive and its trace is at least
$\tr(I-B^*B)$ since $G^{-1}\ge I$. Hence $D\le N$ and
$\tr D\le\tr D_0$. Also
\[
 ND_0N\le D,\qquad D_0\le D+(1-\delta)^{-1}L_* .
\]
For the second inequality bound $|\langle x,Bu\rangle|$ by
$|K^*x|\,|G^{1/2}u|+|L_*x|\,|L_*Bu|$ and apply Cauchy--Schwarz,
using $G[u]+(1-\delta)|L_*Bu|^2=|u|^2$.
As $A^\natural B=B$,
\[
 \rank D\le\rank F\le Cm,\qquad
 \tr(I-A^\natural)D\le\delta^{-1}\|(I-A^\natural)L_*B\|_{\HS}^2
 \le C\omega m/\delta .
\]

\paragraph{Rounding the large singular values.}
Fix $0<\sigma<\delta$ and choose $w$ sufficiently small in terms
of $\sigma$ and the rank constant for $D$. There are disjoint
spectral intervals of length at most $w$ in $[w,1]$ with left
endpoints $a_i$, and localized isometries $U_i$ into their respective
spectral subspaces of $D$, such that, writing
$\Pi=\sum_i U_iU_i^*$,
\[
 \tr (I-\Pi)D\le\sigma m,\qquad r_i=\rank U_i\ge r_0(k,\nu),
 \qquad \nu=\delta w .
\]
Here $r_0$ is the threshold in the block selection preceding this
lemma. To see this, start a grid of mesh $w$ at a point of $[w,2w]$.
Take $2wC\le\sigma/4$ to bound the trace on the initial interval.
For a uniform starting point the expected trace within distance
$u$ of a grid point is at most $(2u/w)Cm$. Choose $u>0$ giving
a bound $\sigma m/4$ and fix a shift achieving it. On each interval
use a cutoff $h_i$ equal to one away from these strips and tapering
linearly to zero at its grid points. The resulting matrices
$C_i=h_i(D)K$ satisfy
\[
  \sum_i C_i C_i^*\le D,\qquad
  \tr\Big(D-\sum_i C_i C_i^*\Big)\le \sigma m/2 .
\]
Apply Lemma~\ref{loc-ri} separately to the $C_i$, with
$b=\sigma/(4d(1+1/w))$. Since each has at most $dm$ columns,
the sum of the squared Hilbert--Schmidt remainders is at most
$\sigma m/4$. The selected ranges are orthogonal, so the trace
of $D$ missed by their sum is at most $3\sigma m/4$.
Finally discard families of size below $r_0(k,\nu)$.
This costs at most $(1+1/w)r_0(k,\nu)$ in trace. Thus we can
choose $M$ independently of $d$ and the localization degrees.

Set
\[
 D_1=\sum_i a_i U_iU_i^*,\qquad D_2=(I-\Pi)D(I-\Pi).
\]
We have $w\Pi\le D_1\le D$ and
$\|D-D_1-D_2\|\le3w$. Indeed on each interval subtract its left
endpoint from $D$ and bound the three blocks involving $U_iU_i^*$
by $w$. Thus $\tr D_1\ge\tr D-(\sigma+Cw)m$, by taking the
trace on $\Pi$. Round each $U_i$ by the block selection with
fraction $(1-\delta)a_i$, accuracy $\nu$ and the single trace test
$I-A$. The sum $P_0\le\Pi$ of the resulting projections satisfies
\begin{align*}
 \tr D-C\delta m&\le\rank P_0\le(1-\delta)\tr D,\\
 P_0[z]&\ge D_1[z]-C\delta |x|^2,\\
 \tr(I-A)P_0&\le\tr(I-A)D+C\nu m .
\end{align*}
Here we used $\sum_i r_i\le Cm$ and at most $1+1/w$ intervals.
Subtracting the last estimate from the rank bound gives
$\tr AP_0\ge\tr AD-C\delta m$. The other trace follows directly
from $w P_0\le D$, giving
$\tr(I-A^\natural)P_0\le C\omega m/(\delta w)$.

\paragraph{The remainder.}
Apply Lemma~\ref{loc-bss} to $(I-\Pi)K$ with reference integer
$\lceil\sigma m\rceil$, taking $M\ge1/\sigma$. Its squared
Hilbert--Schmidt norm is at most $\sigma m$. Thus
\[
 D_2\le 2Y'(Y')^*+\delta^2 I
\]
for a localized matrix $Y'$ of norm at most two with at most
$C\delta^{-2}\sigma m$ columns in $\ker L_*\cap\ker P_0$.
Let $Z=(N-P_0)[Y',X]$ and let $d_Z\le(C\delta^{-2}\sigma+b)m$
be its column count. The rank reserve is inside the required
space, since
\[
 \rank(N-P_0)\ge\delta\rank N\ge 3\delta n/4 .
\]
For $d_Z\le c_\delta n$ with $c_\delta$ sufficiently small, the
projection onto $\operatorname{ran}(N-P_0)\cap\ker Z^*$ has rank
at least $\delta n/2$. By the column selection in Lemma~\ref{loc-ri}
choose $d_Z$ coordinate vectors, forming a matrix $W$, whose images
under this projection have a common lower singular value bound
depending only on $\delta$. Thus
$Z+\delta(N-P_0)W$ is bounded below by a positive constant
depending only on $\delta$. Its polar factor $V$ is localized
and $\|(I-VV^*)Z\|\le\delta$. When $d_Z=0$ take $V$ empty.

Put $P_t=P_0+VV^*$. This gives \textup{(Z)} since $NX=X$.
As $P_0Y'=0$, we also have $\|(I-VV^*)Y'\|\le\delta$.
Splitting $z$ along $VV^*$ and using $D_2\le I$ gives
\[
 D_2[z]^{1/2}\le |V^*z|+\sqrt3\,\delta |z|.
\]
Hence $P_t[z]\ge D[z]-C\delta|x|^2$ by the estimate for $P_0$
and $\|D-D_1-D_2\|\le3w$. The traces against $A$ and $I-A^\natural$
change by at most $d_Z$.

Choose $\delta$ sufficiently small in terms of $\eta$ and the
fixed constants. Choose $\zeta,b,\sigma$ so small that
$\zeta+b+C\delta^{-2}\sigma\le\min(c_\delta,\delta/2,\delta c_{\rm rk}/2)$.
Then $d_Z\le c_\delta n$ since $m\le n$, and
$p_t\le(1-\delta)(p+\zeta m)+d_Z\le(1-\delta/2)p$.
Choose $w$, then $M$ as above. Finally make $\omega/(\delta w)$,
$\omega M$ and $\xi M$ sufficiently small. The trace outside
$A^\natural$ now gives \eqref{loc-rsupport}. Since $D\ge ND_0N$
and $D_0\le D+(1-\delta)^{-1}L_*$, we have
\[
 \tr R_t A\le\tr(I-D_0)NAN+C\delta m,\qquad
 R_t[z]\le(I-D_0)[z]+C\delta|x|^2 .
\]
Apply \textup{(E)} to obtain \eqref{loc-rtr} and \eqref{loc-rsparse}.
\end{proof}

\subsection{Separating scales and preserving earlier images}

The only extra images we need in \textup{(Z)} come from the last
index of each earlier group of levels. The projections at these
indices are still unknown. Fix a continuous cutoff $0\le g\le1$
equal to one on $[0,4q]$ and zero from $6q$ onwards. By the
observation following Lemma~\ref{loc-bss} there are localized
contractions $Y_i$ with at most $C_1m_i$ columns such that
\[
                      g(Q_i)^2\le C Y_iY_i^*. \tag{V}
\]
Here $C_1$ is independent of the support and localization bounds.

We describe how to choose the groups. Omit initial zero values
of $m_j$. The running maxima $\mu_j=\max_{i\le j}m_i$ satisfy
$\mu_j\le C m_j$ by \eqref{dimmono}, whose proof uses only the
localization lemma and the witnesses for $m_i$. Starting at $u_0=2$,
prepare $L$ successive intervals $(u_a,u_{a+1})$. Given $u_a$,
put $R_a=C\,u_a^L$. Prescribe the trace tolerances for a ratio
bound $R_a$ within each group, dividing the required errors by
$R_a$. Also prescribe the operator error in \textup{(Z)} small
enough to allow a factor $C\sqrt L$ below. This gives a common
column allowance $b_a>0$ in Lemma~\ref{loc-backward}, independent
of the early support bounds. Take
\[
          u_{a+1}>\max\{u_a,\,C C_1 L/b_a\}.
\]
At most $L-1$ ratios $\mu_{j+1}/\mu_j$ occur. Choose an interval
containing none of them and start a new group at each ratio at
least $u_{a+1}$. Within a group the ratio of any two reference
dimensions is at most $R_a$, by multiplication of successive
ratios. For $i$ in a strictly earlier group than $j$,
$m_i\le C m_j/u_{a+1}$.

At level $j$ concatenate, for each earlier group with last index $i$,
the matrices
\[
                 S_jT_j\cdots S_{i+1}T_{i+1}Y_i .
\]
There are at most $b_a m_j$ columns in total. The matrix has range
in $\ker L_j$ and norm at most $\sqrt L$. Divide by $\sqrt L$ and
use \textup{(Z)}, or the estimate on $(I-P_j)S_jT_j$ in the bounded
case. By \textup{(V)} this makes
\[
       \|(I-P_j)S_jT_j\cdots S_{i+1}T_{i+1}g(Q_i)\|
\]
as small as prescribed. By \eqref{loc-rsupport},
$\|(I-g(Q_i))P_i\|_{\HS}^2\le\eta_i m_i\le R_a\eta_i m_s$
for every starting index $s$ in the group ending at $i$.
The forward choices of degree bounds and trace tolerances cover
the finite list of intervals. The backward choices of projections
use the allowance for the interval actually selected.

The thresholds $M(k,\eta)$ for this finite list can be fixed before
the accuracy $\xi$ in Lemma~\ref{loc-minimax}. In \textup{(E)}
the degree bound is uniform over $P_+$, and \textup{(U)} requires
only injectivity. Thus $k_t,\mathcal K_t$ and the degree bounds can
be chosen in increasing order of $t$, although the matrices are
constructed backwards. See Section~\ref{sec:order} for the full order.

\section{Complemented families of columns}\label{sec:carrier}

We choose matrices $B_t$ so that
\[
 E_{-1}=0,\qquad E_t=[T_tE_{t-1},B_t],\qquad 0\le t<L,
\]
have singular values in a fixed compact subinterval of $(0,\infty)$.
We call the columns introduced by $B_t$ the carriers born at $t$.
The main estimate \eqref{carrier:forced} controls the variation of
least squares coefficients as the subspaces $\operatorname{ran}E_t$
change.

\subsection{Data and selection principle}

We work with the matrices of Section~\ref{sec:local}. Put
$Q_{-1}=I$, $A_{-1}=0$, $N_t=I-T_t^2$ and recall
$W_t=I-T_t$, $R'_t=W_t-Q_t$. Thus
\[
 0\le Q_t\le W_t\le C_q Q_t,\qquad
 N_t\ge W_t,\qquad N_t=2Q_t+2R'_t-W_t^2.
\]
We write the second energy inequality on early inputs as
\begin{equation}\label{eq:carrier-euler}
 M_t=Q_t-H T_t Q_{t+1}T_t,\qquad
 M_t[x]\ge c_q\bigl(|W_tx|^2+|Q_tx|^2+R'_t[x]\bigr)-\tau|x|^2 .
\end{equation}
Set
\[
 a_t=\rank A_t,\qquad \mathfrak g_t=\tr A_t(I-A_{t-1}),\qquad
 b_t=\tr A_t Q_t^2,\qquad d_t=\mathfrak g_t+b_t .
\]
Choose $c_*'>0$ small in terms of $q,H$ alone. The regular selection
threshold $\delta_L>0$ may depend on $L$.
At $t$ select regular columns if $d_t\ge\delta_L m_t>0$, and
auxiliary columns if $t\ge1$ and $a_{t-1}\le c_*' m_{t-1}$ with
$m_{t-1}>0$. The two tests are independent. The respective column
counts will satisfy
\begin{equation}\label{eq:carrier-yield}
    e_t^{\rm reg}\ge\theta d_t-\Lambda_t,\qquad
    e_t^{\rm aux}\ge\theta' m_{t-1}-\Lambda_t
\end{equation}
whenever the family in question is called for. The positive densities
are independent of $L$, and the losses $\Lambda_t$ are fixed before
$k_{t+1}$. A family not called for is empty.

We use the theorem of Marcus, Spielman and Srivastava~\cite[Theorem~1.4]{MSS}.
For independent finitely supported random vectors $v_i$ satisfying
$\sum_i\mathbb E v_i v_i^*\le B I$ and $\mathbb E|v_i|^2\le a$,
some realization has
\begin{equation}\label{carrier:MSS}
                 \big\|[v_i]_i\big\|\le\sqrt B+\sqrt a .
\end{equation}
Indeed, split the positive difference from $BI$ into deterministic
outer products with squared vector norms at most $a$, rescale and
apply their theorem. Zero cases are immediate.

Take $H$ large in terms of $q$, fix $0<\theta_0\le H^{-1}$ and
choose $0<\nu\le H^{-2}\sqrt{\theta_0}$, all independently of
$L$. The errors $\tau,\varepsilon$ can be prescribed for fixed $L$.
For $|x|\le1$ and $|x-x'|\le u\le1$ the error in
any form $D[x]$ is bounded by $3u\|D\|$. In particular the cost
in \eqref{eq:carrier-euler} is at most $C_q(1+H)u$.

\subsection{A simultaneous choice from one matrix at each level}

Write $D_t^0=N_t^{1/2}$. The isometry $\mathcal I_t$ sends $v$
to the final value $x_{L-1}$ and the list of defects
$(D_j^0x_{j-1})_{0\le j<L}$ for the sequence which is zero before
$t$, has $x_t=v$, and satisfies $x_j=T_jx_{j-1}$ afterwards.
Isometry follows by telescoping squared norms. We shall use
\begin{equation}\label{carrier:lifted}
 \left\|\sum_t\mathcal I_t
       (Q_{t-1}^2+Q_t^2+W_t^2)\mathcal I_t^*\right\|\le C
\end{equation}
with an absolute constant. In fact for $z=(a,(z_j))$ put
$y_{L-1}=a$, $y_{t-1}=T_ty_t+D_t^0 z_t$. Then
$y_t=\mathcal I_t^*z$ for $t\ge0$. Since $D_t^0$ commutes with $T_t$,
\[
 |y_{t-1}|^2\le |y_t|^2-\tfrac12|D_t^0 y_t|^2+3|z_t|^2 .
\]
Here $|Q_ty_t|,|W_ty_t|\le|D_t^0 y_t|$, and
\[
 |Q_{t-1}y_t|\le |Q_{t-1}y_{t-1}|+|W_ty_t|+|z_t|.
\]
Summing the first inequality above bounds both $\sum_t|D_t^0y_t|^2$
and $|y_{-1}|^2$ by $C|z|^2$, which proves \eqref{carrier:lifted}.

\paragraph{Regular columns.}
At a level used for regular selection take $F=\phi(Q_t)$, where
$\phi$ is continuous, equal to one up to $2q$, zero from $3q$ on
and takes values in $[0,1]$. Put
\[
 C_t^0=F(Q_{t-1}^2+Q_t^2)F,\qquad A=(C_t^0)^{1/2}.
\]
Thus
\[
 \tr C_t^0\ge q^2\mathfrak g_t+b_t\ge q^2 d_t,\qquad
 C_t^0\le C_q(Q_{t-1}^2+Q_t^2).
\]
Indeed $F^2\ge A_t$ and $Q_{t-1}^2\ge q^2(I-A_{t-1})$, while
$|Q_{t-1}Fx|\le|Q_{t-1}x|+(2q)^{-1}|Q_t x|$.
The contraction $C_t^0/2$ is localized and supported on $Q_t\le3q$.
Applying \textup{(L)} of Lemma~\ref{loc-minimax} gives
\[
 H\tr(Q_{t+1} C_t^0)\le C q\tr C_t^0+\tau m_t
                         \le C' q\tr C_t^0
\]
provided $2\xi\le\tau\le q^3\delta_L$, with absolute $C,C'$.

Use the coordinate projection $J_{\rm loc}$ of that lemma, with
$\rank J_{\rm loc}\le d m_t$ and $d\ge1$. Since $A$ is supported on
$Q_t\le3q$, $A=AJ_{\rm loc}$. Discard the columns $v=Ae_i$ with
$H Q_{t+1}[v]>8 C' q|v|^2$ and those with $|v|^2<\lambda$, where
$0<\lambda=\lambda_t\le \min(1/4,q^2\delta_L/(8d))$.
The two deletions cost at most $\tr C_t^0/8$ each.
Replace each retained column $v$ by $\lceil |v|^2/\lambda\rceil$
copies divided by the square root of that number. Thus the new
matrix $V_t$ has
\[
 V_tV_t^*\le C_t^0,\qquad
 \tr(V_t V_t^*)\ge \tfrac14 q^2d_t,\qquad
 \lambda/2\le |V_te_i|^2\le\lambda .
\]
The energy bound still holds for each copy. The replication has
bounded degree since $\|C_t^0\|\le2$, so $V_t$ is localized.

We use a finite incidence construction to combine the columns
without losing the sparse estimates. Choose a large prime $p=p_t'$
and put $r=\lceil\lambda p\rceil$, with $\lambda p\ge1$.
Partition the copies into blocks of $p^2$, omitting a final remainder.
In each block identify the positions with the plane over the field
of $p$ elements. Take all lines in $r$ distinct directions. Each
point lies on $r$ lines, and two distinct points share at most one.
On a line $\ell$ take independent uniform signs and form
\[
 u_\ell=r^{-1/2}\sum_{i\in\ell}\epsilon_{\ell,i} e_i,\qquad
 v_\ell=V_tu_\ell .
\]
We have $1/4\le\mathbb E|v_\ell|^2\le1$,
$\mathbb E|v_\ell|^4\le3(\mathbb E|v_\ell|^2)^2$ by expansion,
and $H\mathbb E Q_{t+1}[v_\ell]\le 8C'q$.
Cauchy--Schwarz gives probability at least $1/12$ for
$|v_\ell|^2\ge\mathbb E|v_\ell|^2/2$. Hence by Markov's inequality
the event
\[
             c\le |v_\ell|\le C,\qquad
             H Q_{t+1}[v_\ell]\le C q
\]
has probability bounded below by an absolute positive constant for
appropriate absolute $c,C$. Condition separately on this event on
each line, keeping the lines independent.

Apply \eqref{carrier:MSS} simultaneously over all regular levels to
the vectors
\[
         \mathcal I_t v_\ell\ \oplus\ \sqrt{\lambda_t}\,u_\ell,
\]
placing the second components for different levels in orthogonal
summands. Their squared norms are bounded since
$\lambda_t |u_\ell|^2=\lambda_t p/r\le1$.
Before conditioning, $\sum_\ell\mathbb E u_\ell u_\ell^*\le I$
at each level by the incidence count. Conditioning increases each
expected outer product by at most an absolute factor in the positive
order. Thus the two diagonal covariance blocks are bounded by $C_q I$
and $CI$, respectively, by \eqref{carrier:lifted} and the bound on
$V_tV_t^*$. Twice their block diagonal sum dominates the full covariance.
For the resulting matrices $U_t^0=[u_\ell]_\ell$ and
$\widetilde B_t^{\rm reg}=V_tU_t^0$ we have
\[
 \big\|[\mathcal I_t\widetilde B_t^{\rm reg}]_t\big\|\le C_q,
 \qquad \|U_t^0\|\le C_q/\sqrt{\lambda_t}.
\]
If there are $N$ copies, the count is
$pr\lfloor N/p^2\rfloor\ge\lambda_t(N-p^2)
\ge q^2 d_t/4-\lambda_t p^2$ by the trace and column bounds.

For any signs, the matrix $U_t^0(U_t^0)^*$ has diagonal at most one
and off-diagonal entries bounded in modulus by $1/r$. Consequently
$|(U_t^0)^*z|^2\le 2|z|^2$ on $r$-sparse $z$. If $\kappa_t$ is the
prescribed incoming support bound, this gives
\begin{equation}\label{eq:carrier-probe}
 |(\widetilde B_t^{\rm reg})^*T_t x|
 \le C_q(|Q_{t-1}x|+|Q_t x|+|W_tx|)+\varepsilon |x|
 \quad (|\supp x|\le \kappa_t).
\end{equation}
Indeed, approximate $V_t^*T_t$ in operator norm to accuracy
$c_q\sqrt{\lambda_t}\,\varepsilon$, then choose $p$ so that $r$
covers the image support of the approximation. The bound on
$\|U_t^0\|$ is independent of $p$. Use
$|V_t^*T_tx|^2\le C_t^0[T_tx]$ and
$|Q_iT_tx|\le |Q_ix|+|W_tx|$ for $i=t-1,t$.
The new matrices are localized, as each incidence matrix has
degree at most $p$.

\paragraph{Auxiliary columns.}
At an auxiliary level $t=s+1$ let $V$ witness $m_s$.
Thus $.99 I\le V^*V\le1.01 I$, the degree of $V$ is at most
$\mathcal K_s$, and $Q_t[V]\le\Delta m_s/H$. In particular the
projection $P$ onto its range satisfies $P\le2VV^*$, whence
\[
 a_t\ge\tr P A_t\ge(1-2\Delta/(qH))m_s,\qquad
 \mathfrak g_t\ge a_t-a_s\ge m_s/2.
\]
Take $V'=g(Q_s)V$ for a continuous cutoff $0\le g\le1$ equal to zero
up to $q/2$ and one from $q$ onwards. Then
\[
 \|V'-V\|_{\HS}^2\le2a_s,\qquad
 Q_t[V']\le2\Delta m_s/H+4a_s\le3\Delta m_s/H
\]
if $c_*'\le\Delta/(4H)$. Apply \eqref{eq:carrier-euler} to the
columns of $V'$, whose sparse approximations are available from the
preceding level. Using $W_t^2\le C_q Q_t$ gives
\[
 H Q_{t+1}[T_tV']\le (3\Delta/H+\varepsilon)m_s,\qquad
 \|T_tV'-V\|_{\HS}^2\le 4a_s+C_q\Delta m_s/H .
\]
Take $H$ large and $\varepsilon\le q$. The number of columns
changed from $V$ by more than $1/4$ is at most $m_s/4$, by the
second inequality. By the first, at most $m_s/4$ columns have
$H Q_{t+1}$-energy above $8q$. Keep the other columns as
$\widetilde B_t^{\rm aux}$. For all $y$,
\begin{equation}\label{eq:carrier-aux}
 |(\widetilde B_t^{\rm aux})^*y|
       \le C_q(|Q_{t-1}y|+|W_ty|)
\end{equation}
by $|g(u)|\le 2u/q$ and $T_t=I-W_t$.
Thus \eqref{eq:carrier-probe} holds for these columns too, and
\eqref{carrier:lifted} bounds their combined lifted synthesis norm
by $C_q$.

\subsection{Euclidean bounds under propagation}

Write $\widetilde B_t$ for the union of the two families. For a column
$v$ born at $t$ put $v^{(t)}=v$ and $v^{(u)}=T_uv^{(u-1)}$ for
$t<u<L$. Iterating \eqref{eq:carrier-euler} on sparse approximations
to these columns gives
\begin{equation}\label{eq:carrier-column-loss}
     Q_u[v^{(u-1)}]\le Cq H^{-(u-t)}
                  \qquad (t<u\le L).
\end{equation}
The first step is the individual energy bound and the accumulated
additive errors can be taken below $qH^{-L}$. As
$N_u\le 2W_u\le C_q Q_u$, the loss of squared length is at most
$C_q q/(H-1)$. For large $H$ the final lengths are therefore bounded
below by an absolute constant. Scale each column at birth so its
final length is one. This changes all bounds by absolute factors.

For coefficients $w=(w_t)$ put $x_{-1}=0$ and
$x_t=T_tx_{t-1}+\widetilde B_t w_t$ with the rescaled matrices. Write
\[
 \mathcal V w=\sum_t\mathcal I_t\widetilde B_t w_t,\qquad
 \mathcal Z w=(\sqrt{Q_t}\,x_{t-1})_{0\le t\le L}.
\]
Then $|\mathcal V w|^2=|x_{L-1}|^2+\sum_{t<L}N_t[x_{t-1}]$.
Since $Q_t\le N_t$ for $t<L$ and $Q_L\le I$, we get
$\|\mathcal Z\|\le\|\mathcal V\|\le C_q$. On each coordinate vector
$e$, \eqref{eq:carrier-column-loss} gives
$|\mathcal Z e|^2\le Cq/(H-1)$. Likewise
$|\mathcal V e|^2$ equals the squared length at birth. Thus the
columns of the map $w\mapsto(\mathcal Vw,\sqrt{H/q}\,\mathcal Zw)$
have an absolute norm bound.
Group the columns separately by level and type into groups of fixed
size $r_1$, discarding incomplete groups. Choose one uniformly and
independently in each group. The total covariance is bounded by
$C_{H,q}I/r_1$. Choose $r_1\ge C_{H,q}$. Then
\eqref{carrier:MSS} gives an absolute bound $K$ for the combined
matrix after this restriction.

The synthesis matrix $U$ at the final level now has unit columns
and $\|U\|\le K$. Apply \eqref{carrier:MSS} to the columns of
$(K^2I-U^*U)^{1/2}$ in groups of fixed size $r_2$ as before.
On the selected indices the final Gram matrix is bounded below by
\[
       \bigl(K^2-(K/\sqrt{r_2}+\sqrt{K^2-1})^2\bigr)I\ge I/2
\]
for sufficiently large $r_2$. Write $Y_t=[T_tY_{t-1},Y_{t,t}]$ for
the resulting partial matrices with $Y_{-1}=0$. Then
\begin{align}
 \|Y_t\|&\le K,\qquad Y_t^*Y_t\ge I/2
                    &&(0\le t<L), \label{eq:carrier-partial}\\
 \|\sqrt{Q_t}\,Y_{t-1}\|&\le\eta:=K\sqrt{q/H}
                    &&(0\le t\le L). \label{eq:carrier-age}
\end{align}
Indeed, for inputs supported through $t$ the later defects and
the final value together have squared norm $|x_t|^2$. The lower
bound follows by contractivity of all the subsequent $T_u$.
These estimates persist under isometric restrictions acting
separately on each birth level.

\subsection{Simultaneous selection for all sparse inputs}

\begin{lemma}\label{lem:carrier-selection}
Let a finite row set be partitioned into groups of size $r$.
Consider a finite list of matrices $V$ on this row set, each with
$\|V\|\le M$, where $M\ge1$. Prescribe a support bound $k$ for
each matrix. For every $e>0$ and all sufficiently large $m$ there is
a selection $\Lambda$ of one row per group such that for every
matrix in the list and every $k$-sparse vector $x$,
\begin{equation}\label{eq:carrier-clip}
 \sum_{i\in\Lambda}\min\{|(Vx)_i|^2,M^2 |x|^2/m\}
 \le r^{-1}|Vx|^2+e |x|^2 .
\end{equation}
The value of $m$ may vary with the matrix. Its required lower bound
depends only on that matrix's $k$, on $M,r,e$, and on the number of
matrices, independently of the support bounds for the other matrices.
\end{lemma}

\begin{proof}
Choose one index independently and uniformly in each group and put
$D_i=1_\Lambda(i)-1/r$. By homogeneity it suffices to test unit
vectors. We may assume $k\ge1$. For $j\ge0$ put
$h_j=M2^{-j}/\sqrt m$ and
\[
 \psi_j(z)=\min(|z|^2,h_j^2)-\min(|z|^2,h_{j+1}^2).
\]
The functions $\psi_j$ are $2h_j$-Lipschitz and vanish for
$|z|\le h_j/2$. Fix small positive parameters $\alpha,\beta$ and
let $\gamma_j=\beta 2^{-j}h_j/(1000M^2\sqrt k)$.
At scale $j$ delete the entries of $V$ of modulus below $\gamma_j$
and round each nonzero coordinate of $x$ to a point of a
$\gamma_j/M$-net of the unit disk with at most $(CM/\gamma_j)^2$
points. The resulting values $z_i$ satisfy
\[
 |z_i-(Vx)_i|\le3\sqrt k\,\gamma_j.
\]
Indeed deletion costs at most $\gamma_j\|x\|_1$ per row and the
row norms after deletion are at most $M$. If either $\psi_j(z_i)$
or $\psi_j((Vx)_i)$ is positive, then $|(Vx)_i|>h_j/4$. There are at
most $16M^2/h_j^2$ such rows. Thus the error in
$\sum_iD_i\psi_j((Vx)_i)$ from both operations is at most
$C\beta 2^{-j}$.

On the column indices of the truncated matrix form a graph by
joining distinct columns whose supports meet. Its maximum degree is
at most $(M/\gamma_j)^4$, since each row and column has at most
$(M/\gamma_j)^2$ remaining entries. Test every connected set of at
most $k$ columns and every assignment of net values to this set.
For such a test let $z_i$ denote the resulting values and let $n$
count the rows on which $\psi_j(z_i)>0$. If $n>0$, define the bad
event by
\[
 \sum_i D_i\psi_j(z_i)>\alpha n h_j^2+\beta 2^{-j}/k .
\]
This centered sum depends on at most $n$ independent groups, with
each group contribution ranging over an interval of length at most
$h_j^2$. Hoeffding's inequality~\cite{Hoeffding} bounds the
probability of the event by
\[
 \exp\left(-2\alpha^2 n-
              \frac{4\alpha\beta 2^{-j}}{k h_j^2}\right).
\]
For a fixed matrix and scale at most
$\exp(C k\log(Cr M/\gamma_j))$ events involve a given group.
Indeed, one can start at any of at most $r(M/\gamma_j)^2$ columns
meeting the group. A depth-first traversal of a spanning tree
describes each connected set in at most $2k$ steps. Including the
possible net values gives the asserted count. A component occurring
in several larger supports has to be tested only once.

Assign to each event the square root of the displayed probability
bound as its weight. At each group the sum of the weights for one
matrix is at most
\[
 \sum_{j\ge0}\exp\left(C k\log(CrM/\gamma_j)
          -\frac{2\alpha\beta m2^j}{kM^2}\right).
\]
Since $\log(1/\gamma_j)=O_{M,\beta,k}(1+\log m+j)$, this tends to
zero as $m$ increases. Choose each threshold to make the sum
less than $\alpha^2/(8N)$, where $N$ is the list length.

Join events if they use a common group. Every weight is less than
$1/2$, so for an event involving $n$ rows the product of one minus
the weights of its neighbors is at least $\exp(-n\alpha^2/4)$.
This is at least the weight of the event itself. Hence its probability
is at most its weight times the product over its neighbors. The
asymmetric Lov\'asz local lemma~\cite{LLL} gives a choice avoiding
all bad events for any finite number of scales. Since the set of
choices is finite, one choice works for all scales.

For a fixed support, decompose the rounded test at each scale into
at most $k$ connected components. Their row supports are disjoint
even when a selection group meets several of them. Thus we can add
the event bounds over these components. If $n_j$ denotes the total
number of active rows at scale $j$, then
\[
 \sum_j n_j h_j^2\le C|Vx|^2,
\]
because each counted row satisfies $|(Vx)_i|>h_j/4$ and the $h_j$
decrease geometrically. Including the rounding errors, the total
upper deviation is at most $C\alpha M^2+C\beta$. Choose
$\alpha,\beta$ so that this is at most $e$. Summing the telescoping
series of the $\psi_j$ and using
$\sum_i\min(|(Vx)_i|^2,h_0^2)\le |Vx|^2$ proves
\eqref{eq:carrier-clip}.
\end{proof}

\subsection{The final restriction}

Test the following three matrices at every $t$, padding rows with
zeros outside the indicated birth levels,
\[
 Y_{t,t}^*T_t,\qquad Y_{t,t}^*Q_{t+1}T_t,\qquad
 Y_{t-1}^* T_t Q_{t+1}T_t .
\]
The matrices have norm at most $K$. Form groups of size $r_3$
within each birth level and type, dropping incomplete groups.
Apply Lemma~\ref{lem:carrier-selection} to these restricted rows,
with support bound $\kappa_t$ and clipping parameter $m=h_t$ at
test level $t$. Write $V$ for any of the three matrices and
$h=Vx$. Among the selected rows, the entries with
$|h_i|\le K|x|/\sqrt{h_t}$ have combined norm at most
$r_3^{-1/2}|Vx|+\sqrt e\,|x|$. There are at most $h_t$ others
since $|Vx|\le K|x|$.

For $0<\omega<1$ put $N=\lceil\omega^{-2}\rceil$. At each birth
level $t$ apply Lemma~\ref{walsh} with this $N$ and $k=h_t$.
Write $l'_t=Nm$ for the output dimension of its isometry.
For each type split the selected rows into blocks of length $l'_t$,
discarding the incomplete block. On a full block the isometry has
rank $l'_t/N\ge\omega^2l'_t/2$ and its adjoint has norm at most
$2\omega$ on $h_t$-sparse vectors.

Let $U'$ denote the resulting isometric embedding into the original
coefficient space of the $Y_t$, including the selected row restrictions.
Write, on the coordinates born by level $t$,
\[
 E_t=Y_t U'=[T_t E_{t-1},B_t],\qquad
 G_t=E_t^*E_t,\qquad L_t=E_t G_t^{-1} E_t^*,\qquad S_t=I-L_t ,
\]
where $E_{-1}=0$, $L_{-1}=0$ and $S_{-1}=I$. In particular \eqref{eq:carrier-partial}
and \eqref{eq:carrier-age} hold with $E$ in place of $Y$. The
regular columns of $B_t$ lie in $Q_t\le3q$ and the auxiliary ones
have the form $T_t V''$ with $\|V''\|\le C$, since all restrictions
preserve types and the normalizations have bounded size.

For the first two tests, $(U')^*Vx$ has norm at most
$(r_3^{-1/2}+2\omega)|Vx|+\sqrt e\,|x|$ by the two parts of the
clipping estimate. By \eqref{eq:carrier-probe} and
\eqref{eq:carrier-partial}, on $\kappa_t$-sparse $x$ we obtain
\begin{align}
 |B_t^*T_t x|&\le\nu\bigl(|Q_{t-1}x|+|Q_t x|+|W_tx|\bigr)
                           +\varepsilon |x|,\label{eq:carrier-new1}\\
 |B_t^*Q_{t+1}T_t x|&\le\nu |Q_{t+1}T_t x|
                           +\varepsilon |x|.\label{eq:carrier-new2}
\end{align}
Here we choose $r_3$ large and $\omega$ small in terms of $q,H,\nu$
and then take $e$ sufficiently small in terms of $\varepsilon,H$.

For the third test the block lengths were fixed at earlier levels.
We use polarization on the blocks with large entries to obtain
\begin{equation}\label{eq:carrier-old}
 H|E_{t-1}^*T_tQ_{t+1}T_tx|
 \le |E_{t-1}^* Q_t x|+\eta\sqrt{M_t[x]+\tau|x|^2}
       +H\nu |Q_{t+1}T_tx|+\varepsilon |x| .
\end{equation}
Mark all blocks containing a selected entry above the threshold.
On the unmarked blocks use the clipping estimate, which accounts
for the last two terms. Test the marked blocks against a unit vector
$w$ supported there and set $z=E_{t-1}w$. Then
\[
 H\langle z,T_tQ_{t+1}T_tx\rangle
            =\langle z,Q_t x\rangle-\langle z,M_t x\rangle .
\]
By \eqref{eq:carrier-age}, $M_t[z]\le Q_t[z]\le\eta^2$.
On the joint coordinate support of $x$ and a sparse approximation
to $z$ we have $M_t+\tau I\ge0$ by \eqref{eq:carrier-euler}.
If $|z-z'|\le\zeta\le1$ for this approximation, then
$(M_t+\tau I)[z']\le\eta^2+K^2\tau+C(1+H)\zeta$.
Thus Cauchy--Schwarz on the joint support gives
\[
 |\langle z,M_t x\rangle|\le
  (\eta+K\sqrt\tau+C\sqrt{(1+H)\zeta})\sqrt{M_t[x]+\tau|x|^2}
       +(K\tau+(1+H)\zeta)|x|.
\]
Since $M_t\le Q_t\le I$, the excess over the term with coefficient
$\eta$ is at most $C_H(\sqrt\tau+\sqrt\zeta)|x|$. Choose this and
the clipping error $H\sqrt e\,|x|$ below $\varepsilon|x|/2$ each,
and add the bounds on the two sets of blocks. This proves
\eqref{eq:carrier-old} even after deleting arbitrary final columns,
since $w$ may be taken in the retained space.

\paragraph{Sizes and order of choices.}
Before constructing level $t$ take $\kappa_t$ large enough for $k_t$
and all incoming tests, including the columns of $V'$ and the
propagated columns in \eqref{eq:carrier-column-loss}. Include images
of $k_t$-sparse inputs by $S_{t-1}$ and $E_{t-1}$, the products
$S_{t-1}T_{t-1}\cdots S_sT_s$ on $\kappa_s$-sparse inputs for $s<t$,
and all earlier projected columns in Section~\ref{sec:estimates}.
Use bounded-degree approximations to the prescribed accuracy.
Choose $h_t$ by Lemma~\ref{lem:carrier-selection}.
If $D$ bounds the degree of the required approximation of $Y_{t-1}$,
the sparse support bound for \eqref{eq:carrier-euler} can now be taken
at least
\[
                  \kappa_t+h_t D\max_{u<t}l'_u .
\]
The second term covers all marked blocks in the polarization and
is absent for $t=0$. No support bound at a later level enters $h_t$.

Given the current localization bounds, first fix $\lambda_t$ and
approximate $V_t^*T_t$ as in \eqref{eq:carrier-probe}. Then choose
$p_t'$ and $l'_t$. All signs, permutations and restrictions above
respect the resulting degree bounds. In particular $E_t$, $G_t^{-1}$
and $L_t$ are localized with bounds fixed at this stage, using
polynomial approximation to $1/u$ on $[1/2,K^2]$. Over at most
$L$ successive contractions, replacement by approximants of accuracy
$\zeta$ costs at most $L\zeta(1+\zeta)^L$ in operator norm.
One may thus prescribe all approximation errors before fixing the
successive support bounds.

Each of the three group selections retains at least the preceding
count divided by $r_i$, less one, at each level and type.
The block restriction retains a fraction at least $\omega^2/2$
up to a loss of $l'_t$. The initial counts were at least
$q^2d_t/4-\lambda_t(p_t')^2$ and $m_{t-1}/2$, respectively.
Thus \eqref{eq:carrier-yield} holds with
\[
 \theta=\frac{q^2\omega^2}{8r_1r_2r_3},\qquad
 \theta'=\frac{\omega^2}{4r_1r_2r_3},\qquad
 \Lambda_t=4+(p_t')^2+2l'_t ,
\]
with the same parameter bounds available even at unused levels.

\subsection{An estimate for projected paths}

We shall use the same estimate with a changing input and with a
further projection. Write $|\cdot|$ for Hilbert--Schmidt norm on
matrices and $\|b\|_w^2=\sum_t H^{t-s}|b_t|^2$ on the indicated
index range. On $s\le t<L$ consider matrices with $m$ columns and
\[
 X_{t+1}=T_t X_t-l_t-r_t+f_t,\qquad L_t l_t=l_t.
\]
Assume the columns of $X_t$ for $t<L$ have norm at most one
and admit sufficiently accurate $\kappa_t$-sparse approximations.
Set $\alpha_t^2=M_t[X_t]+\tau m$ and $\alpha_L^2=Q_L[X_L]$.
For $0<\tau<1$, use a tolerance at most $\tau/4$ in
\eqref{eq:carrier-euler} and \eqref{eq:carrier-old} and take the
approximation errors below $c_q\tau/(1+H)$. With $c_q$ small
enough this gives
\[
 |W_tX_t|+|Q_tX_t|+\sqrt{R'_t[X_t]}\le C_q\alpha_t.
\]
The three estimates \eqref{eq:carrier-new1}--\eqref{eq:carrier-old}
then hold for $X_t$ with the square root replaced by $\alpha_t$
and additive error $\varepsilon\sqrt m$, by applying the estimates
to individual columns and taking the Euclidean sum. Choose the
initial errors sufficiently small also in terms of $\varepsilon$.

Put $c_t=E_{t-1}^*Q_t X_t$ through $t=L$ and
\[
 \begin{gathered}
 A=\|(\alpha_t)_{s\le t\le L}\|_w,\qquad
 B^2=Q_s[X_s]+\theta_0|Q_{s-1}X_s|^2,\qquad
 G=\|(c_t)_{s\le t\le L}\|_w,\\
 R=\|r\|_w,\qquad Z=\|l\|_w,\qquad F=\|f\|_w .
 \end{gathered}
\]
Assume $\sum_{s\le t<L} H^{t+1-s} Q_{t+1}[r_t]\le C q R^2+\delta_0^2$
with $C$ absolute. We have
\begin{align}
 A^2&\le B^2+C\sqrt H G Z+C q R^2+C_q\sqrt H A F+\delta^2
       \notag\\
 &\qquad {}+2\sum_{s\le t<L}H^{t+1-s}
          |\tr(r_t^* Q_{t+1} T_t X_t)| .\label{carrier:telescope}
\end{align}
If, in addition, $E_{t-1}^*X_t=0$ and $l_t=L_tT_tX_t$ for $s\le t<L$,
then
\begin{equation}\label{carrier:forced}
 G+Z\le C_q H^{-1/2}(A+B+R)+C_q F+\delta .
\end{equation}
One may take $\delta=C_{q,H}\delta_0+\varepsilon'\sqrt m$
for any $\varepsilon'>0$ by decreasing $\tau,\varepsilon$ at fixed $L$.

To prove \eqref{carrier:telescope}, write $Q=Q_{t+1}$,
$y=X_{t+1}$ and $v=T_tX_t$. Since $y+l_t-f_t=v-r_t$,
\[
 Q[y]-Q[v]\le
  2\tr((f_t-l_t)^*Q y)-2\tr(r_t^*Qv)+Q[r_t].
\]
The first term is at most
$2|f_t|\,|Q y|+2\sqrt2 |l_t|\,|c_{t+1}|$,
since $l_t=E_tz_t$ with $|z_t|\le\sqrt2|l_t|$.
Multiply by $H^{t+1-s}$ and sum. The left side is
$A^2-Q_s[X_s]-\tau m\sum_{t=s}^{L-1}H^{t-s}$.
For the right side use $|Q y|\le C_q\alpha_{t+1}$, also at $L$
since $Q_L^2\le Q_L$. Cauchy--Schwarz gives precisely
\eqref{carrier:telescope} if $\tau\sum_{t=s}^{L-1}H^{t-s}\le(\varepsilon')^2$.

For \eqref{carrier:forced}, the old coordinates of $E_t^*T_tX_t$
equal $-E_{t-1}^*N_tX_t$
by orthogonality. Using $N_t=2Q_t+2R'_t-W_t^2$ with
$\|\sqrt{R'_t}E_{t-1}\|+\|W_tE_{t-1}\|\le C_q\eta$, we bound the
old entries by $2|c_t|+C_q\eta \alpha_t$. The new entries are controlled
by \eqref{eq:carrier-new1}. The Gram lower bound therefore gives
\begin{equation}\label{eq:carrier-pilot-z}
 |l_t|\le C|c_t|+C_q(\eta+\nu)\alpha_t+
        C\nu |Q_{t-1}X_t|+\varepsilon\sqrt m .
\end{equation}
For $t>s$ use
\[
 |Q_{t-1}X_t|\le C_q \alpha_{t-1}+|l_{t-1}|+|r_{t-1}|+|f_{t-1}|.
\]
For $t=s$ the bound is $\theta_0^{-1/2}B$. Hence
\[
 Z\le C G+C_q\eta A+
 C_q\nu\big(\theta_0^{-1/2}B+\sqrt H(A+Z+R+F)\big)+e_* ,
\]
where $e_*=C_H\varepsilon\sqrt{m\sum_{s\le t<L}H^{t-s}}$.

To estimate $G$, first note that $|c_s|\le\eta B$ by
\eqref{eq:carrier-age}. For the other indices use
\[
 c_{t+1}=E_t^*Q_{t+1}(T_t X_t-l_t-r_t+f_t).
\]
The old and new coordinates of the first term are controlled by
\eqref{eq:carrier-old} and \eqref{eq:carrier-new2}, respectively.
For the other terms use
$\|Q_{t+1}^{1/2} E_t\|\le\eta$ and
$|Q_{t+1}^{1/2} l_t|\le\sqrt2\eta |l_t|$. Thus
\begin{align*}
 G&\le\eta B+H^{-1/2}(G+\eta A)
   +2\sqrt H\,\nu\|(Q_{t+1}T_tX_t)_t\|_w\\
 &\qquad {}+\sqrt{2H}\eta^2 Z+
             C\eta(\sqrt q R+\delta_0)+\sqrt H\,\eta F+e_* .
\end{align*}
In the term with $\nu$ it suffices to write
$T_tX_t=X_{t+1}+l_t+r_t-f_t$, giving the bound
$C_q H^{-1/2}A+Z+R+F$ for the norm.
Substitute this estimate for $G$ into the one for $Z$.
Since $\nu\le H^{-2}\sqrt{\theta_0}$ and $\eta=K\sqrt{q/H}$,
\[
 G+Z\le C_qH^{-1/2}(G+Z+A+B+R+\delta_0)+C_qF+C e_*.
\]
Take $C_q H^{-1/2}\le1/2$ and $e_*$ sufficiently small in terms
of $\varepsilon'\sqrt m$. This proves \eqref{carrier:forced}.

\subsection{Synthesis and coefficient recovery}

We first deduce an estimate for any vector path $x_0,\dots,x_L$.
Let $M=\max_t|x_t|$, and suppose that
$\sigma_{k_t}(x_t)\le \epsilon M$ for $t<L$, where $\epsilon>0$ is sufficiently
small for the fixed $L$. Then
\begin{equation}\label{sparsepath}
 N(x_L)^2+\sum_{t<L}H^t\big(|W_tx_t|^2+|Q_tx_t|^2\big)
 \le C_{q,H}\left(|x_0|^2+\sum_{t<L}H^t |x_{t+1}-T_tx_t|^2\right).
\end{equation}
Indeed, normalize the parenthesis on the right to one, the zero
case being trivial. Then $M\le1+(1-H^{-1})^{-1/2}\le3$ by
contractivity. Use \eqref{carrier:telescope} with $X_t=x_t/3$,
$s=0$, $l_t=r_t=0$, $f_t=X_{t+1}-T_tX_t$ and $\delta\le1$.
This gives $A^2\le C+C_q\sqrt H A$, bounding the sum on the
left and $H^L D[x_L]$. Now
$x_{t+1}-x_t=3f_t-W_tx_t$ and
$\sigma_{k_t}(x_L)\le |x_L-x_t|+\epsilon M$.
Apply \eqref{hardy}, choosing $\epsilon^2\sum_{t<L}H^t\le1$.
This proves \eqref{sparsepath}.

Let $E=E_{L-1}$, $\mathcal A=(E^*E)^{-1}E^*$, and use the coefficient
gauge
\[
 \|u\|_{\mathcal K}^2=\rho(u)^2+\sum_{t<L}H^t|u_t|^2
\]
where $u_t$ denotes the coordinates born at $t$. By the partition
comparison of Section~\ref{sec:conventions}, this is uniformly equivalent
to the Euclidean sum of the gauges $\rho_t$ on the birth levels.
The algebraic identities
\begin{equation}\label{eq:carrier-inverse}
             \mathcal A E=I,\qquad E\mathcal A=L_{L-1}
\end{equation}
will be used together with
\begin{align}
 N(Eu)^2&\le C_{H,q}\|u\|_{\mathcal K}^2 ,
                              \label{eq:carrier-synthesis}\\
 \|\mathcal A x\|_{\mathcal K}^2
 &\le C_{H,q}\left(\rho(x)^2+
         \sum_{t<L}H^t|W_tx|^2\right).
                              \label{eq:carrier-analysis}
\end{align}

For synthesis normalize $\|u\|_{\mathcal K}=1$. Let $u^{[t]}$ keep
the intersection of the first $k_t$ coordinates in decreasing order
of modulus with those born by $t$, breaking ties consistently. Put $u^{[-1]}=0$ and at the
last step use $u^{[L-1]}=u$. Then
\[
 \sum_{t<L}H^t |u^{[t]}-u^{[t-1]}|^2
       \le \sum_{t<L} H^t |u_t|^2+ H\rho(u)^2 .
\]
Indeed, each coordinate entering after its birth contributed to
the tail at the preceding cut. Put $x_0=0$,
$x_{t+1}=E_t u^{[t]}=T_t x_t+h_t$, where
$h_t=E_t(u^{[t]}-u^{[t-1]})$, so $\sum H^t|h_t|^2\le C_H$.
For $1\le t<L$, $u^{[t-1]}$ has support size at most $k_{t-1}$.
By localization of $E_{t-1}$ and separation of the cuts we obtain
$\sigma_{k_t}(x_t)\le \epsilon |u^{[t-1]}|/\sqrt2\le\epsilon |x_t|$ for the
tolerance in \eqref{sparsepath}. Apply that estimate with
$x_L=Eu$ to prove \eqref{eq:carrier-synthesis}.

For recovery normalize $|x|=1$, take nested best $k_t$-term
approximations $x_t$ to $x$ and put $x_L=x$. Split each approximation
by the orthogonal projection available at its level, writing
\[
 w_0=0,\qquad w_t=G_{t-1}^{-1}E_{t-1}^*x_t\quad(1\le t\le L),
 \qquad X_t=S_{t-1}x_t=x_t-E_{t-1}w_t .
\]
Pad $w_t$ by zero on the remaining levels. For
$h_t=x_{t+1}-T_tx_t$ the construction gives the exact recurrences
\[
 X_{t+1}=T_t X_t-L_tT_t X_t+S_t h_t,\qquad
 w_{t+1}-w_t=G_t^{-1}E_t^*(T_tX_t+h_t).
\]
Indeed $T_tE_{t-1}w_t=E_t w_t$ on the padded coordinates. Put
$D_0^2=\rho(x)^2+\sum_{t<L}H^t|W_tx|^2$. Then
$\sum H^t|h_t|^2\le C D_0^2$, by writing
$h_t=x_{t+1}-x_t+W_t x_t$ and using $|x-x_t|=\sigma_{k_t}(x)$.

Apply \eqref{carrier:forced} and \eqref{carrier:telescope} with
$s=0$, one column, $r_t=0$, $f_t=S_t h_t$. The input $X_t$ is
orthogonal to $E_{t-1}$ and admits the required sparse approximation
by the choice of $\kappa_t$. Since $B\le\sqrt2$, $F\le C D_0$
and $D_0\ge1$, taking $\delta\le1$ gives
\[
 G+Z\le C_q H^{-1/2}A+C_qD_0,\qquad
 A^2\le C_q H^{-1/2} A^2+C_{q,H}(D_0^2+A D_0).
\]
Taking $H$ large gives $A+Z\le C_{q,H} D_0$. As $E_t^*=E_t^*L_t$
and $\|G_t^{-1}E_t^*\|\le\sqrt2$, the second recurrence yields
\[
           \sum_{t<L} H^t |w_{t+1}-w_t|^2\le C_{q,H}D_0^2 .
\]
In particular \eqref{hardy} controls $\sum_{t<L}H^t |w_L-w_t|^2$.
This bounds the birth weights of $w_L$ because $w_t$ vanishes on
the coordinates born at $t$. Also $w_t$ is approximable on $k_{t+1}$
coordinates for $0\le t<L-1$, by applying a bounded-degree approximation
of $G_{t-1}^{-1}E_{t-1}^*$ to $x_t$ when $t\ge1$. Thus
$\sigma_{k_{t+1}}(w_L)\le |w_L-w_t|+\varepsilon$, where
$\varepsilon^2\sum_{t<L} H^t\le1$ may be imposed. The initial tail
and the Euclidean term are bounded by $|w_L|\le\sqrt2$.
Since $w_L=\mathcal A x$, this proves \eqref{eq:carrier-analysis}.

\section{Removing the additional quadratic forms}\label{sec:impulses}

We remove the forms $H^tK_t$ by adjoining the same weighted
coordinate space to both sides of an isomorphism. The allocation in
Section~\ref{sec:allocation} needs bounds on the number of auxiliary
coordinates required at a single level and their minimum total weight
through that level. We obtain both bounds independently of $J$.

\begin{theorem}\label{impulse:theorem}
Fix $H>1$, $C_0\ge0$, integers $J,L\ge1$ and
$\varepsilon_{\rm imp}>0$. Choose successively separated cuts as in Section~\ref{intro}.
At level $t$ one may use all localization and support bounds
through that level to specify the next cut $k_{t+1}$ for $t<L-1$.
These bounds must be independent of the input dimensions.
Let $V$ be a Euclidean space with coordinate groups $V_b$,
$0\le b\le L$. Write
\[
 V_{\le a}=\bigoplus_{b\le a}V_b,\qquad p_a=\dim V_{\le a},
\]
with $V_{\le a}=0$ for $a<0$. For $0\le t<L$ let $0\le K_t\le C_0I$
on $V_{\le t-J}$, extended by zero to $V$. No localization of
$K_t$ is required. Set
\[
 N_{\mathrm{can}}(x)^2=\rho(x)^2+\sum_b H^b|x_b|^2,\qquad
 G(x)^2=N_{\mathrm{can}}(x)^2+\sum_{t<L} H^t K_t[x].
\]
For each coordinate vector $e$ of $V_{\le t-J}$ suppose that we are
given a test path
\[
 \xi^{t,e}_r\in V_{\le r-J}\quad(t\le r\le L),\qquad \xi^{t,e}_t=e.
\]
For $r<L$ suppose that for each prescribed $\omega>0$ there is
a support bound $k_r^\xi$ available before level $r$ such that
\[
 \sigma_{k_r^\xi}(\xi^{t,e}_r)\le\omega(1+|\xi^{t,e}_r|)
 \qquad(t\le r,\ e\in V_{\le t-J}\text{ a coordinate vector}).
\]
Define
\[
 D_t=\sum_e\sum_{r=t}^{L-1} H^{r-t}
     \left(K_r[\xi^{t,e}_r]+|\xi^{t,e}_{r+1}-\xi^{t,e}_r|^2\right).
\]
There are nonnegative integers
$n_{s,d}$, $0\le d\le s<L$, such that
\begin{align}
 \sum_d n_{s,d}&\le C(D_s+\varepsilon_{\rm imp} p_{s-J}),\label{impulse:count}\\
 \sum_{s\le t}\sum_d H^d n_{s,d}
 &\le C\left(\sum_{s\le t}H^s\tr K_s+
 H^t D_t+\varepsilon_{\rm imp} H^t p_{t-J}\right).\label{impulse:prefix}
\end{align}
The constant $C$ in these two estimates depends only on $H$ and $C_0$.

Give the auxiliary space $U$ a group of $n_{s,d}$ coordinates for
each $(s,d)$. Assign to each coordinate $\nu$ of this group any
weight $H^{a_\nu}$ with $d\le a_\nu\le s$. Set
\[
 N_U(u)^2=\rho(u)^2+\sum_\nu H^{a_\nu}|u_\nu|^2.
\]
Then there is an isomorphism
\[
 (V,G)\oplus_2(U,N_U)\oplus_2\ell_2^{r_0}
 \ \simeq\ (V,N_{\mathrm{can}})\oplus_2(U,N_U)\oplus_2\ell_2^{r_0}
\]
with bounds depending only on $H,C_0,J$. The integer $r_0$ is
bounded in terms of the finite parameters and localization bounds
already chosen, independently of the input dimensions.
\end{theorem}

\subsection{Backward recursion}

The following construction proves Theorem~\ref{impulse:theorem}.
In this section $C,c$ denote absolute constants.

Rounding $a_\nu$ down to integers changes each weight by a factor
at most $H$. Choose a sufficiently large absolute $\eta\ge4$ and set
$\delta=\eta^{-2}$. Let $m$ be the least positive integer for which
\[
 \beta=H^{1/m}=(1-h)^{-1},\qquad 2\eta h\le1/4 .
\]
Subdivide the $L$ levels into $N_*=mL$ steps. At step $i$ write
$s=\lfloor i/m\rfloor$ and let $P_i$ project onto $V_{\le s-J}$.
Put $F_i=K_s$ at the last step of level $s$ and $F_i=0$ elsewhere.
Fix $\alpha=h^2/(10(C_0+1))$. For paths set
\[
 \Delta f_i=f_{i+1}-f_i,\qquad
 \|f\|_b^2=\sum_{i<N_*}\beta^i|f_i|^2 .
\]
Summation over steps ends at $N_*-1$. For any path $f$,
Cauchy--Schwarz gives
\[
 \max_i |f_i|^2\le 2h^{-1}(|f_0|^2+\|\Delta f\|_b^2),
 \qquad \sum_i\beta^i\le H^L/h .
\]
We prescribe the local error $\omega>0$ after fixing $L$.
Each use of sparsity has a support bound specified before its step.
For passing to sparse approximations we use
$|T[x]-T[y]|\le\|T\||x-y|(|x|+|y|)$ for self-adjoint $T$.

Starting from $A_{N_*}=0$, we construct localized $0\le C_i\le 2hP_i/(1+h)$ and put
\[
 A_i=C_i+\alpha F_i,\qquad 0\le A_i\le 2hP_i,\qquad
 E_i=P_iA_{i+1}P_i .
\]
We require that every sparse $x\in P_iV$ satisfy
\begin{align}
 \beta E_i[(I-C_i)x]+c|C_i x|^2
       &\le C_i[x]+\omega |x|^2,\label{impulse:forward}\\
 \beta E_i[(I-\eta C_i)x]+c\eta |C_i x|^2
       &\le C_i[x]+\omega |x|^2,\label{impulse:fast}\\
 C_i[x]+c|C_i x|^2&\le \beta E_i[x]+\omega |x|^2.
 \label{impulse:backward}
\end{align}
Take $c=1/2$. For the model $R=\beta E(I+\beta E)^{-1}$
on $P_iV$, where $E=E_i$, we have $\beta E=R(I-R)^{-1}$
and $0\le R\le 2hI/(1+h)$. For $\mu=1,\eta$ we have
\[
 R-\beta E(I-\mu R)^2
 =R^2\big((2\mu-1)I-\mu^2R\big)(I-R)^{-1}
 \ge c\mu R^2.
\]
Also $\beta E-R=R^2(I-R)^{-1}\ge R^2$. Thus the model satisfies
all three inequalities without error. The residuals obtained by
subtracting the right sides from the left sides are convex in $C_i$.

Apply Lemma~\ref{loc-common} on the active space with
$B=2h$ and the single function $u\mapsto\beta u/(1+\beta u)$.
Each polynomial inequality contains $E$ at most once in every
monomial. We obtain the three bounds and $0\le C_i\le 2hP_i/(1+h)$,
with localization uniform over all later matrices. In particular
$C_i+\alpha F_i\le 2hP_i$. Take $C_i=0$ if $P_iV=0$.

\paragraph{A common perturbation estimate.}
For a path $x$, a starting step $l$ and $1\le\mu\le\eta$, put
\[
 \mathcal L_{\mu,l}(x)
 =\sum_{i\ge l}\beta^i\big(c\mu|C_i x_i|^2+\alpha F_i[x_i]\big).
\]
Write $C_{N_*}=F_{N_*}=0$. For arbitrary $v_i\in V$ we have
\begin{equation}\label{impulse:perturb}
 \sum_{i\ge l}\beta^{i+1}
 \big|A_{i+1}[x_{i+1}+v_i]-A_{i+1}[x_{i+1}]\big|
 \le \tfrac12\mathcal L_{\mu,l}(x)
       +C\mu^{-1}\sum_{i\ge l}\beta^i|v_i|^2 .
\end{equation}
Indeed, for each index $j$, the mixed term is bounded by
\[
 2|\langle A_j y,v\rangle|
 \le \tfrac12\big(c\mu|C_j y|^2+\alpha F_j[y]\big)
      +\big(2/(c\mu)+2\alpha C_0\big)|v|^2 .
\]
Use $\alpha C_0\le h^2$, $\|A_j\|\le 2h\le 1/(4\mu)$ and
$\beta\le2$. This works on the full space, including coordinates
newly active at $i+1$.

Suppose $x_i\in P_iV$ is sparse for $l\le i<N_*$. Multiply
\eqref{impulse:backward} by $\beta^i$ and use
$E_i[x_i]=A_{i+1}[x_i]$. Summing, with $\mu=1$ and
$v_i=-\Delta x_i$ in \eqref{impulse:perturb}, gives
\begin{equation}\label{impulse:path}
 \beta^l A_l[x_l]+\tfrac c2\sum_{i\ge l}\beta^i |C_i x_i|^2
 \le C\sum_{i\ge l}\beta^i
       \big(\alpha F_i[x_i]+|\Delta x_i|^2+\omega |x_i|^2\big).
\end{equation}

Fix $ms\le l<m(s+1)$. For each coordinate vector $e$ of
$V_{\le s-J}$ set $x_i=\xi^{s,e}_r$ at every step $i\ge l$
of level $r$ and $x_{N_*}=\xi^{s,e}_L$. Then $x_l=e$, and
only the last step of each level contributes to the $F_i$ and
difference terms. Summing over $e$ and dividing by $\beta^l$ gives
\begin{equation}\label{impulse:trace}
 \tr A_l\le C_H(D_s+\omega_L p_{s-J}).
\end{equation}
Here $\omega_L>0$ is arbitrary. Indeed a sparse approximation
in \eqref{impulse:backward} costs at most $C\omega(1+|x_i|^2)$
for $\omega\le1$, using coordinate restrictions within $P_iV$.
As $\max_r|\xi^{s,e}_r|^2\le C_H(1+\sum_{r\ge s} H^{r-s}
|\Delta\xi^{s,e}_r|^2)$, the total error after division is at most
$C_H\omega H^L h^{-1}(p_{s-J}+D_s)$. Choose the coefficient
below $\min(1,\omega_L)$.

\paragraph{Prefix traces.}
Take $l=m(t+1)-1$. Summing \eqref{impulse:backward} over the
active coordinate vectors gives
\[
 \tr A_i+c\tr C_i^2\le\alpha\tr F_i+\beta\tr A_{i+1}
                       +\omega p_{\lfloor i/m\rfloor-J}.
\]
Multiply by $\varpi_i=\sum_{j=0}^i\beta^j$ and sum over $0\le i<l$.
Since $\varpi_i-\beta \varpi_{i-1}=1$ with $\varpi_{-1}=0$ and
$\beta^i\le \varpi_i\le\beta^i/h$, this yields
\[
 \sum_{i<l}\big(\tr A_i+c\beta^i\tr C_i^2\big)
 \le h^{-1}\left(\beta^l\tr A_l+
    \sum_{i<l}\beta^i(\alpha\tr F_i+\omega p_{t-J})\right).
\]
For $i<l$, Cauchy--Schwarz gives
\[
 2\tr(E_i C_i)\le\tr C_i^2+\tr A_{i+1}^2
 \le\tr C_i^2+2\tr C_{i+1}^2+2\alpha^2 C_0\tr F_{i+1}.
\]
At $l$ both $\tr C_l^2$ and $\tr(E_l C_l)$ are at most
$2h\tr A_l$. Thus
\eqref{impulse:trace} and $\beta^l\le H^{t+1}$ give
\begin{equation}\label{impulse:trace2}
 \sum_{i\le l}\tr\big(C_i+\beta^i(C_i^2+E_i C_i)\big)
 \le C_{H,h}\Big(\sum_{s\le t} H^s\tr K_s+
 H^tD_t+\omega_L H^t p_{t-J}\Big).
\end{equation}
Only active dimensions through level $t$ enter this estimate.

\subsection{Blocks with prescribed covariance}

Fix a large integer $M$ in terms of $\delta$, then
$0<\tau<1$ in terms of the counting error. Split the columns
of $C_i^{1/2}$ indexed by $P_iV$ into blocks of length $b$,
padding the last with zeros if needed. The length $b=b_i$ is
a sufficiently large power of two, allowed to depend on the
support bound and error at step $i$. For each block $W$ put
\[
 t_W=\|W\|_{\HS}^2+\tau b,\qquad
 n_W=\lceil M t_W\rceil,\qquad
 \pi_W=E_i[W]/t_W\le 1 .
\]
Choose $b$ with $M\tau b\ge1$, so $Mt_W\le n_W\le 2Mt_W$.
For this block make $n_W$ groups. Each group $\ell$ has parameter
$\pi_\ell=\pi_W$ and $b$ candidates
\[
 a_{\ell,r}=n_W^{-1/2}W\Sigma_\ell h_r,\qquad 1\le r\le b ,
\]
where $\Sigma_\ell$ is a diagonal sign matrix and $h_r$ are
the columns of a Hadamard matrix with entries $\pm1$.
By $\sum_r h_r h_r^*=bI$, for every choice of signs,
\begin{equation}\label{impulse:expectation}
 \sum_\ell b^{-1}\sum_{r=1}^b a_{\ell,r}a_{\ell,r}^*
       =\sum_W WW^*=C_i .
\end{equation}
Every matrix obtained by taking one candidate from each group
at step $i$ is localized. It is the product of $C_i^{1/2}$ with
a block diagonal matrix of block sizes at most $b$ by $4Mb$ and
entries bounded by one.

Put $S_{\mu,i}=I-\mu C_i$. For any $\omega_1>0$ we can choose signs
so that, for all candidates $a=a_{\ell,r}$,
\begin{align*}
 |a|^2&\le 2/M,\qquad E_i[a]\le\pi_\ell/M+\omega_1,\\
 |\langle E_i a,a_{\ell',r'}\rangle|&\le\omega_1
             \quad(\ell'\ne\ell),\qquad
 |\langle E_i a,S_{\eta,i}e_j\rangle|\le\omega_1
             \quad\text{for all }j .
\end{align*}
Take all signs independent and uniform. For $a=a_{\ell,r}$ from
$W$, $\mathbb E aa^*=WW^*/n_W$. Thus
$\mathbb E|a|^2\le 1/M$, ${\mathbb E}(E_i[a])\le\pi_\ell/M$,
and the mixed terms have mean zero even for distinct groups
from the same block. Each quadratic form in the signs has matrix
norm at most $(M\tau b)^{-1}$ and rank at most $2b$, by
$\|W\|,\|E_i\|\le1$. For a linear form the squared coefficient
norm is at most $(M\tau b)^{-1}$. The Hanson--Wright and Hoeffding
inequalities \cite{RV,Hoeffding} bound each failure probability
by $C\exp(-c_1 b)$ for $c_1=c_1(M,\tau,\omega_1)>0$.

For a fixed $W$,
\[
 \sum_{W'}\|W^*E_iW'\|_{\HS}^2\le b,\qquad
 \sum_j |W^*E_i S_{\eta,i}e_j|^2\le b ,
\]
since $\sum_{W'}W'W'^*=C_i\le I$ and $\|W\|_{\HS}^2\le b$.
A mixed event is impossible if its summand is at most
$\omega_1^2(M\tau)^2$ in the first sum or $\omega_1^2M\tau$
in the second, as $|n_W^{-1/2}\Sigma_\ell h_r|\le(M\tau)^{-1/2}$.
Thus each group can interact with at most $O(b)$ blocks and
$O(b)$ indices $j$. Allowing $O_M(b)$ groups per block and $b^2$
candidate pairs, at most $O(b^4)$ possible events use any one
group. Each event involves at most two groups. The Lov\'asz local
lemma \cite{LLL} gives simultaneous success for $b$ sufficiently
large in terms of $M,\tau,\omega_1$, independently of dimension.

Let $B_i$ have one chosen column from each group. For every choice
and all sparse $y,d$, expansion gives
\begin{equation}\label{impulse:imp}
 E_i[S_{\eta,i}y+B_i d]\le E_i[S_{\eta,i}y]
   +\sum_\ell\pi_\ell |d_\ell|^2+\omega(|y|^2+|d|^2).
\end{equation}
Indeed if both support sizes are at most $k$, the total error
is bounded by $\omega_1(\|d\|_1^2+2\|d\|_1\|y\|_1)$, so take
$\omega_1\le\omega/(2k)$. We extend this estimate to approximate
inputs only after obtaining a bound for $\|B_i\|$ independent of $b$.

\paragraph{Counting the groups.}
Groups from a padded block are extra Euclidean coordinates, assigned
weight $H^s$. There are at most $O_M(b)$ per step. Each remaining
group supplies a regular coordinate with least allowed exponent
\[
 d=\max(0,s+\lfloor\log_H\pi_\ell\rfloor)
\]
if $\pi_\ell>0$, and $d=0$ otherwise. Thus $H^d\le 1+H^s\pi_\ell$.
For any permitted exponent $a$, including on extra coordinates,
\begin{equation}\label{impulse:weight}
 \beta^i\pi_\ell\le H^2H^a,\qquad H^a\le\beta^i .
\end{equation}
Writing $\sum'$ for the sum over regular groups at step $i$, we have
\[
 \sum_\ell'1\le 2M(\tr C_i+\tau p_{s-J}),\qquad
 \sum_\ell'\pi_\ell\le 2M\tr(E_i C_i).
\]
Count the regular coordinates by $(s,d)$ to obtain $n_{s,d}$.
Summing the first bound over level $s$ gives \eqref{impulse:count}
by \eqref{impulse:trace}. For the prefix, sum both bounds with
coefficients $1,\beta^i$ through $l=m(t+1)-1$ and apply
\eqref{impulse:trace2}. As $\sum_{i\le l}p_{\lfloor i/m\rfloor-J}
\le\sum_{i\le l}\beta^i p_{t-J}\le h^{-1}H^{t+1}p_{t-J}$,
choosing $\tau,\omega_L\le\varepsilon_{\rm imp}$ suffices for
\eqref{impulse:prefix}. The counting constants depend only on
$H,C_0$, since $\eta,\delta,M$ are absolute and $m,h$ depend
only on $H$.

Let $r_0$ count the extra coordinates. Impose
$k_{s+1}\ge4M\sum_{i<m(s+1)} b_i$ for $s<L-1$. Then for $u$
on the extra coordinates,
$\sigma_{k_{s+1}}(u)^2\le\sum_{\nu:\,a_\nu>s}|u_\nu|^2$.
Summing the geometric series gives
$\rho(u)^2\le C_H\sum_\nu H^{a_\nu}|u_\nu|^2$. By the partition
comparison of Section~\ref{sec:conventions}, these coordinates
split off as $\ell_2^{r_0}$ after diagonal rescaling.

\subsection{Selection on a space of discrete paths}

Let $\mathcal H$ consist of paths $(f_i)_{i=0}^{N_*}$ in $V$ with
$\Delta f_i\in\operatorname{ran}C_i$, equipped with the Hilbert norm
\[
 \|f\|_{\mathcal H}^2
   =|f_0|^2+\sum_{i<N_*}
      \big(C_i[f_{i+1}]+|C_i^{-1/2}\Delta f_i|^2\big).
\]
Inverses act on the ranges. Evaluation at any index is contractive
by summing
\[
 |f_{i+1}|^2-|f_i|^2
 \le 2\langle\Delta f_i,f_{i+1}\rangle
 \le |C_i^{-1/2}\Delta f_i|^2+C_i[f_{i+1}].
\]
We choose the $B_i$ simultaneously so that
$\mathcal J f=(B_i^* f_{i+1})_{i<N_*}$ satisfies
\begin{equation}\label{impulse:disk}
 \left|\|\mathcal J f\|_2^2-\sum_i C_i[f_{i+1}]\right|
       \le\delta\|f\|_{\mathcal H}^2 .
\end{equation}

Lift each candidate by the adjoint of evaluation at $i+1$.
Its squared norm is at most $2/M$. By \eqref{impulse:expectation}
the sum of the mean outer products over groups represents the
second form in \eqref{impulse:disk}, hence has norm at most one.
To halve all groups of largest size $r>1$, pair their members
within each group. For every pair $a,b'$ independently take
$\sqrt{2/r}\,(a,\pm b')$ or $\sqrt{2/r}\,(b',\pm a)$
with equal probabilities on the doubled space. The expected sum
of outer products is $Q\oplus Q$, where $Q$ is the current sum of
group averages over groups being halved. As long as the total
covariance has norm at most two, complete this expectation to $2I$
by deterministic vectors of squared norm at most $8/(rM)$, splitting
spectral summands as needed. By \eqref{carrier:MSS} some realization
has covariance at most $(\sqrt2+\sqrt{8/(rM)})^2I$.
Subtract the completion. Both diagonal blocks are at most
$Q+C(rM)^{-1/2}I$, and their average is exactly $Q$, giving
the matching lower bound. Keep the members in the first block.
Since each power of two occurs at most once as largest size, the
total change is at most $C/\sqrt M$. Taking this below $\delta$
justifies the induction and proves \eqref{impulse:disk}.
By self-adjointness the corresponding bilinear error is bounded by
$\delta\|f\|_{\mathcal H}\|g\|_{\mathcal H}$.

\subsection{The discrete change of coordinates}

For $j\le N_*$ write $|x|_{C,j}^2=\sum_{i<j}C_i[x_i]$
and let $\|g\|_2$ denote the unweighted Euclidean sum norm.
We first record one estimate for all the test paths needed below.
Fix $1/4\le\lambda\le\eta$, start with $f_j=a$ and proceed from $j$
towards both endpoints. On edge $(i,i+1)$, in either direction,
use either of the updates
\[
 y=S_{\lambda,i}x+C_i^{1/2}g_i,\qquad
 y=(I+\lambda C_i)^{-1}(x+C_i^{1/2}g_i),
\]
where $x$ is the known endpoint and $y$ the new one. Then
\begin{equation}\label{impulse:test}
 \max_i |f_i|+\sqrt\lambda\bigl(|f|_{C,N_*}+\|\mathcal Jf\|_2\bigr)
    +\lambda^{-1/2}\|f\|_{\mathcal H}
 \le C(|a|+\lambda^{-1/2}\|g\|_2).
\end{equation}
Indeed, for either update, $\lambda\|C_i\|\le1/4$ gives
\[
 |y|^2+c\lambda C_i[x]\le |x|^2+C\lambda^{-1}|g_i|^2,\qquad
 |C_i^{-1/2}(y-x)|\le \lambda C_i[x]^{1/2}+|g_i|.
\]
For the first inequality expand the square, using
$(1-v)^2,(1+v)^{-2}\le1-v$ on $[0,1/4]$ and Young's inequality
for the mixed term. Also $C_i[y]\le 2C_i[x]+2\|C_i\|^2|g_i|^2$.
Summing on both sides of $j$, the bound on either endpoint
of each edge gives, with $D=|a|^2+\lambda^{-1}\|g\|_2^2$,
\[
 \max_i|f_i|^2+\lambda\sum_i(C_i[f_i]+C_i[f_{i+1}])\le CD,
 \qquad \|f\|_{\mathcal H}^2\le C\lambda D .
\]
Thus $\lambda\|\mathcal J f\|_2^2\le C(1+\delta\lambda^2)D$
by \eqref{impulse:disk}, proving \eqref{impulse:test}.

For $u=(u_i)_{i<N_*}$ on all auxiliary coordinates consider
$Z_0=0$, $Z_{i+1}=S_{\mu,i} Z_i+B_i u_i$, with $\mu=1$ or $\eta$.
Taking the first update with $\lambda=\mu$ backwards from $j$
and continuing homogeneously after $j$ gives
\[
 \langle Z_j,a\rangle+
 \sum_{i<j}\langle C_i^{1/2} Z_i,g_i\rangle
 =\sum_{i<j}\langle u_i,B_i^* f_{i+1}\rangle.
\]
Use \eqref{impulse:test} with $g=0$ and with $a=0$ to obtain
\begin{equation}\label{impulse:duhamel}
 \max_j|Z_j|+\sqrt\mu |Z|_{C,N_*}\le C\mu^{-1/2}|u| .
\end{equation}
In particular $\|B_i\|\le C$, independently of the block lengths.

For fixed input $z=(x,u)$ define
\[
 R_0=x,\quad Y_0=0,\quad
 R_{i+1}=S_{1,i}R_i-B_i u_i,\quad
 Y_{i+1}=S_{\eta,i}Y_i+B_i u_i,\quad X_i=R_i+Y_i .
\]
At terminal index $j$ set $r_i=0$ for $i\ge j$ and compute
\[
 r_i=S_{4,i}r_{i+1}+C_i X_i\quad(i<j),\qquad
 v=u+5\mathcal J r,\qquad U_jz=(X_j,v).
\]
We claim that, with an absolute constant,
\begin{equation}\label{impulse:hilbert}
 \|U_j\|+\|U_j^{-1}\|\le C,\qquad
 \|Y_j^{\rm op}\|\le C/\sqrt\eta,\qquad Y_j^{\rm op}z=Y_j .
\end{equation}
Indeed, \eqref{impulse:test} and \eqref{impulse:duhamel} give
$\max_i |X_i|+|X|_{C,N_*}\le C|z|$ and the asserted bound on $Y_j$.
Applying \eqref{impulse:test} to $r$ with $g_i=C_i^{1/2}X_i$
before $j$ gives
$\|r\|_{\mathcal H}+|\mathcal J r|\le C |X|_{C,j}$,
which proves the upper bound for $U_j$.

For the inverse, eliminate $u_i$ in favor of $v_i$. For $i<j$ this
gives the exact identity
\[
 \binom{\Delta R_i}{\Delta r_i}
 =\begin{pmatrix}-1&5\\-1&4\end{pmatrix}
    \binom{C_i R_i}{C_i r_i}
   +\binom{5C_i\Delta r_i+5(B_iB_i^*-C_i)r_{i+1}-B_i v_i}
           {4C_i\Delta r_i-C_iY_i}.
\]
The scalar matrix has distinct eigenvalues $(3\pm\sqrt5)/2$.
After a fixed diagonalization each equation has the form
$\Delta b_i=\lambda C_i b_i+\nu_i$. Start the second update
in \eqref{impulse:test} at index zero with $f_0=a$ and $g_i=0$ for $i\ge j$.
Summation gives
\[
 \langle b_0,a\rangle+\sum_{i<j}\langle C_i^{1/2}b_i,g_i\rangle
 =\langle b_j,f_j\rangle-\sum_{i<j}\langle \nu_i,f_{i+1}\rangle.
\]
The covariance error paired with $f$ costs at most
$\delta\|r\|_{\mathcal H}\|f\|_{\mathcal H}$, since $r$ vanishes
from $j$ onwards. Also
$\sum_i C_i[\Delta r_i]\le4h^2\|r\|_{\mathcal H}^2$.
The terms involving $v$ and $Y$ are bounded by
$|v|\,|\mathcal J f|+|Y|_{C,j}\|f\|_{\mathcal H}$
before multiplication by the fixed scalar coefficients.
Using $r_j=0$, $R_j=X_j-Y_j$ and \eqref{impulse:duhamel},
duality therefore gives
\[
 |x|+|R|_{C,j}\le
 C\bigl(|X_j|+|v|+\eta^{-1/2}|u|+(h+\delta)\|r\|_{\mathcal H}\bigr).
\]
For $D=|x|+|R|_{C,j}$ and $T=|X_j|+|v|$,
\[
 \|r\|_{\mathcal H}\le C(D+\eta^{-1}|u|),\qquad
 |u|\le |v|+C\|r\|_{\mathcal H}.
\]
Absorb $C\eta^{-1}|u|$ to get
$|u|+\|r\|_{\mathcal H}\le C(D+T)$. The preceding dual estimate
now reads
$D\le CT+C(\eta^{-1/2}+h+\delta)(D+T)$.
As $h\le1/(8\eta)$ and $\delta=\eta^{-2}$, a sufficiently large
absolute $\eta$ gives $|z|\le CT$. Equal dimensions give
invertibility.

\subsection{Weighted differences}

Take varying inputs $z_i$ and put $w_i=(X_i,v_i')=U_i z_i$,
$Y_i=Y_i^{\rm op}z_i$. Write $d_i$ for the block of auxiliary
coordinates of $z_i$ at step $i$. This block is identical for
$w_i$, since $U_i$ uses only earlier steps.
Assume $X_i,Y_i\in P_iV$ for $i<N_*$ and that $X_i,Y_i,d_i$
admit sparse approximations at step $i$ to accuracy
$\omega|z_i|$. The recursions give
\begin{align*}
 Y_{i+1}&=S_{\eta,i}Y_i+B_i d_i+Y_{i+1}^{\rm op}\Delta z_i,\\
 X_{i+1}&=S_{1,i}X_i-(\eta-1)C_iY_i+
                \operatorname{pr}_V U_{i+1}\Delta z_i .
\end{align*}
In particular the direct contributions of $B_i d_i$ cancel in $X$.
At fixed input $z_i$, the change in the backward path $r$ upon
extending the terminal index from $i$ to $i+1$ starts at $C_i X_i$
at index $i$ and evolves backwards by $S_{4,j}$ for $j<i$.
Applying \eqref{impulse:test} with a homogeneous forward extension
and restricting $\mathcal J$ to $j<i$ bounds the change in auxiliary
output by $C|C_iX_i|$. At $j\ge i$ that change is zero. Thus
\begin{equation}\label{impulse:motion}
 |(U_{i+1}-U_i)z_i|\le C(|C_iX_i|+\eta|C_iY_i|).
\end{equation}

Write
\[
 \mathcal K(a)=\sum_i\beta^i\alpha F_i[a_i],\qquad
 \mathcal D(d)=\sum_i\beta^i\sum_{\ell\text{ at }i}
                      \pi_\ell |(d_i)_\ell|^2 .
\]
Put $\mathcal R=\min_{f=z,w}(|f_0|^2+\|\Delta f\|_b^2)$.
By \eqref{impulse:hilbert}, $\max_i|z_i|^2\le C h^{-1}\mathcal R$.
The operators in \eqref{impulse:forward}--\eqref{impulse:backward}
and \eqref{impulse:imp} have absolute norm bounds, using
\eqref{impulse:duhamel} for $B_i$. Thus the weighted sum of the
local errors, including the sparse replacements, costs at most
$C\omega H^L h^{-2}\mathcal R$. Take $\omega\le h^2/(\eta H^L)$.

Both recursions have the form
$a_{i+1}=S_{\mu,i}a_i+B_i d'_i+e_i$, with $(\mu,d')=(\eta,d)$
for $Y$ and $(\mu,d')=(1,0)$ for $X$.
Writing $(Ca)_i=C_i a_i$, we have
\begin{equation}\label{impulse:energy}
 \mu\|Ca\|_b^2+\mathcal K(a)
 \le C\bigl(A_0[a_0]+\mathcal D(d')+\mu^{-1}\|e\|_b^2
             +\eta^{-1}\mathcal R\bigr).
\end{equation}
Indeed, $a_{i+1}-e_i$ lies in $P_i V$, so
\eqref{impulse:forward}, \eqref{impulse:fast} and \eqref{impulse:imp}
bound $\beta A_{i+1}[a_{i+1}-e_i]$ by
\[
 A_i[a_i]-\alpha F_i[a_i]-c\mu|C_i a_i|^2+
 C\sum_\ell\pi_\ell|(d'_i)_\ell|^2
\]
up to local errors. Multiply by $\beta^i$ and sum, using
\eqref{impulse:perturb} with $v_i=-e_i$ and $l=0$. Absorbing
$\mathcal L_{\mu,0}(a)/2$ proves \eqref{impulse:energy}.

For $Y$ the input $Y_{i+1}^{\rm op}\Delta z_i$ has norm at most
$C\eta^{-1/2}|\Delta z_i|$, and $Y_0=0$. Thus \eqref{impulse:energy}
for $Y$ and $X$ gives
\begin{align*}
 \eta^2\|CY\|_b^2
   &\le C\big(\eta\mathcal D(d)+\eta^{-1}\|\Delta z\|_b^2+\mathcal R\big),\\
 \|CX\|_b^2+\mathcal K(X)
   &\le C\big(|z_0|^2+\eta^2\|CY\|_b^2+\|\Delta z\|_b^2+\mathcal R\big).
\end{align*}
Conversely, \eqref{impulse:path} gives
$\|CX\|_b^2\le C(\mathcal K(X)+\|\Delta w\|_b^2+\mathcal R)$.
Set $\Phi(f)=|f_0|^2+\|\Delta f\|_b^2+\mathcal D(d)$ for either
path. Since $U_0=I$, the identity
$\Delta w_i=U_{i+1}\Delta z_i+(U_{i+1}-U_i)z_i$ and
\eqref{impulse:motion} give
\begin{align*}
 \Phi(w)+\mathcal K(X)&\le C\eta\Phi(z),\\
 \Phi(z)&\le C\big(\eta\Phi(w)+\mathcal K(X)\big)
                   +C\eta^{-1}\|\Delta z\|_b^2 .
\end{align*}
For the second inequality solve the identity for $\Delta z_i$
using \eqref{impulse:hilbert} and the converse bound on $\|CX\|_b$.
All these $C$ are absolute. Choose $\eta$ large enough also to
absorb the last term. This gives
\begin{equation}\label{impulse:comparison}
                         \Phi(z)\asymp\Phi(w)+\mathcal K(X).
\end{equation}

\subsection{The endpoint gauges}

Let $A(f)$ on the joint coordinate space denote $\rho(f)^2$ plus
the principal and auxiliary diagonal terms of weights $H^b,H^{a_\nu}$.
Prescribe either $z_{N_*}$ or $w_{N_*}$, write $f$ for the
corresponding path and $g$ for the other. At step $i$ of level $s$
take $f_i$ to be a best $k_s$-term approximation of $f_{N_*}$,
then delete the principal groups with $b>s-J$ and the auxiliary
coordinates with $a_\nu>s$. Obtain $g_i$ by applying $U_i$ or
$U_i^{-1}$ to $f_i$. Both maps split as the identity on the deleted
coordinates and an operator on their complement. Indeed, for $j<i$
the ranges of $C_j,B_j$ are contained in $P_iV$, and auxiliary
coordinates at $j$ have exponent at most $s$. Thus
$X_i,Y_i\in P_iV$ for $i<N_*$. The support bounds for applying
\eqref{impulse:comparison} are specified below.

We verify that
\[
             \Phi(f)\le C_{H,h,J} A(f_{N_*}),\qquad
             A(g_{N_*})\le C_{H,h}\Phi(g).
\]
For the first bound, the sum of step weights at level $s$ is at
most $mH^{s+1}$. In the sum of $\beta^i|f_i-f_{N_*}|^2$, deleting
a principal coordinate costs at most $C_{H,h}H^{b+J}$ times its
squared modulus and deleting an auxiliary one at most
$C_{H,h}H^{a_\nu}$ times its squared modulus. The approximation
errors are controlled by $\rho^2$. This also bounds the differences
by comparing both endpoints of an edge with $f_{N_*}$. For
$\mathcal D(d)$ use \eqref{impulse:weight}, since every $d_i$ is
a coordinate restriction of the corresponding block of $f_{N_*}$.

Conversely, \eqref{hardy} with base $\beta$ gives
\[
 \sum_{i<N_*}\beta^i|g_i-g_{N_*}|^2\le C_h\|\Delta g\|_b^2.
\]
Every coordinate of exponent $a\ge1$ vanishes at $ma-1$.
Sum the squares of the corresponding restrictions of
$g_{N_*}-g_{ma-1}$ with weights $H^a=\beta\cdot\beta^{ma-1}$.
For exponent zero use
$|g_{N_*}|\le |g_0|+h^{-1/2}\|\Delta g\|_b$.
For the tail at $k_{s+1}$, $s\le L-2$, localization gives
\[
 \sigma_{k_{s+1}}(g_{N_*})
 \le |g_{N_*}-g_{ms}|+\omega|f_{ms}|.
\]
Multiply the squared bounds by $H^{s+1}=H\beta^{ms}$ and sum.
The errors are bounded by $C\omega^2 H^{L+1}h^{-2}\Phi(g)$
since $|f_{ms}|\le C|g_{ms}|$. For $k_0$ use the Euclidean norm.

At the last step of each level $s$ we have $F_i=K_s$ and
$\beta^i=H^{s+1}/\beta$. Hence with
$Q(X)=\sum_s H^s K_s[X_{N_*}]$,
\[
 \mathcal K(X)\le C_{H,h,C_0}\bigl(Q(X)+\Phi(w)\bigr),\qquad
 Q(X)\le C_{H,h,C_0}\bigl(\mathcal K(X)+\Phi(w)\bigr),
\]
by $\|K_s\|\le C_0$ and \eqref{hardy}. Apply
\eqref{impulse:comparison} first with $f=z$, then with $f=w$.
Writing $\lesssim$ for bounds depending only on $H,C_0,J$, we get
\begin{align*}
 A(w_{N_*})+Q(X)&\lesssim\Phi(w)+\mathcal K(X)
       \lesssim\Phi(z)\lesssim A(z_{N_*}),\\
 A(z_{N_*})&\lesssim\Phi(z)\lesssim\Phi(w)+\mathcal K(X)
       \lesssim A(w_{N_*})+Q(X).
\end{align*}
The partition comparison and the rescaling of the extra coordinates
give the desired isomorphism by $U_{N_*}^{-1}$.

\paragraph{Order of choices.}
Fix $\eta$, then $\delta,m,M$, then the counting and local errors
for the given horizon. At the start of step $i$ in level $s$,
$U_i,Y_i^{\rm op}$ involve only earlier $C_j,B_j$ and coordinate
restrictions, so their localization bounds are known. The same holds
for $U_i^{-1}=(U_i^*U_i)^{-1}U_i^*$ by polynomial approximation on the spectral
interval from \eqref{impulse:hilbert}. Take $d_i^{\rm loc}$ to bound the
degrees of approximations to
\[
  \operatorname{pr}_V U_i,\quad Y_i^{\rm op},\quad
  Y_i^{\rm op}U_i^{-1}
\]
at accuracy $\omega/C$ with $C$ larger than the constant in
\eqref{impulse:hilbert}. For either choice of $f$ the support bound
$\max(1,d_i^{\rm loc})k_s$ covers $X_i,Y_i,d_i$ to accuracy $\omega|z_i|$,
since $f_i$ is $k_s$-sparse and $d_i$ is its restriction.
Include also $k_s^\xi$. Lemma~\ref{loc-common} now bounds the
localization of $C_i$ uniformly over $E_i$. The sign estimates use
only $\|E_i\|\le2h$, so $b_i$ and localization bounds for $B_i$
can be fixed next. In particular no degree bound for $K_t$ enters.

For $s<L-1$ choose $k_{s+1}$ large enough both for the padded blocks
and for the images of $k_s$-sparse inputs under bounded-degree approximations
to $U_{ms},U_{ms}^{-1}$ of accuracy $\omega$. These prescriptions
use bounds valid for every final selection satisfying
\eqref{impulse:disk}. With the bounds fixed, construct the $C_i$
backwards and make the joint selection on $\mathcal H$ last.
This proves Theorem~\ref{impulse:theorem}.\hfill$\square$

\section{Estimates along the sequence of subspaces}\label{sec:estimates}

Use the notation of Section~\ref{sec:carrier}. In addition to
$a_s=\rank A_s$, $\mathfrak g_s=\tr A_s(I-A_{s-1})$,
$b_s=\tr Q_s^2 A_s$ and $d_s=\mathfrak g_s+b_s$, put $v_s=\tr Q_s A_s$.
We write $\varepsilon$ for a tolerance that can be made arbitrarily
small for fixed $L,H,q$. Different occurrences may use smaller input
tolerances, as in Section~\ref{sec:conventions}. In this section $J$
denotes the delay in Theorem~\ref{impulse:theorem}. Its value will be chosen
after the density in \eqref{eq:carrier-yield} has been fixed.

\subsection{Dimensions and traces}
Set $a_{-1}=v_{-1}=0$ and write
\[
 \ell_s=\tr A_s(I-A_{s+1})\quad(0\le s<L-1),\qquad
 D_t^*=\sum_{s=0}^t H^s d_s .
\]
Cyclicity of trace gives
$a_{s+1}-a_s=\mathfrak g_{s+1}-\ell_s$.

In the trace pairing (L) of Lemma~\ref{loc-minimax}, the compression
of $H Q_{s+1}$ to $A_s$ can be replaced by $Q_s(I-Q_s)^{-1}$,
where the function on the right is extended continuously from
$[0,2q]$. The trace error is at most $\varepsilon m_s$ by
Lemma~\ref{loc-threshold}. Since $u/(1-u)\le u+2u^2$ there,
\[
 H\tr(Q_{s+1} A_s)\le v_s+2b_s+\varepsilon m_s .
\]
As $A_{s+1}$ commutes with $Q_{s+1}$,
\[
 \tr Q_{s+1}A_s
 \ge v_{s+1}-2q\,\tr A_{s+1}(I-A_s)+q\,\tr(I-A_{s+1})A_s .
\]
Thus for $s<L-1$,
\begin{equation}\label{balance}
 H(v_{s+1}+q\ell_s)
 \le v_s+2b_s+2Hq\,\mathfrak g_{s+1}+\varepsilon m_s .
\end{equation}

The reference dimensions satisfy
\begin{equation}\label{dimmono}
 a_s\le C m_s,\qquad
 m_i\le C m_s\quad(0\le i\le s<L),\qquad
 m_i\le C a_s\quad(i<s).
\end{equation}
The first bound is part of Lemma~\ref{loc-minimax}. To prove the last
one, take a family realizing $m_i$. Each column $y$ satisfies
$Q_{i+1}[y]\le 0.1/H$. Starting with $y_{i+1}=y$, put $y_{j+1}=T_jy_j$
until $j=s-1$. The columns admit sparse approximations before each
successive test. By \eqref{eq:carrier-euler}, the energy decreases by
a factor of at least $H$ per step up to an arbitrarily small additive
error. The loss of squared length at step $j$ is at most $C_q Q_j[y_j]$,
since $I-T_j^2\le2W_j\le C_q Q_j$. The geometric sum gives
$|y_s|^2\ge0.9$ and $Q_s[y_s]\le0.2/H$ for $H$ large enough.
The synthesis norm of the resulting columns is at most two.
Since $I-A_s\le Q_s/q$, summing $|A_s y_s|^2$ over these columns gives
$c m_i\le4a_s$. This also proves the middle bound.

We need both an ordinary sum and a weighted sum.
\begin{align}
 \sum_{j\le t}d_j&\le C_q a_t+C_q\varepsilon m_t,\label{masssum}\\
 H^t v_t+q\sum_{s<t}H^{s+1}\ell_s
 &\le C_q D_t^*+\varepsilon m_t .\label{vsum}
\end{align}
For the first, drop $\ell_s$ in \eqref{balance} and sum, using
$b_s\le2q v_s$ and $v_0\le2q\mathfrak g_0$. With $H>2(1+4q)$,
\[
 \sum_{s\le t}v_s\le 4q\sum_{s\le t}\mathfrak g_s+\varepsilon m_t .
\]
Since $Hq\ell_s\le H\tr(Q_{s+1}A_s)\le (1+4q)v_s+\varepsilon m_s$,
$\sum_{s<t}\ell_s\le (C/H)\sum_{j\le t}\mathfrak g_j+\varepsilon m_t$.
Use $a_t=\sum_{j\le t}\mathfrak g_j-\sum_{s<t}\ell_s$ to conclude.
For \eqref{vsum} multiply \eqref{balance} by $H^s$ and telescope.
In both sums \eqref{dimmono} allows us to take a smaller initial
error to obtain the stated final one.

Let $e_t$ count the columns of $B_t$. Cap each of the two
families at $\lfloor c_*d_t/2\rfloor$ columns, where $c_*$ is a
small constant independent of $L$. By $\mathfrak g_t\ge m_{t-1}/2$
when auxiliary carriers are chosen, \eqref{eq:carrier-yield} holds
with densities $\min(\theta,c_*/2)$ and $\min(\theta',c_*/4)$
and losses $\Lambda_t+1$. The Gram bounds and all three sparse
tests persist under restriction. By \eqref{masssum},
\[
 e_t\le c_*d_t,\qquad
 \rank L_t=\sum_{j\le t}e_j\le C_q c_*m_t\le n/4 .
\]
Choose $c_*$ before the delay $J$.

\subsection{The backward projections}

Set $S_t=I-L_t$, $P_L=S_{L-1}$, and write $p_t=\rank P_t$.
Choose $P_t\le S_t$ by backward induction using
Lemma~\ref{loc-backward} with output tolerance $\eta_t$,
distinct from $\eta$ in \eqref{eq:carrier-age}.
Set $R_t=S_t-P_t$. To verify the hypotheses at $t$ we shall use
only the projections $P_j$ for $j>t$.

For $0\le j\le L$ define the form
\[
             B_j^0[x]=Q_j[x]+\theta_0 |Q_{j-1}x|^2
\]
with $\theta_0,\nu$ as in Section~\ref{sec:carrier}. For $s<L$, once
$P_s,\dots,P_L$ have been constructed, we claim that every
$\kappa_s$-sparse $x$ with $L_{s-1}x=0$ satisfies
\begin{equation}\label{discount}
              |(I-P_s)x|^2\le C_q B_s^0[x]+\varepsilon |x|^2 .
\end{equation}
At $s=L$ the left hand side vanishes on $\ker L_{L-1}$ without any
sparsity assumption. For $s<L$ the proof also applies to unit ball
inputs within a sufficiently small prescribed distance of this sparsity class, with final error
$\varepsilon$ and exact orthogonality for the original input.
For sparse inputs normalize to $|x|=1$. Set
\[
 y_s=x,\qquad y_{j+1}=S_jT_j y_j,\qquad u_j=B_j^0[y_j],
 \qquad z_j=|(I-P_j)y_j|^2 .
\]
Then $L_{j-1}y_j=0$ and $y_j$ has the required sparse approximation
by the choice of $\kappa_j$. We have
\begin{equation}\label{stepmotion}
 |L_j T_j y_j|^2+|L_j y_j|^2+|y_{j+1}-y_j|^2
 \le C_q u_j+O(\varepsilon) .
\end{equation}
Indeed, $E_{j-1}^*y_j=0$, so the old entries of $E_j^* T_j y_j$
are $-E_{j-1}^*(I-T_j^2)y_j$. Their norm is at most
$2\|E_{j-1}\||W_j y_j|$. For the new entries apply
\eqref{eq:carrier-new1}. The lower Gram bound transfers the estimate
to $L_j T_j y_j$. Use $T_j=I-W_j$ and
$W_j^2\le W_j\le C_q Q_j$ for the other two terms.

By \eqref{eq:carrier-age} and the lower Gram bound,
$\|Q_{j+1}^{1/2}L_j\|^2\le Cq/H$. Hence
\begin{align*}
 Q_{j+1}[y_{j+1}]
 &\le 2Q_{j+1}[T_jy_j]+2(Cq/H)|L_jT_jy_j|^2
 \le C_q H^{-1}u_j+O(\varepsilon),\\
 |Q_j y_{j+1}|^2&\le C_q u_j+O(\varepsilon) .
\end{align*}
The first line uses \eqref{eq:carrier-euler}. The second follows
from \eqref{stepmotion} and $Q_j^2\le Q_j$.
On the other hand,
apply \eqref{loc-rsparse} at $y_j$ and use
\[
 I-\widehat F_jP_{j+1}\widehat F_j
 =I-\widehat F_j^2+\widehat F_j(I-P_{j+1})\widehat F_j .
\]
As $I-\widehat F_j^2\le C_q Q_j^2$, \eqref{stepmotion} bounds both
$|L_j y_j|^2$ and $|\widehat F_j y_j-y_{j+1}|^2$ by
$C_q u_j+O(\varepsilon)$. Thus for some $D_q\ge1$ independent of
$H,\theta_0$ and an arbitrarily small local error $a$,
\[
 u_{j+1}\le\lambda u_j+a,\qquad z_j\le D_q(u_j+z_{j+1})+a,\qquad
 \lambda=D_q(H^{-1}+\theta_0).
\]
Choose $D_q\lambda\le1/2$. Since $z_L=0$, substituting
$u_j\le\lambda^{j-s}u_s+2a$ into the recursion for $z$ yields
\[
 z_s\le2D_q u_s+(2D_q+1)a\sum_{j=s}^{L-1}D_q^{j-s}.
\]
This proves \eqref{discount} by prescribing $a$ after $L$.

We now verify that the induction can be carried out. At $s=t+1$,
apply \eqref{discount} to the columns of $S_t V/2$, where $V$
realizes $m_t$. Since $\|V\|\le2$ and
$\|Q_{t+1}^{1/2}L_t\|^2\le Cq/H$, we have
\[
 \|S_tV\|_{\HS}^2\ge .99m_t-4\rank L_t,\qquad
 Q_{t+1}[S_tV]\le 2\Delta m_t/H+(8Cq/H)\rank L_t .
\]
Consequently $\|P_{t+1}S_tV\|_{\HS}^2\ge m_t/2$ for small $c_*$,
large $H$ and small $\varepsilon$. Thus $p_{t+1}\ge m_t/8$.
At $t=L-1$ this follows directly from $P_L=S_{L-1}$.
For $0<m_t<M(k,\eta_t)$ every unit vector $y$ in
$\operatorname{ran}A^\natural\cap\ker L_t$ is supported on at most
$d M(k,\eta_t)$ coordinates by Lemma~\ref{loc-minimax}, since
$A^\natural\le A^+$.
In particular we may use \textup{(L)} at $yy^*$, obtaining
$H Q_{t+1}[y]\le Cq+\xi m_t\le C'q$ for $\xi M(k,\eta_t)\le q$.
For $t<L-1$ the estimate \eqref{discount} at $t+1$ gives
\[
 |(I-P_{t+1})y|^2\le C_q(q/H+\theta_0)+\varepsilon<1.
\]
For $t=L-1$ the left side is zero. This proves \textup{(U)}
using only the projections already constructed.

For the remaining hypotheses, put
$T_t^0=f(Q_t)(I-Q_t)$. This matrix has range in $A_t$ and
$\|T_t-T_t^0\|_{\HS}^2\le\xi m_t$. The old and auxiliary columns
have the form $T_t C$ with $\|C\|\le C'$ and the regular columns
lie in $Q_t\le3q$. The lower Gram bound therefore gives
\[
 \|(I-A_t)T_tE_{t-1}\|_{\HS}^2+
 \tr (I-1_{[0,4q]}(Q_t))L_t\le C\xi m_t.
\]
Also $E_tG_t^{-1/2}$ is a localized orthonormal basis of its
range. This verifies the hypotheses of Lemma~\ref{loc-backward},
including the case of the additional images of Section~\ref{sec:local}.

\subsection{The cost of dimension increments}

Let $u'_t=\tr A_t R_t$. The support and trace conclusions
\eqref{loc-rsupport} and \eqref{loc-rtr} give
\begin{align}
 \tr (I-A_t)(P_t+L_t)&\le C e_t+\varepsilon m_t,\label{spillover}\\
 u'_t&\le C\|(I-\widehat F_t)^{1/2} S_t A_t\|_{\HS}^2
       +C\|(I-P_{t+1})S_t A_t\|_{\HS}^2+\varepsilon m_t .
       \label{defecttrace}
\end{align}
The first is \eqref{loc-rsupport}. For the second use
\eqref{loc-rtr} with the expansion in the proof of \eqref{discount}.

Since $I-\widehat F_t\le C_q Q_t^2$, the first term on the right
of \eqref{defecttrace} is at most $C_q(b_t+e_t)+\varepsilon m_t$.
Indeed, insert $A_t+(I-A_t)$ before $S_tA_t$ and use
$\|(I-A_t)S_t A_t\|_{\HS}^2\le\tr (I-A_t)L_t$.
For the second term we need two different estimates. The first is
\begin{equation}\label{enddefect}
                   u'_t\le C_q(v_t+d_t)+\varepsilon m_t .
\end{equation}
For $t<L-1$ we apply \eqref{discount} to the columns of $S_t A_t$
at level $t+1$. Write $J_{\rm loc}$ for the coordinate projection
in Lemma~\ref{loc-minimax} at level $t$. First replace $A_t$ by
$A_t^0$ of Lemma~\ref{loc-threshold}, then by a bounded-degree
approximation on $J_{\rm loc}$. Since $\rank J_{\rm loc}\le d m_t$,
an operator norm error $u$ in the second step costs at most
$u\sqrt{d m_t}$ in Hilbert--Schmidt norm.
For each approximate column $v$ apply \eqref{discount} to
$S_t v/|v|$ if $v\ne0$. This retains exact orthogonality and
localization of $S_t$ provides the required sparse approximation.
The sum of $|v|^2$ is $O(m_t)$, so after rescaling and summing
the error can be taken below $\varepsilon m_t$. For the resulting
bound by $B_{t+1}^0[S_tA_t]$, split at $A_t$. The part outside
$A_t$ costs at most $C e_t+\varepsilon m_t$ by \eqref{spillover}.
Since $(A_tS_tA_t)^2\le A_t$, the other part costs at most
\[
 2\tr Q_{t+1}A_t+2\theta_0 b_t
 \le 2H^{-1}(v_t+2b_t)+2\theta_0 b_t+\varepsilon m_t .
\]
This proves \eqref{enddefect}. For $t=L-1$ the second term of
\eqref{defecttrace} vanishes.

For $t<L-1$ use either $Y=S_tA_t$ or $Y=P_t$. Both are
contractions with $L_tY=0$ and
$\|(I-A_t)Y\|_{\HS}^2\le C e_t+\varepsilon m_t$. We claim
\begin{align}
 &\|(I-P_{t+1})Y\|_{\HS}^2+\|W_{t+1}Y\|_{\HS}^2+\|Q_{t+1}Y\|_{\HS}^2
 \notag\\
 &\qquad\le C_q(e_t+\ell_t+b_{t+1}+e_{t+1}+u'_{t+1})
              +\varepsilon (m_t+m_{t+1}). \label{defectboth}
\end{align}
Indeed $\|(I-A_{t+1})Y\|_{\HS}^2\le C(e_t+\ell_t)+\varepsilon m_t$
by inserting $A_t$. Since
$1-f(u)(1-u)\le C_q u$, the approximation by $T_{t+1}^0$ gives
$\|W_{t+1}A_{t+1}\|_{\HS}^2\le C_q b_{t+1}+\varepsilon m_{t+1}$.
The same insertion of $A_{t+1}$ bounds the terms with $Q_{t+1}$
and $R_{t+1}$ using $\|Q_{t+1}A_{t+1}\|_{\HS}^2=b_{t+1}$ and
$\|R_{t+1}A_{t+1}\|_{\HS}^2=u'_{t+1}$. Finally $E_t^*Y=0$, so
\[
 \|L_{t+1}Y\|_{\HS}^2\le2\|E_{t+1}^*Y\|_{\HS}^2
 \le C\big(\|W_{t+1}Y\|_{\HS}^2+e_{t+1}\big).
\]
As $I-P_{t+1}=R_{t+1}+L_{t+1}$ this proves \eqref{defectboth}.
Using $Y=S_tA_t$ in \eqref{defecttrace} yields
\begin{equation}\label{recurdefect}
 u'_t\le C_q(d_t+d_{t+1}+\ell_t+u'_{t+1})
                     +\varepsilon(m_t+m_{t+1}) .
\end{equation}

Fix an endpoint $t$. Multiply \eqref{recurdefect} at index $j<t$
by $H^j$ and sum. The term containing $u'_{j+1}$ contributes
at most $(C_q/H)\sum_{j\le t}H^j u'_j$. Use \eqref{enddefect}
only at $t$, and use \eqref{vsum}. Taking $H>2C_q$ yields
\[
 \sum_{j\le t}H^j u'_j\le C_{q,H}D_t^*+\varepsilon m_t .
\]
Finally
\[
 p_t=a_t-\rank L_t-u'_t+\tr (I-A_t)(P_t+L_t).
\]
Use $\rank L_t-\rank L_{t-1}=e_t$ and \eqref{spillover} to get
$p_t-p_{t-1}\le\mathfrak g_t+C e_t+u'_{t-1}+\varepsilon m_t$,
taking $p_{-1}=u'_{-1}=0$. Thus
\begin{equation}\label{budgetP}
 \sum_{j\le t}H^j(p_j-p_{j-1})\le C_{q,H}D_t^*+\varepsilon m_t .
\end{equation}

\subsection{Coordinates on the complement of the carriers}
Let $V_{\le t}$ consist of the first $p_t$ coordinates of
$V=\mathbb R^{p_L}$ and let $V_b=V_{\le b}\ominus V_{\le b-1}$.
For negative indices the space is zero. Start with a localized
isometry $U_0$ of $V_{\le0}$ onto $\operatorname{ran}P_0$.
For $1\le t<L$ consider the contraction
\[
           \mathcal C_t=P_tT_t\big|_{\operatorname{ran}P_{t-1}} .
\]
In the domain of $\mathcal C_t$, use $U_{t-1}V_{\le t-J}$ as the first block,
followed by the individual spaces $U_{t-1}V_b$ for $t-J<b<t$ in
increasing order. Ignore empty blocks. Using localized bases in the
two spaces, apply Lemma~\ref{loc-qr} to obtain an isometry $V'_t$
into $\operatorname{ran}P_t$. Define $U_t=V'_t U_{t-1}$ on earlier
coordinates and complete it orthogonally on $V_t$. We obtain
\begin{align}
 |(I-V'_t)y| &\le C\big(|W_t y|+|(I-P_t)y|\big)+\varepsilon |y|
 &&(y\in U_{t-1}V_{\le t-J}),\label{move}\\
 \operatorname{dist}(\mathcal C_ty,U_tV_{\le b}) &\le \varepsilon |y|
 &&(y\in U_{t-1}V_{\le b},\ t-J\le b<t).
 \label{prefixqr}
\end{align}
Indeed, Lemma~\ref{loc-backward} at level $t-1$ gives the required
relative difference of ranks unless $m_{t-1}$ is bounded. In the
latter case $p_{t-1}$ is bounded, so either $p_t$ is bounded as well
or $p_{t-1}\le p_t/2$. For the first block with isometry $U$ put
$M=P_tT_t U$. In Lemma~\ref{loc-qr} its defect term satisfies
\[
 |(I-M^*M)v|\le 2|W_tUv|+|(I-P_t)T_tUv|.
\]
Together with $|Uv-Mv|\le|W_tUv|+|(I-P_t)Uv|$, this yields
\eqref{move}. Its constant is independent of the number of blocks
because the first block is treated as one space. For the other blocks
only \eqref{prefixqr} is needed. Finally $P_{L-1}\le P_L$, so
extend $U_{L-1}$ without change to $U_L$ onto $\operatorname{ran}P_L$.
The new coordinates at this last level need no localization.

For $J\le t<L$ and $z\in V_{\le t-J}$ define
\[
 K_t[z]=|(T_t-V'_t)y|^2,\qquad
 y=U_{t-1}z .
\]
Extend the form by zero on the orthogonal complement. In particular
$K_t=0$ for $t<J$. These forms are localized at level $t$ and
$0\le K_t\le4I$. We have
\begin{equation}\label{Ksum}
       \sum_{j\le t} H^j\tr K_j\le C_{q,H} D_t^*+\varepsilon m_t .
\end{equation}
For $t\ge1$ apply \eqref{move} on the columns defining $K_t$.
By \eqref{defectboth} at $t-1$ with $Y=P_{t-1}$,
\[
 \tr K_t\le C_q(e_{t-1}+\ell_{t-1}+b_t+e_t+u'_t)
                       +\varepsilon(m_{t-1}+m_t).
\]
Sum with weights $H^t$, using \eqref{vsum} and the preceding
bound for $\sum H^j u'_j$.

\begin{proposition}\label{prop:change}
For $x\perp\operatorname{ran}E_{L-1}$ and $z=U_L^*x$ we have
\begin{equation}\label{additive}
 N(x)^2\asymp \rho(z)^2+\sum_{b=0}^L H^b|z_b|^2+
                         \sum_{t<L} H^t K_t[z].
\end{equation}
The comparison constants depend only on $H,q,J$.
\end{proposition}

\begin{proof}
On the whole space we first establish
\begin{equation}\label{ambient}
 N(x)^2\asymp_{q,H}\rho(x)^2+\sum_{t<L}H^t |W_t x|^2
 \asymp_{q,H} \rho(x)^2+\sum_{t<L}H^t (|W_tx|^2+|Q_tx|^2).
\end{equation}
Let $x_t$ be nested best $k_t$-term approximations, $x_L=x$ and
$h_t=x_{t+1}-x_t$. Apply \eqref{loc-q-comparison} to $x_t$, using
\[
 Q_{t+1}[x_t]\le Q_{t+1}[x_{t+1}]
     +2|Q_{t+1}x_{t+1}|\,|h_t|+|h_t|^2.
\]
Multiply by $H^t$ in \eqref{loc-q-comparison} and sum over $t$.
The $Q_t[x_t]$ terms telescope. At the next level absorb the mixed
term with half the coefficient of $|Q_{t+1}x_{t+1}|^2$. At the
endpoint use $|Dx|^2\le D[x]$. The remaining differences cost
$C_{q,H}\rho(x)^2$, since $\sum H^t|h_t|^2\le\rho(x)^2$.
Thus the last expression in \eqref{ambient} is bounded by
$C_{q,H}N(x)^2$, using
$\sum H^t |x_t-x|^2\le\rho(x)^2$ to replace $x_t$ by $x$.
Conversely apply \eqref{sparsepath} to this path with
$x_{t+1}-T_tx_t=h_t+W_tx_t$. This bounds $N(x)^2$ by the middle
expression, and also controls the weighted $Q_t$ terms.

Assume now $E_{L-1}^*x=0$. Restrict the identity
$E_j=[T_jE_{j-1},B_j]$ to columns present at $t$ and telescope
the adjoints. The lower Gram bound gives
\[
 |L_tx|\le\sqrt2|E_t^*x|
 \le\sqrt2 K\sum_{t<j<L}|W_jx|.
\]
By \eqref{loc-rsparse} at $x_t$ and the expansion used for
\eqref{discount},
\[
 |R_t x|^2\le C_q\big(\sigma_{k_t}(x)^2+|Q_t x|^2+
             |(I-P_{t+1})x|^2\big)+\varepsilon |x|^2 .
\]
Apply \eqref{hardy} to the estimate for $L_t x$ and use
$I-P_t=L_t+R_t$. The sum containing $I-P_{t+1}$ now has a factor
$C_q/H$ and its last term vanishes. Absorbing it yields
\begin{equation}\label{projcontrol}
             \sum_{t<L}H^t|(I-P_t)x|^2\le C_{q,H} N(x)^2 .
\end{equation}

For $t\ge J$ start with $P_{t-J}x$ and apply the contractions
$P_j T_j$ for $t-J<j<t$. At every step \eqref{prefixqr} with
$b=t-J$ permits projection back onto $U_jV_{\le t-J}$ at cost
$\varepsilon |x|$. Thus
\begin{align*}
 \operatorname{dist}(x,U_{t-1}V_{\le t-J})
 &\le |(I-P_{t-J})x|+J\varepsilon |x|\\
 &\quad+\sum_{j=t-J+1}^{t-1} (|(I-P_j)x|+|W_j x|).
\end{align*}
The weighted sum of the squares of these distances is bounded by
$C_{H,J,q} N(x)^2$ by \eqref{ambient} and \eqref{projcontrol}.
The first $J$ levels contribute at most $C_{H,J}|x|^2$.

Put $z^t=U_t^*x$, padded with zeros, so $z^L=z$. For $1\le t<L$
we have $U_t z^{t-1}=V'_tP_{t-1}x$. Thus for
$y$ the orthogonal projection of $x$ onto $U_{t-1}V_{\le t-J}$,
\[
 |z^t-z^{t-1}|=|P_t x-V'_tP_{t-1}x|
 \le |(I-P_t)x|+2|x-y|+|(I-V'_t)y| .
\]
Use \eqref{move} on $y$. At $L$ the difference is
$|(I-P_{L-1})x|$ by the unchanged extension. We obtain
\[
 \sum_{t=1}^L H^t|z^t-z^{t-1}|^2\le C_{H,J,q}N(x)^2 .
\]
For $t\ge J$ the same $y$ occurs in $K_t[z^{t-1}]$. Thus \eqref{move} and
$|(T_t-V'_t)y|\le|W_ty|+|(I-V'_t)y|$ give the same bound on
$\sum_{J\le t<L}H^t K_t[z^{t-1}]$. By \eqref{hardy} and
$K_t\le4I$, we may replace $z^{t-1}$ by $z$ in this sum.
Also $|z_b|\le |z-z^{b-1}|$ for $b\ge1$. For $0\le t<L-1$,
$U_t^*x_t$ is approximable on $k_{t+1}$ coordinates with error
at most $\varepsilon |x|$. Thus
$\sigma_{k_{t+1}}(z)\le |z-z^t|+\sigma_{k_t}(x)+\varepsilon |x|$.
After summing, use $\sigma_{k_0}(z)\le |z|=|x|$.
This proves one direction of \eqref{additive}.

For the reverse inequality put $y_{-1}=0$ and $y_t=U_t z_{\le t}$
for $0\le t<L$, with $z_{\le t}$ the projection of $z$ onto
$V_{\le t}$. Since $U_t=V'_tU_{t-1}$ on earlier coordinates,
\[
 |y_t-T_ty_{t-1}|
 \le |z_t|+K_t[z]^{1/2}
       +2\left(\sum_{t-J<b<t}|z_b|^2\right)^{1/2}.
\]
This holds also at $t=0$ with the last two terms zero. The last
sum in parentheses costs at most $C_{H,J}\sum_b H^b|z_b|^2$
after summation with weights $H^t$.

To apply \eqref{sparsepath}, put $x_0'=0$, $x_L'=x$, and for
$0\le t<L-1$ let $x_{t+1}'$ equal $U_t$ applied to the restriction
to $V_{\le t}$ of a best $k_t$-term approximation of $z$. We have
\[
 |x_{t+1}'-y_t|\le\sigma_{k_t}(z)\quad (t<L-1),\qquad
 |x_L'-y_{L-1}|=|z_L|.
\]
Thus replacing $y_t$ by $x_{t+1}'$ in the difference estimate
costs at most $C_H(\rho(z)^2+H^L|z_L|^2)$ in the weighted sum of
squares, up to a constant on the original sum. By localization of
$U_t$ we have $\sigma_{k_{t+1}}(x'_{t+1})\le\epsilon |z|$ for $t<L-1$,
where $\epsilon$ is the tolerance in \eqref{sparsepath}. As
$\max_j|x_j'|=|x|=|z|$, that inequality gives the desired bound.
\end{proof}

\subsection{The weighted estimate for paths of columns}

We record a consequence of \textup{(L)} to be used at a single
level. Let $\chi$ be continuous, equal to one on $[0,4q]$, zero
from $5q$ onwards, and $0\le\chi\le1$. Write $\chi_t=\chi(Q_t)$
and take $h$ as in Lemma~\ref{loc-minimax}. For localized contractions
$Y,Z$ of the same size, assume the degree bounds for approximating
$\chi_t ZY^*\chi_t$ are among those prescribed in \textup{(L)}.
If $\|Y\|_{\HS}+\|Z\|_{\HS}\le C\sqrt{m_t}$ and
$\|(I-\chi_t)Y\|_{\HS}+\|(I-\chi_t)Z\|_{\HS}\le u\sqrt{m_t}$ we have
\begin{equation}\label{crosslow}
 \left|H\tr Y^*Q_{t+1}Z-\tr Y^*\chi_t h(Q_t)\chi_t Z\right|
 \le (2CHu+\xi)m_t .
\end{equation}
Insert $\chi_t$ on both sides by Cauchy--Schwarz and use
\textup{(L)} on $\chi_t ZY^*\chi_t$. The Hilbert--Schmidt bounds hold with
arbitrarily small $u$ for $T_t,P_t,L_t$ by comparison with
$T_t^0$, \eqref{loc-rsupport} and the verification before
\eqref{spillover}. They persist on right multiplication by
a localized contraction. For $Y=Z$ the second trace is at most
$Cq\|Y\|_{\HS}^2$.

\begin{proposition}\label{prop:paths}
For $J\le s<L$ take as $X_s$ any subfamily of the columns of $U_{s-1}$
indexed by $V_{\le s-J}$, and for $s\le t<L$ set
\[
 X_{t+1}=P_t T_t X_t,\quad
 r_t=R_t T_t X_t,\quad l_t=L_t T_t X_t,\quad Z_t=T_t X_t .
\]
In this subsection $|\,\cdot\,|$ on column families denotes the
Hilbert--Schmidt norm. Uniformly in $J,L$ we have
\begin{equation}\label{trajectory}
 \sum_{s\le t<L}H^{t-s}
 \bigl(|W_t X_t|^2+|Q_t X_t|^2+|r_t|^2+|l_t|^2\bigr)
 \le C_{q,H} B_s^0[X_s]+\varepsilon m_s .
\end{equation}
\end{proposition}

\begin{proof}
Use the weighted notation of Section~\ref{sec:carrier} with
$m=|X_s|^2$, $f_t=0$, so $B^2=B_s^0[X_s]$ and
\[
 G^2=\sum_{s\le t\le L}H^{t-s}|E_{t-1}^*Q_tX_t|^2 .
\]
By \eqref{spillover} and \eqref{dimmono}, $m\le p_{s-1}\le C m_s$.
Assume $m>0$. Each $X_t$ is a contraction with columns in
$\ker L_{t-1}$. These columns are images of coordinate vectors by
localized maps from earlier levels, so they have the required sparse
approximations. In particular
\[
 \sum_{s\le t<L}H^{t-s}(|W_t X_t|^2+|Q_t X_t|^2)\le C_q A^2 .
\]

\smallskip\noindent\emph{Trace errors relative to the starting dimension.}
Write $o_s$ for an error bounded by any prescribed multiple of
$\sqrt{m_s}$, and $o_s^2$ for the analogous error relative to $m_s$.
The estimates below require only finitely many such errors, for
fixed $L$. For example, choosing each squared error below
$\varepsilon^2 m_s/(LH^{2L})$ allows weights up to $H^{2L}$ in
a sum of $L$ terms.

Call the groups at the end of Section~\ref{sec:local} dimension classes.
In the class of $s$ we may divide all trace tolerances by the chosen
bound on $m_t/m_s$. In subsequent classes we have
\begin{equation}\label{laterclass}
                           |r_t|\le H^{-L}o_s .
\end{equation}
Indeed, let $i$ be the last index of the class of $s$. The columns of
$X_{i+1}$ lie in $\operatorname{ran}P_i$. Replacing $P_i$ by
$g(Q_i)P_i$ costs at most $\|(I-g(Q_i))P_i\|_{\HS}$, since
$\|X_{i+1}\|\le1$. This error is measured in the class of $s$.
For $j\ge i+1$ put $Y_{i+1}=g(Q_i)X_{i+1}$ and
$Y_{j+1}=S_jT_jY_j$. By (V) and (Z) of Section~\ref{sec:local}
or the bounded case there, $|(I-P_j)Y_{j+1}|\le u|X_{i+1}|$
for arbitrarily small $u$. Since $X_{j+1}=P_j S_jT_jX_j$,
\[
 \max\{|X_{j+1}-Y_{j+1}|,|r_j|\}
 \le |X_j-Y_j|+u|X_{i+1}|.
\]
Iterating gives the bound
$|(I-g(Q_i))P_i|+Lu\sqrt m$ for $|r_j|$. The first term is at most
$\sqrt{\eta_i m_i}$ by \eqref{loc-rsupport} at $i$. This proves
\eqref{laterclass} by choosing $u,\eta_i$ sufficiently small,
using only the ratio $m_i/m_s$ within the starting class.

We obtain for every $t$
\begin{equation}\label{rlow}
                   H Q_{t+1}[r_t]\le C q |r_t|^2+o_s^2 .
\end{equation}
Indeed in the starting class $r_t=T_t X_t-L_tT_t X_t-P_tT_t X_t$
satisfies the support hypothesis in \eqref{crosslow} by the triangle
inequality. Use $Y=Z=r_t$. In later classes use \eqref{laterclass}
and $Q_{t+1}\le I$.

\smallskip\noindent\emph{The residual projection.}
Use \eqref{loc-rsparse} with $x$ a sparse approximation to a column
of $X_t$, taking $z=T_tx$. The cost of returning to the exact
columns is at most $C m$ times the approximation error.
Since $\widehat F_t f(Q_t)=f(Q_t)$, the trace approximation to $T_t$
gives
\[
             |r_t|^2\le |(I-P_{t+1})Z_t|^2+o_s^2
\]
in the starting class. The same inequality is automatic later.
For $t+1<L$ we have
\[
 |(I-P_{t+1})X_{t+1}|
 \le |W_{t+1}X_{t+1}|+|r_{t+1}|+|l_{t+1}|.
\]
Moreover $L_t r_t=0$, and $r_t$ is a localized contraction before
the next test. Applying \eqref{discount} to its columns with
absolute errors and using \eqref{rlow} gives
\[
 |(I-P_{t+1})r_t|^2
       \le C_q(H^{-1}+\theta_0)|r_t|^2+o_s^2.
\]
At $t=L-1$ these two left sides vanish, since $P_{L-1}\le P_L$
and $P_L=I-L_{L-1}$. For $l_t$ use its full norm. Taking
$\theta_0\le H^{-1}$ and using $Z_t=X_{t+1}+r_t+l_t$ gives
\begin{equation}\label{Rbound}
 R\le C_q H^{-1/2}(A+R+Z)+C Z+o_s .
\end{equation}

\smallskip\noindent\emph{The two projections together.}
By \eqref{rlow} the residual energy hypothesis of
Section~\ref{sec:carrier} holds with $\delta_0=o_s$.
Hence \eqref{carrier:forced} gives
\[
           G+Z\le C_qH^{-1/2}(A+B+R)+o_s .
\]
Substitute this estimate for $Z$ in \eqref{Rbound}. For $H$ large
the resulting coefficient of $R$ is below $1/2$, so
\begin{equation}\label{coupleddone}
                G+Z+R\le C_q H^{-1/2}(A+B)+o_s .
\end{equation}

It remains to estimate the mixed term in \eqref{carrier:telescope}.
We claim that
\begin{equation}\label{mixedpair}
 H|\tr(r_t^*Q_{t+1} T_t X_t)|
                 \le C |r_t|\,|Q_t X_t|+o_s^2 .
\end{equation}
In the class of $s$ apply \eqref{crosslow} with $Y=r_t$ and
$Z=T_tX_t$. Replacing $T_t$ in its second trace by $T_t^0$
costs $o_s^2$ by Cauchy--Schwarz and $\|X_t\|\le1$. Since
$\chi_t^2 h(Q_t)T_t^0=Q_t f(Q_t)$, the resulting trace has modulus
at most $|r_t|\,|Q_tX_t|$. Later use \eqref{laterclass} and
$|X_t|\le\sqrt m$.

Summing \eqref{mixedpair} with weights $H^{t-s}$ costs
$C_q R A+o_s^2$ by Cauchy--Schwarz. Thus \eqref{carrier:telescope}
and \eqref{coupleddone} yield
\begin{align*}
 A^2&\le B^2+C\sqrt H G Z+C q R^2+C_q R A+o_s^2\\
    &\le B^2+(C_qH^{-1/2}+1/8)(A^2+B^2)+o_s^2 .
\end{align*}
In the last line use $GZ\le(G+Z)^2/4$ and Young's inequality for
$A\,o_s$. The factor $\sqrt H$ multiplies a product of two
quantities of order $H^{-1/2}(A+B)$ up to these errors.
Choose $C_q H^{-1/2}\le1/8$. Then $A^2\le2 B^2+2o_s^2$ and
\eqref{coupleddone} proves \eqref{trajectory}.
\end{proof}

\subsection{The cost of test paths started at earlier coordinates}

For $b\le t-1$ let $D_{t,b}$ be the orthogonal projection onto
$U_{t-1}V_{\le b}$ and put $w_{t,b}=\tr B_t^0 D_{t,b}$. Empty
spaces have weight zero. We claim that for some
$\gamma=C_q(H^{-1}+\theta_0)<1/2$ independent of $J$,
\begin{equation}\label{transport}
 w_{t+1,b}\le\gamma w_{t,b}+\varepsilon m_t
 \quad (b\le t-1,\ 1\le t<L-1).
\end{equation}

Write $D'=D_{t,b}$ and $A'=P_t T_t D'$. Applying \eqref{discount}
to the columns of $U_{t-1}$ in this subspace gives
\[
 \tr (D'-A'^*A')+\|D'-A'\|_{\HS}^2\le C_q w_{t,b}+\varepsilon m_t .
\]
For the trace, split the loss into the loss for $T_t$, using
$I-T_t^2\le C_q Q_t$, and the squared distance to $P_t$ after $T_t$.
By \eqref{eq:carrier-euler},
\begin{equation}\label{projenergy}
 H Q_{t+1}[A']+\|Q_t A'\|_{\HS}^2\le C_q w_{t,b}+\varepsilon m_t .
\end{equation}
For the first term apply \eqref{eq:carrier-euler} to the same
columns and use \eqref{crosslow} for $Y=Z=(I-P_t)T_tD'$. The
squared Hilbert--Schmidt norm of this difference is bounded by
$\tr(D'-A'^*A')$. For the second term compare $A'$ to $D'$.

Let $\Pi=D_{t+1,b}$, $Y=(I-\Pi)A'$ and
$F=\Pi-\Pi A'A'^*\Pi\ge0$. If $b\ge t-J$, \eqref{prefixqr} gives
$\|Y\|_{\HS}\le\varepsilon\sqrt{\rank D'}$. For $b<t-J$,
the range of $V'_tD'$ lies in $\operatorname{ran}\Pi$, so
$\|Y\|_{\HS}\le\|A'-D'\|_{\HS}+\|(I-V'_t)D'\|_{\HS}$.
Apply \eqref{move} and \eqref{discount} to the columns in this
first block. In both cases $\rank D'=\rank\Pi\le C m_t$ and
\[
 \tr F=\tr(D'-A'^*A')+\|Y\|_{\HS}^2\le C_q w_{t,b}+\varepsilon m_t.
\]
Both $Y$ and $F^{1/2}$ have range in $P_t$. Applying \eqref{crosslow}
to each gives $H(Q_{t+1}[Y]+\tr Q_{t+1} F)\le
Cq(\|Y\|_{\HS}^2+\tr F)+\varepsilon m_t$.
For $Q_t^2$ use simply $Q_t^2\le I$. Since
$\Pi=F+(A'-Y)(A'-Y)^*$, \eqref{projenergy} yields
\[
 H\tr Q_{t+1}\Pi+\tr Q_t^2\Pi\le C_q w_{t,b}+\varepsilon m_t .
\]
This proves \eqref{transport} by multiplying the two terms by
$H^{-1}$ and $\theta_0$, respectively.

For $1\le t<L$ we also have
\begin{equation}\label{allmass}
 H^t w_{t,t-1}\le C_{q,H}D^*_{t-1}+\varepsilon m_{t-1}.
\end{equation}
Here $D_{t,t-1}=P_{t-1}$. Applying \eqref{crosslow} at $t-1$
with $Y=Z=P_{t-1}$ gives
$H Q_t[P_{t-1}]\le C\tr Q_{t-1}P_{t-1}+\varepsilon m_{t-1}$
since $\chi^2(u)h(u)\le C u$. By \eqref{spillover} the trace on the right
is at most $v_{t-1}+C e_{t-1}+\varepsilon m_{t-1}$. This also
bounds $\tr Q_{t-1}^2P_{t-1}$. Now apply \eqref{vsum}. The error
in \eqref{allmass} is relative to $m_{t-1}$.

Again use $|\cdot|$ for Hilbert--Schmidt norm on column families.
For the paths of Theorem~\ref{impulse:theorem} use the full family
$X_s=U_{s-1}|_{V_{\le s-J}}$ when $s\ge J$. Start with the matrix
$\Xi_s$ of the corresponding coordinate vectors and let
$\Xi_{t+1}$, $s\le t<L-1$, be the projection of
$U_t^*P_tT_t U_{t-1}\Xi_t$ onto $V_{\le t+1-J}$.
Put $\Xi_L=\Xi_{L-1}$. These matrices are localized before the
corresponding tests. With $\widehat X_t=U_{t-1}\Xi_t$,
\eqref{prefixqr} at $b=t-J$ and contractivity give
$\|\widehat X_t-X_t\|\le (t-s)\varepsilon$ for $s\le t<L$.
Also
\[
 |\Xi_{t+1}-\Xi_t|\le
 |P_t(T_t-V'_t)\widehat X_t|\le K_t[\Xi_t]^{1/2}
 \qquad(s\le t<L-1)
\]
because the projection fixes $\Xi_t$. Use \eqref{move},
$|(T_t-V'_t)y|\le |W_ty|+|(I-V'_t)y|$ and
$(I-P_t)X_t=(I-P_t)W_tX_t+r_t+l_t$ to obtain
\[
 |\Xi_{t+1}-\Xi_t|^2+K_t[\Xi_t]
 \le C\big(|W_t X_t|^2+|Q_tX_t|^2+|r_t|^2+|l_t|^2\big)+o_s^2 .
\]
Here the final difference is zero and $o_s^2$ includes the cost
of replacing $\widehat X_t$ by $X_t$ on at most $C m_s$ columns.
Since $B_s^0[X_s]=w_{s,s-J}\le w_{s,s-1}$, \eqref{trajectory},
\eqref{Ksum} and \eqref{allmass} give
\begin{align}
 D_s&\le C_{q,H}w_{s,s-J}+\varepsilon m_s,\notag\\
 \sum_{j\le t}H^j\tr K_j+H^tD_t
 &\le C_{q,H}D_t^*+\varepsilon m_t .\label{cost1}
\end{align}
If the starting space is zero, $D_s=0$. Neither constant in
\eqref{cost1} depends on $J$.

\section{Supplying the auxiliary coordinates}\label{sec:allocation}

A carrier born at $a$ has weight $H^a$. To obtain $r$ coordinates
of weight $H^d$, $d\ge a$, we will use $O(H^{d-a}r)$ carriers
at that level. We then need only a comparison of weighted sums
over initial segments.

\subsection{Changing the weight on a group}

\begin{lemma}\label{raise}
For $0\le a\le d\le L$ and $M\ge 4 H^{d-a}r$, with sufficiently
separated cuts, there is an isomorphism
\[
 (\mathbb R^M,\rho_a)\simeq
 (\mathbb R^r,\rho_d)\oplus_2(\mathbb R^{M-r},\rho_a)
\]
with constants depending only on $H$. When $d=L$ the last support
bound $k_L=\infty$ is understood.
\end{lemma}

\begin{proof}
The assertion is immediate for $r=0$ or $a=d$ by the partition
comparison. Suppose $a<d$ and $r\ge1$. Take disjoint coordinate
sets $I_a,\ldots,I_d$, with $|I_a|=r$ and
$|I_j|=2H^{j-a}r$ for $j>a$. Their total size is at most
$4H^{d-a}r$. Write $R_a$ for the coordinate embedding onto $I_a$.
For $a<j\le d$ apply Lemma~\ref{walsh} with
$N=H^{j-a}$ and $k=k_{j-1}$, and call its input dimension $M_j$.
For $r\ge M_j$, take $\lceil r/M_j\rceil$ copies of the isometry,
restrict to $r$ input coordinates and pad the output by zeros.
The output fits in $I_j$ because $M_j\lceil r/M_j\rceil\le 2r$.
This gives an isometry $R_j:\mathbb R^r\to\ell_2(I_j)$ satisfying
\begin{equation}\label{smallcuts}
 |R_j^* x|^2\le 2H^{a-j}|x|^2
                 \quad\text{if } \#\supp x\le k_{j-1}.
\end{equation}
Both $M_j$ and the degree bound are fixed before $k_j$.

First suppose that all these constructions are available. Then
\begin{equation}\label{sumcuts}
               \sum_{j=a}^d H^j|R_j^*x|^2\le C_H\rho_a(x)^2 .
\end{equation}
Indeed, for each $j>a$ split $x|_{I_j}$ at its $k_{j-1}$ largest
entries. The first parts contribute at most $C H^a|x|^2$ by disjointness
and \eqref{smallcuts}. The other parts contribute at most
$C\sum_{j>a}H^j\sigma_{k_{j-1}}(x)^2$.

Let $U$ be the orthogonal map with $UR_a=R_d$, $UR_j=R_{j-1}$ for
$a<j\le d$, and $U=I$ on the complement of the sum of these ranges.
We claim that
\begin{equation}\label{cyclic}
            \rho_a(Ux)^2\asymp_H \rho_a(x)^2+H^d|R_a^*x|^2 .
\end{equation}
Indeed,
\[
 U=I-\sum_{j=a}^d R_jR_j^*+
                 \sum_{j=a+1}^d R_{j-1}R_j^*+R_dR_a^* .
\]
Let $U_i$ be the expression on the right with every term
$R_bR_c^*$ having $\max(b,c)>i$ omitted. In each of the three sums
(including the last, single term), initial spaces are pairwise
orthogonal, as are final spaces. Hence $\|U_i\|\le4$. Its degree
$D_i$ is bounded before choosing $k_{i+1}$. Impose
$k_{i+1}\ge D_i k_i$, taking the maximum over the finitely many
$a,d$ and possible stopping levels. Applying $U_i$ to a best
$k_i$-term approximation and using the orthogonality just noted,
we get, for $0\le i<L-1$,
\[
 \sigma_{k_{i+1}}(Ux)^2\le C\left(\sigma_{k_i}(x)^2+
 \sum_{\substack{a\le j\le d\\j\ge i}}|R_j^*x|^2+
 \mathbf1_{\{i<d\}}|R_a^*x|^2\right).
\]
For $U^*$ use $U_i^*$. The last term drops out since the exceptional
map then starts in $\operatorname{ran}R_d$. Sum with weights $H^{i+1}$,
using $\sum_{i\le j}H^{i+1}\le C_H H^j$, \eqref{sumcuts}, and
$\sigma_{k_0}(Ux)\le|x|$. This gives the upper estimate and
$\rho_a(U^*x)\le C_H\rho_a(x)$. The missing inverse term is
$H^d|R_a^*U^*x|^2=H^d|R_d^*x|^2\le C_H\rho_a(x)^2$. This proves
\eqref{cyclic}. Split off $I_a$ in the domain to conclude.

If $r<M_j$ for the first time at level $j$, stop at $j-1$.
We require $k_j\ge M_j$ when $j<L$. For $r\le k_j$ all tails
from $j$ on vanish in $\mathbb R^r$. Thus both $\rho_{j-1}$
and $\rho_d$ there are uniformly Euclidean after multiplication by
their respective scalars $H^{-(j-1)/2}$ and $H^{-d/2}$. Rescale
the summand just obtained to finish the proof.
\end{proof}

All applications on disjoint groups can be made simultaneously.
The number of groups will be bounded in terms of $L,H$, so the
partition comparison costs a fixed factor. We shall also use the
following observation. If at most $F_s$ additional coordinates are
assigned weight $H^s$, with $F_s$ fixed before $k_{s+1}$, require
$k_{s+1}\ge\sum_{j\le s}F_j$. In estimating the tail at $k_{s+1}$
we may retain all coordinates assigned through level $s$.
Consequently the weighted Euclidean norm dominates $\rho$ on this
collection, up to a constant depending only on $H$. The collection
can therefore be supplied by an external Euclidean summand. At
weight $H^{L-1}$ or higher the comparison holds for any number of
coordinates.

\subsection{The number of available coordinates}
We need only levels $s\le L-2$. The final level of
Theorem~\ref{impulse:theorem} may be given its full weight and supplied
externally. For $0\le t\le L-2$ the two carrier selections yield
\begin{equation}\label{capacity}
 D_t^*+m_t
 \le C_1\sum_{b\le t+1} H^b(e_b+\Lambda_b+1) .
\end{equation}
Here $\Lambda_b$ includes the losses from both selections in
Section~\ref{sec:carrier}. The constant $C_1$ is independent of
$J,L$.

Denote the sum on the right without $C_1$ by $\mathcal F_t$. If
$a_t\ge c_*'m_t$, then $c_*'m_t\le a_t\le\sum_{j\le t}d_j$.
Otherwise the auxiliary selection at $t+1$ gives
$m_t\le C(e_{t+1}+\Lambda_{t+1})$ when $m_t>0$.
In both cases $m_t\le C(D_t^*+\mathcal F_t)$. Regular selection gives
$d_j\le C(e_j+\Lambda_j+1)+\delta_L m_j$ even when $d_j$ is
below the selection threshold. By \eqref{dimmono},
\[
 D_t^*\le C \mathcal F_t+C\delta_L H^L m_t
       \le C \mathcal F_t+C'\delta_L H^L(D_t^*+\mathcal F_t).
\]
Choose $\delta_L$ with $C'\delta_L H^L\le1/2$. This proves
\eqref{capacity} and involves no choice of the delay.

\subsection{A comparison of initial segments}

Treat each auxiliary coordinate counted by $n_{s,d}$ as one unit
of demand, for now divisible. Only $J\le s\le L-2$ occur, since
$p_{s-J}=D_s=0$ for $s<J$. Write
$n_s=\sum_d n_{s,d}$, $h_b=p_b-p_{b-1}$, and $\mathcal B_t=D_t^*+m_t$.
By \eqref{impulse:count}, \eqref{cost1} and $p_{s-J}\le Cm_s$,
\[
                 n_s\le Cw_{s,s-J}+u m_s
\]
for any prescribed $u>0$. We first distribute all but at most
$2u m_s$ units at level $s$ among indices $0\le b\le s-J$.
The amounts $N_{s,b}$ can be chosen to satisfy
\begin{align}
  N_{s,b}&\le C_2\gamma^{s-b-1}h_b,\label{origin-first}\\
  \sum_{b\le t}N_{s,b}&\le C_2\gamma^{s-t-1}H^{-t} \mathcal B_t
                  \qquad(0\le t<s).\label{origin-second}
\end{align}
Here $C_2$ is independent of $J,L$.

To prove this, put $\widetilde w_j=w_{j,\min(j-1,s-J)}$ for $1\le j\le s$.
We have $\widetilde w_1\le2h_0$. Since $\|B_{j+1}^0\|\le2$, \eqref{transport}
gives
\[
 \widetilde w_{j+1}\le\gamma \widetilde w_j+2\mathbf1_{\{j\le s-J\}}h_j+
                   \epsilon m_j \qquad(1\le j<s).
\]
Thus for $-1\le t<s$, with $\widetilde w_0=0$,
\[
 n_s\le 2u m_s+C\gamma^{s-t-1}\widetilde w_{t+1}
        +2C\sum_{t<b\le s-J}\gamma^{s-b-1}h_b .
\]
Here the sum of errors is at most $u m_s$ after reducing $\epsilon$,
by \eqref{dimmono} and $\gamma<1/2$. Distribute $(n_s-2u m_s)_+$
in \emph{decreasing} order of $b$, filling each index up to
$2C\gamma^{s-b-1}h_b$ before proceeding. The case $t=-1$ guarantees
enough capacity. For $t\ge0$ the amount left after filling the
indices above $t$ is at most $C\gamma^{s-t-1}\widetilde w_{t+1}$. Now
$\widetilde w_{t+1}\le w_{t+1,t}$, so \eqref{allmass} gives
\eqref{origin-second}. This construction is made separately for
each $s$, with the different $d$ taken in any order.

For a portion at $b$ with minimum exponent $d$, assign the index
$i=\max(b,d-K)$, where $K$ is a nonnegative integer. Assign $i=s$
to the exceptional amount. Thus $i\le s$ and $d\le i+K$. Let $N_i$
be the total assigned to $i$. Given $\lambda>0$, we choose $J,K$
independently of $L$ so that
\begin{equation}\label{smallbudget}
 \sum_{i\le t}H^i N_i\le \lambda \mathcal F_t\qquad (0\le t\le L-2).
\end{equation}
For $i=b$ sum \eqref{origin-first} over $s\ge b+J$ and then use
\eqref{budgetP}. This costs at most $C\gamma^{J-1}\mathcal B_t$.
For $i=d-K>b$ and $s\le t$, \eqref{impulse:prefix} and
\eqref{cost1} give a cost at most $CH^{-K}\mathcal B_t$, taking the
tolerance $\varepsilon_{\rm imp}$ in the former estimate below $H^{-L}$.
When $s=t+j>t$ and $i=d-K>b$ with $i\le t$, we have
$i\le t+\min(0,j-K)$ and $b\le t$. By \eqref{origin-second}
the cost is at most
\[
 C\mathcal B_t\sum_{j\ge1}H^{\min(0,j-K)}\gamma^{j-1}
 \le C\mathcal B_t\frac{H^{-K/2}+\gamma^{\lfloor K/2\rfloor}}{1-\gamma},
\]
splitting at $\lfloor K/2\rfloor$. The exceptional amounts cost
at most $C u H^L m_t$ by \eqref{dimmono}. Since $\mathcal B_t\le C_1 \mathcal F_t$,
we can first take $J,K$ large and then, for the given $L$, take
$u$ small to obtain \eqref{smallbudget}.

\subsection{Integer dimensions and the external summand}
Process the indices $i$ in increasing order. At index $i$ we may
use carrier coordinates of levels $a\le i+1$. Each has available
weight $H^a$. If $a\le i$, reserve $4H^{i-a}$ coordinates per
request as in Lemma~\ref{raise}. If $a=i+1$, one coordinate
suffices. The weight used per request is at most $\max(4,H)H^i$.
Choose $\lambda<1/\max(4,H)$ in \eqref{smallbudget}. At every step the total
available weight through $i+1$ suffices for all requests through $i$.
The eligible sets are nested, so earlier allocations cannot prevent
this fractional assignment. Here we include the formal counts
$\Lambda_a+1$ as well as the actual counts $e_a$.

For each tuple $(a,s,d,i)$ separate the assignments to actual
coordinates from those to formal counts. Round the number assigned
to actual coordinates down to the nearest integer. The number of
actual coordinates needed after rounding is integral and does not
exceed the number reserved. For each $(s,d)$ the remaining number
of requests is an integer because the original count $n_{s,d}$ was
integral. The rounding loss is bounded by the number of tuples,
a function of $L,H$ alone. The total number of requests left at
level $s$, including those assigned to formal counts, is at most
\[
                     C(L,H)\sum_{a\le s+1}(\Lambda_a+1).
\]
Give them weight $H^{s+1}$. This changes the largest permissible
weight by a factor $H$. The displayed bound is available before
$k_{s+2}$ is chosen, so the observation after Lemma~\ref{raise}
places all these coordinates in an external Euclidean summand.

For each tuple with $a\le i$ and $r$ requests assigned to actual
coordinates, apply
Lemma~\ref{raise} to its $4H^{i-a}r$ reserved coordinates.
For $a=i+1$ use the reserved coordinates unchanged. The resulting
groups have weight $H^{\max(i,a)}$.
The distance from $\max(i,a)$ to the permitted interval $[d,s]$ is
at most $K+1$, because $d\le i+K$, $i\le s$ and $a\le i+1$.
Use the nearest permissible exponent in Theorem~\ref{impulse:theorem}.
This changes the diagonal terms by at most a factor $H^{K+1}$ in
either direction and leaves $\rho$ unchanged. All constants are
independent of $L$.

\subsection{Order of the choices}\label{sec:order}

We collect the dependencies to verify the quantifiers in
Theorem~\ref{graph}. Several support bounds occur within one level.
The index $k_t$ in \eqref{basicgauge} is the smallest of them.

\begin{enumerate}
\item Choose $0<\gamma<\Delta_0<1/10$ as in
Lemma~\ref{loc-minimax}, and then take $q$ sufficiently small.
Here $\gamma$ is the spectral parameter of that lemma, independent
of the decay factor in \eqref{transport}. The constants in the two
Euler inequalities depend only on $q$ once the spectral parameters
are fixed. The synthesis and column estimates in
\eqref{eq:carrier-age} have absolute upper constants. The
absorptions in \eqref{carrier:forced}, \eqref{discount},
\eqref{recurdefect}, \eqref{Rbound}, \eqref{coupleddone}
and \eqref{transport} thus
require only that $H$ be sufficiently large in terms of $q$.
Fix such an integer $H$.

\item Choose $\theta_0\le H^{-1}$ and the
small selection parameters, including the upper bound on the
density following \eqref{masssum}. This fixes positive lower
densities for both types of carriers, up to additive losses.
In the counting estimates of Theorem~\ref{impulse:theorem} we use
$C_0=4$. Those constants are independent of the delay $J$.
Choose $\lambda$ for the allocation, then $J$ and $K$ by
\eqref{smallbudget}. In particular the density of the carriers
is fixed before $J$ is chosen.

\item Now fix $L$. Start with the allowable errors in
\eqref{capacity} and \eqref{smallbudget}, and work back to
\eqref{cost1} and \eqref{trajectory}, including all finite sums of
errors. Prepare the finite list of possible ratios for the groups
of levels in Section~\ref{sec:local}. Such groups are the dimension
classes used in Proposition~\ref{prop:paths}. Within one class
divide the trace tolerances by the bound on the ratio of reference
dimensions. Across classes use the additional images only for
strictly earlier classes. The finite list changes approximation
parameters but leaves the constants in the counting estimates
unchanged.

\item Choose the integer bounds in increasing order of $t$. Given
$k_t$, incorporate the incoming bounds from earlier levels, in
particular the degree of the preceding witness matrix, the bounds
for polarization in \eqref{eq:carrier-old}, and the approximations
to all preceding products. This gives the early support bound at
level $t$. For each prescribed output accuracy $\eta_t$ in
Lemma~\ref{loc-backward}, first choose $M(k,\eta_t)$, independently
of the current localization degrees. Next impose the smallness
conditions on $\omega M(k,\eta_t)$ and $\xi M(k,\eta_t)$. The
$\omega$ bound follows from the trace approximation to $T_t$
because the old and auxiliary columns are images under $T_t$ of
matrices with bounded synthesis norm, the regular columns lie
below $3q$ and the lower Gram bound transfers the Hilbert--Schmidt
estimate to $L_t$. For \textup{(U)} the unit vectors tested at
the next level lie in the coordinate set of Lemma~\ref{loc-minimax}
at level $t$, of size at most $d M(k,\eta_t)$. We can include this
bound before choosing the next support size.

\item Given a candidate degree for Lemma~\ref{loc-minimax},
including the bound on the ratio of the rank of its coordinate
projection to $m_t$, bound the degrees of the spectral filters, the
carriers, $E_t$ and $L_t$. Although some choices are simultaneous
across levels, they involve only signs, submatrices and blocks with
prescribed sizes. In the backward rounding, the degree in (E) is
independent of the degree of $P_{t+1}$. The additional images use
only products through $t$. We next bound the degrees of a basis of
$P_t$ and of the changes of coordinates. The relative difference
in ranks required for the latter comes from the step at $t-1$.
If that step gave only a bounded input rank, either the target rank
is bounded too or there is a relative difference of at least $1/2$.

\item These bounds suffice for every trace pairing with $Q_{t+1}$
at level $t$. In particular \eqref{mixedpair} involves only products
through $t$, including the projected columns which started at
$s\le t$. Coordinate restrictions have norm at most one and degree
one. The outer spectral cutoffs between $4q$ and $5q$ reduce the
tests to rank $O(m_t)$, where Hilbert--Schmidt errors suffice.
The witnesses for $m_t$ itself need no such trace pairing. They
are used as sparse columns at the next level. We can therefore
prescribe $\Phi$ in the proof of Lemma~\ref{loc-minimax} before
using the lemma and obtain a finite degree bound and a finite
witness bound $\mathcal K_t$.

\item Include the fine steps in Theorem~\ref{impulse:theorem} one by
one. At the start of each step the required degrees of earlier
operators are known. The matrix $K_t$ enters the backward recursion
only at the last step of level $t$. The test
paths for the trace estimate are sparse up to the prescribed
accuracy at the input to each step. Finally take $k_{t+1}$ larger
than all required bounds. This includes the rank losses at level
$t$ and the block sizes in Lemma~\ref{raise} for $j=t+1$, which
use only $k_t$ and previously fixed parameters. For external
coordinates given weight $H^{t+1}$ it suffices to include the
corresponding count when $k_{t+2}$ is chosen.
\end{enumerate}

For a given $n,D$ the matrices can now be constructed in the order
required by the proof. First construct $Q_t,T_t$ backwards, then
make the simultaneous carrier selections. The reference dimensions
determine the classes of levels. Construct $P_t$ backwards using
\eqref{discount} at higher levels, then $U_t$ forwards. Finally
solve the fine recursions backwards, make the joint selection on the
Hilbert space of paths and allocate the auxiliary coordinates.

\subsection{Conclusion of the proof of Theorem~\ref{graph}}
Let $E=E_{L-1}$, $G_{L-1}=E^*E$, and use the coefficient space
$\mathcal K$ of Section~\ref{sec:carrier}. By \eqref{ambient},
\eqref{eq:carrier-inverse}, \eqref{eq:carrier-synthesis} and
\eqref{eq:carrier-analysis}, the maps
\[
 x\longmapsto
  \big((I-EG_{L-1}^{-1}E^*)x,\,G_{L-1}^{-1}E^*x\big),
 \qquad (y,u)\longmapsto y+Eu
\]
identify the graph, with uniform constants, with the direct sum of
its restriction to $\ker E^*$ and $\mathcal K$. In this comparison
addition in the graph costs a fixed factor, by
$\sigma_{2k}(x+y)\le \sigma_k(x)+\sigma_k(y)$ and the separation
of the cuts. The coefficient space is uniformly equivalent to
$\big(\bigoplus_a(\mathbb R^{e_a},\rho_a)\big)_2$.
Proposition~\ref{prop:change} identifies the first summand with
$(V,G)$ in Theorem~\ref{impulse:theorem}. Let $r_{\rm ext}$ count
the unfilled requests after rounding and all requests at $s=L-1$.
By \eqref{cost1} and the allocation above,
\[
 \mathcal K\oplus_2\ell_2^{r_{\rm ext}}
       \simeq (U,N_U)\oplus_2\mathcal K' .
\]
Here $\mathcal K'$ consists of the unused coordinates and the
second summands of Lemma~\ref{raise}. The partition comparison
applies simultaneously to the tuples and to the external groups,
whose number is bounded in terms of $L,H$.

Adjoin $\ell_2^{r_0}$ and apply Theorem~\ref{impulse:theorem}.
The resulting sum of $(V,N_{\rm can})$, $(U,N_U)$, $\mathcal K'$
and $\ell_2^{r_0}$ is invariant under coordinate sign changes.
Pulling its basis back gives a uniform sign bound with
$r=r_0+r_{\rm ext}$. The comparison constants are independent
of $L,n,D$.
\hfill$\square$

\section{Representing unconditional sequences by coordinates}\label{sec:sequences}

This section uses Lemma~\ref{smooth}. The graph estimate enters
only in Section~\ref{sec:finish}.

\subsection{The weighted sum}\label{sec:weighted}

Fix an integer $H\ge2$. For $i\ge1$ put
\[
 L_i=i,\qquad M_i=H^i,\qquad F_i(d)=16M_i^8 d^7\quad(d\in\mathbb N).
\]
In block $i$ we use the gauge $\rho_i$ of \eqref{basicgauge} with
cuts $k_{i,0},\ldots,k_{i,i-1}$. We impose the lower bounds
\begin{equation}\label{seq:cuts}
 k_{i,0}\ge 1+\sum_{h<i}F_h(n_h),\qquad
 k_{i,s+1}\ge F_i(k_{i,s})\quad(0\le s<i-1),
\end{equation}
where $n_h$ is the dimension of block $h$. Partition the coordinates
of block $i$ into $i+1$ sets $I_{i,t}$, $0\le t\le i$, of cardinalities
$N_{i,t}$. Write $m_{i,t}=\sum_{u=0}^t N_{i,u}$ and $n_i=m_{i,i}$.
Require
\begin{equation}\label{seq:sizes}
 N_{i,0}\ge 2k_{i,i-1},\qquad
 N_{i,t+1}\ge F_i(m_{i,t})\quad(0\le t<i).
\end{equation}
Choose a symmetric norm $\nu_i$ on $\mathbb R^{n_i}$ such that
\begin{equation}\label{seq:symmetric}
 c_H\rho_i\le\nu_i\le\rho_i,\qquad
 c((\mathbb R^{n_i},\nu_i))\le\sqrt2,
\end{equation}
where $0<c_H\le1$ is fixed as in Lemma~\ref{smooth}. These choices
are recursive. Once the earlier dimensions are known, choose the
cuts subject to \eqref{seq:cuts} and the separation needed in
Lemma~\ref{smooth}. Then choose the sizes in \eqref{seq:sizes},
increasing the last size if necessary to meet the dimension bound
of the lemma. We may impose any smaller upper bound strictly above
one on the last constant in \eqref{seq:symmetric} by specifying it
before choosing the cuts.

For a set $I$ of coordinates let $P_I$ denote restriction to $I$,
with zeros elsewhere. Define
\begin{align}
 W_i[x]&=\sum_{t=0}^i H^t|P_{I_{i,t}}x|^2,\qquad
 B_i(x)^2=\nu_i(x)^2+W_i[x],\label{seq:weight}\\
 X&=\Big(\bigoplus_{i\ge1}(\mathbb R^{n_i},B_i)\Big)_2 .
 \label{seq:space}
\end{align}
Let $(e_r)_{r\ge1}$ be the coordinate vectors in block order,
each divided by its $X$-norm. This is a normalized $1$-unconditional
basis. Since the added forms satisfy the parallelogram identity,
$c(X)\le\sqrt2$.

The space $X$ is non-Hilbertian. On the first group $I_{i,0}$ the
norm $B_i$ is symmetric. Each ordinary coordinate vector has norm
at most $\sqrt2$, while the vector constant on this group with
Euclidean norm one has norm at least $c_H H^{(i-1)/2}/\sqrt2$ by
the last tail in $\rho_i$. Averaging a comparison quadratic form
over the signed permutations of the group gives a scalar multiple
of the Euclidean form with the same comparison bounds. Thus the
Banach--Mazur distances of these groups from Euclidean space tend
to infinity.

\begin{theorem}\label{seq:classification}
Let $A\subset\mathbb N$ be an infinite set of block indices and
let $X[A]$ denote the sum of those blocks, with their original
indices. For every finite or countably infinite normalized
$K$-unconditional basic sequence $(z_j)_{j\in\mathcal J}$ in $X[A]$
there is an injection $\pi$ into the coordinates of $X[A]$ such that
for every finitely supported scalar family $a=(a_j)$,
\begin{equation}\label{seq:equiv}
 \frac{1}{A_H K}\Big\|\sum_j a_j e_{\pi(j)}\Big\|
 \le \Big\|\sum_j a_j z_j\Big\|
 \le A_H K\Big\|\sum_j a_j e_{\pi(j)}\Big\|.
\end{equation}
The constant $A_H$ depends only on $H$ and is independent of $A$.
\end{theorem}

In the proof, block indices in sums and unions range over $A$.
The lower bounds in \eqref{seq:cuts} and \eqref{seq:sizes} still
hold on omitting other blocks. We compare the tails of a
matrix by rows and by columns and assign the retained columns to
distinct coordinates. The injection need not preserve order.

\subsection{Counting columns on a set of rows}\label{sec:seqcount}

Write $z_j=(x_{ij})_{i\ge1}$, with $x_{ij}\in\mathbb R^{n_i}$. Thus
\begin{equation}\label{seq:mass}
 \sum_i\big(\nu_i(x_{ij})^2+W_i[x_{ij}]\big)=1,\qquad
 \sum_i |x_{ij}|^2\le1 .
\end{equation}
For a set $I$ of $d>K$ rows in block $i$, we claim that
\begin{equation}\label{seq:count}
 \#\{j:|P_Ix_{ij}|^2>M_i^{-2}\}\le F_i(d).
\end{equation}
Let $(\epsilon_j)$ be independent random signs of equal probabilities.
For a set $J$ of $m\ge1$ indices,
\[
 \mathbb E\Big\|\sum_{j\in J}\epsilon_j z_j\Big\|^2
 \le c(X)^{\lceil\log_2 m\rceil}m\le\sqrt2\,m^{3/2}.
\]
Indeed, pad the list with zeros to the next power of two. For the
independent symmetric sums $u,v$ over the two halves, the expectation
of $\|u+v\|^2$ equals that of
$(\|u+v\|^2+\|u-v\|^2)/2$. Apply the definition of $c(X)$ and
iterate. For a fixed row $r$ choose signs to add the $m$ entries
in modulus. Since the coordinate functional has norm at most one,
\[
 \sum_{j\in J}|x_{ij}(r)|
 \le K\Big(\mathbb E\Big\|\sum_{j\in J}\epsilon_j z_j\Big\|^2\Big)^{1/2}
 \le 2K m^{3/4}.
\]
Thus at most $(2K/\delta)^4$ entries in the row exceed $\delta$
in modulus. A column counted in \eqref{seq:count} has an entry
exceeding $1/(M_i\sqrt d)$ on $I$, which gives the bound
$16K^4 M_i^4 d^3\le F_i(d)$.

To apply this count we temporarily delete all groups $I_{i,t}$ with
$m_{i,t}\le K$. Write $R$ for the coordinate projection onto their
union. Then
\begin{equation}\label{seq:rank}
                         \rank R\le 2K .
\end{equation}
Indeed, if $i$ is the last block in which a group is deleted, we
have $\sum_{h<i}n_h\le k_{i,0}\le N_{i,0}\le K$. At most $K$
coordinates are deleted in block $i$ itself. Such a last block
exists whenever there is a deletion, by \eqref{seq:cuts}.
Write $(I-R)z_j=(y_{ij})_i$ and put $b_{ij}=|y_{ij}|$.

\subsection{Comparing rows and columns}

For finitely supported $a=(a_j)$ define
\[
 S(a)=\Big\|\sum_j a_jz_j\Big\|,\qquad
 v_i(r)=\Big(\sum_j a_j^2|y_{ij}(r)|^2\Big)^{1/2},\qquad
 w_i=(a_j b_{ij})_{j\in\mathcal J}.
\]
We apply $\rho_i$ to either vector using the same cuts and appending
zeros as needed. We have $|v_i|^2=|w_i|^2=\sum_j a_j^2 b_{ij}^2$.
We will prove
\begin{equation}\label{seq:comparison}
 B(a)^2:=|a|^2+\sum_i\rho_i(w_i)^2,\qquad
 B(a)\lesssim_H K S(a),\qquad S(a)\lesssim_H K B(a).
\end{equation}
The term $|a|^2$ keeps track of the normalization of the original
vectors, including the coordinates deleted by $R$.

First let $\widehat v_i$ denote the square function $v_i$ formed
with $x_{ij}$ in place of $y_{ij}$. For a real scalar sign sum $U$,
the fourth moment is at most $3(\mathbb E U^2)^2$. H\"older's
inequality gives $\mathbb E|U|\ge(\mathbb E U^2)^{1/2}/\sqrt3$.
Apply this coordinatewise to $U_i=\sum_j\epsilon_j a_jx_{ij}$.
By symmetry, convexity and coordinatewise monotonicity of $\nu_i$,
\[
 \mathbb E\nu_i(U_i)^2
 \ge \nu_i\big((\mathbb E|U_i(r)|)_r\big)^2
 \ge \tfrac13 c_H^2\rho_i(\widehat v_i)^2 .
\]
Moreover, $\mathbb E W_i[U_i]=\sum_j a_j^2 W_i[x_{ij}]$. Thus
\[
 \sum_i\Big(\rho_i(\widehat v_i)^2+\sum_j a_j^2 W_i[x_{ij}]\Big)
 \lesssim_H \mathbb E\Big\|\sum_j\epsilon_j a_j z_j\Big\|^2
 \le K^2 S(a)^2 .
\]
Minimizing over a common set of $k$ rows gives
$\sigma_k(\widehat v_i)^2\ge\sum_j a_j^2\sigma_k(x_{ij})^2$.
Consequently $\rho_i(\widehat v_i)^2\ge\sum_j a_j^2\nu_i(x_{ij})^2$.
By \eqref{seq:mass} and $v_i\le\widehat v_i$ coordinatewise,
\begin{equation}\label{seq:lower}
 |a|^2+\sum_i\rho_i(v_i)^2\lesssim_H K^2 S(a)^2 .
\end{equation}

For $0\le s<i-1$ write $k=k_{i,s}$ and $k'=k_{i,s+1}$. We claim
\begin{align}
 \sigma_{k'}(v_i)^2
 &\le \sigma_k(w_i)^2+\sum_j a_j^2\sigma_k(y_{ij})^2,
 \label{seq:rows}\\
 \sigma_{k'}(w_i)^2
 &\le \sigma_k(v_i)^2+3(k/k')K^2 S(a)^2 .
 \label{seq:cols}
\end{align}
For \eqref{seq:rows} take the $k$ largest entries of $w_i$ in
modulus, or all nonzero entries if fewer. In each corresponding
column retain the $k$ largest entries in modulus. The union of the
row sets has at most $k^2\le k'$ elements. The other columns cost
at most $\sigma_k(w_i)^2$, and the residuals of the retained columns
are bounded by the second term.

For \eqref{seq:cols} take a set $I$ of the $k$ largest entries of
$v_i$. Let $g$ consist of independent random signs on $I$ and
zeros elsewhere. The scalar estimate used above gives
\begin{align*}
 \sum_j |a_j|\,|P_I y_{ij}|
 &\le\sqrt3\,\mathbb E_g\sum_j |a_j|\,|\langle g,y_{ij}\rangle|\\
 &\le\sqrt{3k}\,K S(a).
\end{align*}
Indeed, for each $g$ choose signs on the columns to realize the
sum of the moduli. The map from $X$ to the Euclidean coordinates
of block $i$ after deletion has norm at most one by
\eqref{seq:weight}, and $|g|=\sqrt k$. Now retain the $k'$ largest
numbers $|a_j|\,|P_I y_{ij}|$. The sum of squares of the remaining
numbers is at most the square of the full sum divided by $k'$,
since each remaining number is at most the full sum divided by
$k'$. Off $I$ the cost of all columns is $\sigma_k(v_i)^2$.
This proves \eqref{seq:cols}.

Multiply \eqref{seq:cols} by $H^{s+1}$ and sum. The accumulated
coefficient of $3K^2 S(a)^2$ is bounded independently of the cuts,
since
\[
 \sum_i\sum_{s=0}^{i-2} H^{s+1}\frac{k_{i,s}}{k_{i,s+1}}
 \le \frac1{16}\sum_i M_i^{-8}\sum_{s=0}^{i-2}H^{s+1}<\infty .
\]
The Euclidean terms and first tails cost at most
$2\sum_i|w_i|^2\le 2|a|^2$. Together with \eqref{seq:lower} this
gives $B(a)\lesssim_H K S(a)$. Summing \eqref{seq:rows} in the
same way gives
\begin{equation}\label{seq:vupper}
 \sum_i \rho_i(v_i)^2\lesssim_H B(a)^2 ,
\end{equation}
because $\sum_{i,j}a_j^2\rho_i(y_{ij})^2\le c_H^{-2}|a|^2$ by
\eqref{seq:mass} and \eqref{seq:symmetric}. All these inequalities
hold for one cut as well, with the corresponding double sum empty.

\subsection{Recovering the deleted coordinates}

We prove the remaining inequality in \eqref{seq:comparison}. This
step uses a projection on the coefficient space. Fix a finite set
$J$ supporting $a$, let $Z:\mathbb R^J\to X$ be synthesis by the
original $z_j$, and let $D_a$ be the diagonal matrix with entries
$a_j$. Take the Euclidean orthogonal projection $P$ onto
$\ker(RZD_a)$. By \eqref{seq:rank},
\[
 ZD_aP=(I-R)ZD_aP,\qquad \tr(I-P)\le2K.
\]
Put $V=ZD_aP\epsilon$, with $\epsilon$ a vector of independent
random signs on $J$. The second moment of each coordinate $V_i(r)$
is at most $v_i(r)^2$. In fact it is the squared Euclidean norm
of the row $(a_jy_{ij}(r))_{j\in J}$ multiplied on the right by
$P$. In bounding each tail of $V_i$, retain the positions of the
largest entries of $v_i$. We get
$\mathbb E\sigma_k(V_i)^2\le\sigma_k(v_i)^2$ at every cut.
Using $\nu_i\le\rho_i$ and \eqref{seq:vupper}, we deduce
\begin{equation}\label{seq:projected}
 \mathbb E\|V\|^2
 \le \sum_i\Big(\rho_i(v_i)^2+\sum_j a_j^2 W_i[y_{ij}]\Big)
 \lesssim_H B(a)^2 .
\end{equation}

Put $D_\epsilon=\operatorname{diag}(\epsilon_j)$ and
$p=(P_{jj})_{j\in J}$. The diagonal identity
$\mathbb E D_\epsilon P\epsilon=p$ yields
\[
 \|ZD_a p\|=\|\mathbb E ZD_aD_\epsilon P\epsilon\|
 \le K\,\mathbb E\|V\|\lesssim_H K B(a).
\]
Since $0\le p_j\le1$ and $\|z_j\|=1$,
\[
 \|ZD_a(\mathbf1-p)\|
 \le \sum_j|a_j|(1-p_j)
 \le |a|\sqrt{\tr(I-P)}\le \sqrt{2K}\,|a|.
\]
Adding proves $S(a)\lesssim_H K B(a)$. The projection $P$ depends
on $a$. The injection constructed below works for all $a$.

\subsection{Assigning one coordinate to each column}

For each $j$ let $i(j)$ be the least $i$ with $b_{ij}^2>M_i^{-2}$,
and set $i(j)=\infty$ if there is no such $i$. Put
\[
 J_i=\{j:i(j)=i\},\qquad D_i=\{j\in J_i:b_{ij}^2>H/M_i\}.
\]
If $n_i\le K$ then $y_{ij}=0$ for every $j$. Otherwise
\eqref{seq:count} on the entire block gives $\#J_i\le F_i(n_i)$.
We claim that
\begin{equation}\label{seq:oneblock}
 B(a)^2\asymp_H |a|^2+\sum_i\rho_i(P_{D_i}w_i)^2 .
\end{equation}
Use the partition comparison of Section~\ref{sec:conventions}
on $D_i$, $J_i\setminus D_i$ and the two sets on which $i(j)<i$
and $i(j)>i$. The earlier columns number at
most $\sum_{h<i}F_h(n_h)\le k_{i,0}$. Their contribution consists
only of the Euclidean term, which sums to at most $|a|^2$ over
all blocks. For the later columns, including $i(j)=\infty$, one
has $b_{ij}^2\le M_i^{-2}$. Since $\rho_i(u)^2\le 2M_i|u|^2$,
their contribution in block $i$ is at most $2M_i^{-1}|a|^2$.
The same bound for $\rho_i$ gives a cost at most
$2H\sum_{j\in J_i}|a_j|^2$ on $J_i\setminus D_i$.
The sets $J_i$ are disjoint and $\sum_i M_i^{-1}<\infty$.
This proves \eqref{seq:oneblock}.

For $j\in D_i$ choose the least $t\ge0$ such that
$H^{-t}\le b_{ij}^2$. Then
\[
 0\le t\le i-1,\qquad H^{-t}\le b_{ij}^2<H^{1-t}.
\]
Let $I=\bigcup_{u=0}^t I_{i,u}$. The bound $W_i[y_{ij}]\le1$
gives
\[
 |P_Iy_{ij}|^2\ge b_{ij}^2-H^{-t-1}
 \ge(1-H^{-1})H^{-t}\ge M_i^{-1}>M_i^{-2}.
\]
In particular $m_{i,t}>K$, since otherwise the entire set $I$ would
have been deleted. By \eqref{seq:count}, at most $F_i(m_{i,t})$
columns are assigned this pair $(i,t)$. By \eqref{seq:sizes} we
can inject all of them into $I_{i,t+1}$. These injections have
disjoint ranges. Denote the resulting indices in the normalized
basis by $\pi(j)$.

If $u$ is the ordinary coordinate vector at the chosen position,
then $e_{\pi(j)}=\lambda_j u$, where
\[
 \lambda_j=(\nu_i(u)^2+H^{t+1})^{-1/2}
 \asymp_H b_{ij},\qquad \tfrac12\le H^{t+1}\lambda_j^2\le1 .
\]
Here $\nu_i(u)\le1$. By symmetry and monotonicity of $\rho_i$
and \eqref{seq:symmetric}, with $D=\bigcup_i D_i$ we have
\[
 \Big\|\sum_{j\in D}a_j e_{\pi(j)}\Big\|^2
 \asymp_H \sum_{j\in D}|a_j|^2+\sum_i\rho_i(P_{D_i}w_i)^2 .
\]
No coordinate in a group $I_{i,0}$ has been used. Assign the
remaining indices to one such coordinate each, in distinct blocks.
Their normalized vectors span an isometric Euclidean sum. The two
parts have disjoint supports, so the norm of their sum lies between
the larger of their norms and the sum of their norms. It follows
from \eqref{seq:oneblock} that
\[
                 \Big\|\sum_j a_j e_{\pi(j)}\Big\|\asymp_H B(a).
\]
Together with \eqref{seq:comparison} this proves
Theorem~\ref{seq:classification}.
\hfill$\square$

\begin{remark}
The linear dependence on $K$ in the two-sided equivalence constant
has optimal order even for two vectors. Take normalized coordinates
$u,v$ in different blocks and let $z_1=u$,
$z_2=(u+\delta v)/(1+\delta^2)^{1/2}$ for $0<\delta\le1$.
Their span is Euclidean. In the coordinates $u,v$, the map fixing
$z_1$ and negating $z_2$ sends $(s,t)$ to $(s-2t/\delta,-t)$,
so the sign constant is comparable to $\delta^{-1}$.
But $\|z_1-z_2\|\le\delta$, whereas any two distinct normalized
coordinates have distance at least one.
\end{remark}

\subsection{From the graph estimate to all subspaces}\label{sec:finish}

\begin{proof}[Proof of the Main Theorem assuming Theorem~\ref{graph}]
Choose $H$ from Theorem~\ref{graph}. In the construction of
Section~\ref{sec:weighted} impose also the requirements of
Proposition~\ref{prop:unweighted} with $L_i=i$. To see that the
choices are compatible, start block $i$ with the preceding dimensions
and the upper bounds on $c$ already fixed. Choose the smoothing
parameter of Lemma~\ref{smooth} accordingly. The extra lower bound
on $k_{i,0}$ in \eqref{seq:cuts} uses only earlier dimensions.
At each successive cut the extra lower bound uses only its predecessor
and $i$. Thus the sequential choice allowed in Theorem~\ref{graph}
applies. Finally choose the group sizes as in \eqref{seq:sizes}.
The graph estimate holds for every resulting dimension $n_i$.

On dropping the forms $W_i$, we obtain
$X^0=(\bigoplus_i(\mathbb R^{n_i},\nu_i))_2$ of
Proposition~\ref{prop:unweighted}. The weighted space $X$ embeds
isometrically as a closed subspace of $X^0\oplus_2\ell_2$ by
\[
 (x_i)_i\longmapsto
 \big((x_i)_i,(H^{t/2}P_{I_{i,t}}x_i)_{i,t}\big),
\]
where the second component is the Hilbert sum of the coordinate
groups. By the observation after Lemma~\ref{split},
$X^0\oplus_2\ell_2$ is isomorphic to $X^0$ with distortion at most $10$.
Pulling bases back under this embedding and normalizing shows that
there is one $K_0$ for which every infinite-dimensional closed
subspace $Y$ of $X$ has a normalized $K_0$-unconditional basis.

Apply Theorem~\ref{seq:classification} to that basis $(z_j)$.
The correspondence $z_j\mapsto e_{\pi(j)}$ extends to an isomorphism
from $Y$ onto the closed coordinate span indexed by $\pi(\mathbb N)$,
with distortion at most $A_H^2K_0^2$. The range is the image of
a norm-one coordinate projection. Enumerating its coordinates in
increasing order and pulling them back gives a basis of $Y$
equivalent to a subsequence of $(e_r)$ in its original order.
The space $X$ is non-Hilbertian by Section~\ref{sec:weighted}.
\end{proof}

\section{Geometry of the weighted sum}\label{sec:geometry}

The results of this section and the next two sections are independent
of Theorem~\ref{graph}. We use the notation
\[
 E_i=(\mathbb R^{n_i},B_i),\quad X_{\ge i}=(\bigoplus_{h\ge i}E_h)_2,
 \quad d_i=\sum_{h<i}n_h,\quad \varepsilon_i=2^{-i-3}.
\]
Write $b(F)=d(F,\ell_2^{\dim F})$ for a nonzero finite-dimensional
space $F$ and put $b(0)=1$. Choose $\delta_i\le\varepsilon_i$ from
Lemma~\ref{liftquot} with parameters $\max(1,d_i),\varepsilon_i$.
Throughout the rest of the paper we require
\begin{equation}\label{geom:tail}
 c(X_{\ge i})\le 1+\delta_i \qquad(i\ge1).
\end{equation}
At stage $h$, impose the minimum of the bounds for $i\le h$ on
the symmetric norm in \eqref{seq:symmetric}. Adding $W_h$ preserves
each bound. This prescription is compatible with every earlier
choice, including those in Section~\ref{sec:finish}.

\subsection{Euclidean estimates}

The constant $c$ passes to subspaces and to quotients, in the latter
case by taking almost minimal representatives. Also $c(Z^*)=c(Z)$,
since $c(Z)^{1/2}$ is the norm on $Z\oplus_2 Z$ of the map
$(x,y)\mapsto 2^{-1/2}(x+y,x-y)$ and its adjoint has the same
formula. Hence every subspace of a quotient of $X_{\ge i}$ of
dimension at most $d_i$ has Euclidean distance at most
$1+\varepsilon_i$. The same holds for $X^*$ with the corresponding
tails. In particular these spaces are asymptotically Hilbertian.
They are reflexive, being Hilbert sums of finite-dimensional spaces.

\begin{proposition}\label{geom:rate}
Given any function $f:\mathbb N\to[1,\infty)$ tending to infinity,
the parameters can be chosen so that $b(F)\le f(n)$ for every
$n$-dimensional subspace of every quotient of $X$ or of $X^*$,
for all sufficiently large $n$. Nevertheless $X$ has cotype $2$,
fails type $2$ and is not a weak Hilbert space.
\end{proposition}

\begin{proof}
Choose strictly increasing integers $r_j$ such that
$f(n)\ge 2\sqrt{3H^j}$ for $n\ge r_j$. For the tail after block
$j$ impose also the bound from Lemma~\ref{liftquot} for
$r_{j+1}$ and $1/2$. Suppose $r_j\le n<r_{j+1}$. On the first
$j$ blocks replace the norm by the Euclidean norm. This costs
distortion at most $\sqrt{3H^j}$, since
\begin{equation}\label{geom:rough}
 |x|^2\le W_i[x]\le B_i(x)^2\le 3H^i|x|^2 .
\end{equation}
The modified sum satisfies the required bound on $c$ for its
entire length. Lemma~\ref{liftquot} gives distance at most $3/2$
for the indicated subquotients in the new norm. Subspaces, quotients
and duals preserve the distortion bound for the change of norm.

For arbitrary vectors $x_1,\ldots,x_m$ the calculation preceding
\eqref{seq:lower}, up to the application of unconditionality, gives
\[
 \sum_j\|x_j\|^2\lesssim_H
      \mathbb E\Big\|\sum_j\epsilon_j x_j\Big\|^2
\]
for independent symmetric signs. Indeed the squared tail of the
coordinate square function dominates the sum of the squared tails
of the columns, since it minimizes over one common deleted set.
This proves cotype $2$. Taking the ordinary coordinate vectors of
$I_{i,0}$ gives an unbounded ratio of the right side to the left
by the last cut, so type $2$ fails.

For the last assertion let $F$ be the coordinate space on $I_{i,0}$
and $m=\dim F$. Recall that the weak Hilbert property would give
constants $a>0$ and $D<\infty$ independent of $F$, and a projection
$P$ on $F$ with rank $r\ge am$, $\|P\|\le D$ and $b(PF)\le D$.
Use $\gamma_2(T)$ for the infimum of $\|A\|\|B\|$ over factorizations
$T=BA$ through a Hilbert space. It is subadditive by taking Hilbert
sums of factorizations with the two factors rescaled to equal norm.
It satisfies the operator ideal inequality, and
$\gamma_2(I_F)=b(F)$ by restricting the intermediate space to the
image of the first factor. Thus $\gamma_2(P)\le D^2$. Average the
conjugates of $P$ under all signed permutations of $I_{i,0}$, which
act isometrically on $F$. The result is $(r/m)I_F$, first by sign
averaging and then by permutation averaging. Consequently
$a b(F)\le D^2$, contradicting Section~\ref{sec:weighted}.
The same argument on $F^*$ applies to $X^*$, since the coordinate
inclusion of $F^*$ is isometric and $b(F^*)=b(F)$.
\end{proof}

In fact $X$ and $X^*$ have type $p$ for every $1\le p<2$.
To see this, fix $p<r<2$ and take a tail with $c\le 2^{2/r-1}$.
The dyadic argument of Section~\ref{sec:seqcount} bounds the
root mean square of a sign sum of $m$ vectors of norm at most
one in that tail by $2m^{1/r}$. Normalize a finite list by
$\sum_j\|x_j\|^p=1$. At most $2^{(l+1)p}$ norms lie in
$(2^{-l-1},2^{-l}]$. The triangle inequality in $L_2$ gives the
bound $2^{1+p/r}\sum_{l\ge0}2^{-l(1-p/r)}$ on the root mean square.
The finite head is isomorphic to a Euclidean space and the dual
tail satisfies the same estimate on $c$.

\subsection{Subspaces and quotients as sums of finite-dimensional spaces}

Call a sequence of finite-dimensional spaces $(G_i)$ admissible if
\begin{equation}\label{geom:admissible}
 \dim G_i\le n_i,\qquad
 c(G_i)\le 1+\min_{h\le i}\delta_h .
\end{equation}
Zero terms are allowed. Write $G=(\bigoplus_i G_i)_2$.

\begin{lemma}\label{geom:decompose}
If $(G_i)$ is admissible and $Y$ is a closed subspace of $G$, put
\[
 Y_i=Y\cap(\bigoplus_{h\ge i}G_h)_2,\qquad D_i(Y)=Y_i/Y_{i+1}.
\]
Then $(D_i(Y))$ is admissible and
$Y\simeq(\bigoplus_i D_i(Y))_2$ with absolute distortion.
Every space obtained from $X$ by finitely many passages to closed
subspaces, quotients or duals is isomorphic to a sum of this kind.
Each such infinite-dimensional space absorbs every separable
Hilbert space as an $\ell_2$-summand.
\end{lemma}

\begin{proof}
Projection onto $G_i$ gives the dimension bound. The estimate
on $c$ passes to the quotient of a subspace of the tail. Since
$\dim G_i\le n_i\le d_{i+1}$, the isomorphism follows from
Lemma~\ref{split} with $\alpha_i=\varepsilon_{i+1}$, and the
absorption assertion follows from the observation there.

Admissibility is preserved by taking the dual of each term. A
quotient of a reflexive space is the dual of the annihilator of
its kernel. Applying these facts inductively proves the remaining
claim, since isomorphisms transport subspaces and induce
isomorphisms of the corresponding quotients.
\end{proof}

For every $\varepsilon>0$, each normalized weakly null sequence
in an admissible sum has a subsequence $(1+\varepsilon)$-equivalent
to the unit vector basis of $\ell_2$. Choose increasing indices
and successive disjoint block intervals so that the distance
of the $j$th selected vector to its normalized restriction is at most
$\eta 2^{-j}$. This is possible since every fixed initial projection
has finite rank. The restrictions span $\ell_2$ isometrically, and
Cauchy--Schwarz bounds the error on linear combinations by $\eta$
times the Euclidean coefficient norm. Take $\eta<\varepsilon/(1+\varepsilon)$.
Hence no non-Hilbertian subspace has a subsymmetric basis, since a
normalized basis is weakly null by reflexivity and a subsymmetric
basis is equivalent to each subsequence. In particular $X$ has no
symmetric basis.

\section{Operators and unconditional bases}\label{sec:operators}

\subsection{The off-diagonal part of an operator}

Let $(G_i)$ and $(F_i)$ be admissible, with sums $G$ and $F$.
For $T:G\to F$ denote its matrix entries by $T_{ij}:G_j\to F_i$
and set $\Delta T=\bigoplus_i T_{ii}$.

\begin{theorem}\label{op:off}
For every bounded $T:G\to F$ one has
\[
                  \gamma_2(T-\Delta T)\le C_1\|T\|
\]
with a numerical constant $C_1$.
\end{theorem}

\begin{proof}
Since $\|\Delta T\|\le\|T\|$, we may assume that $T_{ii}=0$.
In $F_i$ let $V_i$ be the sum of the images of $T_{ij}$ for $j<i$.
Its dimension is at most $d_i$. By Lemma~\ref{liftquot} it is
uniformly Euclidean. Applying the same lemma to the quotient map
$F_i^*\to V_i^*$ gives a uniformly bounded lifting. Its adjoint
is a projection $Q_i:F_i\to V_i$. Hence $Q=\bigoplus_i Q_i$ has
uniformly Hilbertian range and $\gamma_2(QT)\lesssim\|T\|$.

Put $R=(I-Q)T$. Its column on $G_i$ takes values in the sum of
the $F_j$ for $j<i$. In particular $G_i/\ker(R|_{G_i})$ has
dimension at most $d_i$ and is uniformly Euclidean, again by
Lemma~\ref{liftquot}. The sum of the quotient maps is a quotient
map onto the Hilbert sum of these spaces. Its kernel is contained
in $\ker R$, first on finite sums and then by continuity. Thus
$R$ factors through this sum with $\gamma_2(R)\lesssim\|T\|$.
\end{proof}

\begin{theorem}\label{op:tests}
Suppose $G$ and $F$ are infinite dimensional.
\begin{enumerate}
\item $G$ embeds isomorphically in $F$ if and only if $G_i$ embeds
in $F_i\oplus_2\ell_2^{n_i}$ with uniformly bounded distortion.
\item $G$ embeds as a complemented subspace of $F$ if and only if
there are uniformly bounded maps $T_i:G_i\to F_i$, $S_i:F_i\to G_i$
such that
\[
                      \sup_i\gamma_2(I_{G_i}-S_iT_i)<\infty .
\]
\item $G\simeq F$ if and only if the maps in (2) can be chosen
to satisfy in addition $\sup_i\gamma_2(I_{F_i}-T_iS_i)<\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
Given an embedding $T$ of norm one and inverse norm $D$ on its
range, write $T=\Delta T+BA$ by Theorem~\ref{op:off}, where $A$
takes values in a Hilbert space, $\|B\|\le1$ and
$\|A\|\le C_1+1$. Then
\[
       D^{-1}\|x\|\le\|T_{ii}x\|+\|Ax\|\quad(x\in G_i).
\]
The space $A(G_i)$ has dimension at most $n_i$. In particular the
distortion in (1) can be taken at most a numerical multiple of $D$.
Conversely take the sum of the rescaled embeddings and absorb the
Hilbert summand into $F$ by Lemma~\ref{geom:decompose}.

If $ST=I_G$, the operator $I_G-(\Delta S)(\Delta T)$ factors
through a Hilbert space by Theorem~\ref{op:off}, on subtracting
the two products. Compression to $G_i$ gives (2). The same
calculation with $TS=I_F$ gives the other condition in (3).

Conversely put $T=\bigoplus T_i$ and $S=\bigoplus S_i$. Summing
balanced factorizations produces $I_G-ST=BA$ through a separable
Hilbert space $U$. The maps
\[
 J:G\longrightarrow F\oplus_2 U,\quad Jx=(Tx,Ax),\qquad
 R:F\oplus_2 U\longrightarrow G,\quad R(y,u)=Sy+Bu
\]
satisfy $RJ=I_G$. This proves (2) by absorption. Under the additional
hypothesis in (3), the projection
\[
              I-JR=\begin{pmatrix} I_F-TS&-TB\\-AS&I_U-AB\end{pmatrix}
\]
factors through a Hilbert space, since each entry does. Its range
is Hilbertian, as the first factor is bounded below on this range.
Thus $F\oplus_2 U$ is isomorphic to $G$ plus a separable Hilbert
space. Absorption on both sides proves (3).
\end{proof}

\subsection{Incomparable subspaces and closed ideals}

Recall that $X[A]=(\bigoplus_{i\in A} E_i)_2$ for a set of block
indices $A$. For infinite $A,B$ we have
\begin{equation}\label{op:sets}
 X[A]\hookrightarrow X[B]
 \quad\Longleftrightarrow\quad A\setminus B\text{ is finite}
 \quad\Longleftrightarrow\quad X[A]\text{ embeds complementably in }X[B].
\end{equation}
Indeed, at indices in $A\setminus B$, Theorem~\ref{op:tests}(1)
requires $b(E_i)$ uniformly bounded, whereas $b(E_i)\to\infty$.
In the other direction retain the common blocks and absorb the
finite-dimensional space, up to isomorphism, in a Hilbert summand.
In particular an almost disjoint family of infinite sets gives
pairwise incomparable complemented subspaces. Even a common
subspace of quotients of two such sums must be Hilbertian up to
isomorphism. The decompositions of Lemma~\ref{geom:decompose} have
zero terms outside their respective index sets. An isomorphism
between them therefore factors through a Hilbert space by
Theorem~\ref{op:off} and finite rank of its diagonal.

\begin{proposition}\label{op:ideals}
If $G$ is a non-Hilbertian admissible sum, the algebra
$\mathcal L(G)$ has $2^{2^{\aleph_0}}$ closed two-sided ideals.
This applies to every non-Hilbertian space in
Lemma~\ref{geom:decompose}.
\end{proposition}

\begin{proof}
Let $\mathcal J$ be the operator norm closure of the operators on
$G$ factoring through Hilbert space. By Theorem~\ref{op:off} every
block scalar operator is central modulo $\mathcal J$. Choose
$i_j$ strictly increasing with $b(G_{i_j})\to\infty$. Such a
sequence exists since uniform Euclidean comparisons would sum to
a Hilbert space isomorphism. Let $M_\lambda$ act by $\lambda_j I$
on $G_{i_j}$ and by zero on the remaining terms. This gives an
isometric algebra embedding
\[
 \ell_\infty/c_0\ \longrightarrow\
       Z\big(\mathcal L(G)/\mathcal J\big),\qquad
       [\lambda]\longmapsto [M_\lambda].
\]
Indeed finite truncations have finite rank. For $\gamma_2(S)<\infty$,
compression to $G_{i_j}$ gives
\[
 b(G_{i_j})|\lambda_j|\le\gamma_2(S)+
                     b(G_{i_j})\|M_\lambda-S\| .
\]
Divide by $b(G_{i_j})$ and take the upper limit to get the converse
bound, which persists on taking the closure.

The sets of initial segments of infinite binary strings, coded by
integers, form an almost disjoint family of cardinality
$\mathfrak c=2^{\aleph_0}$. Its characteristic functions yield
$\mathfrak c$ nonzero pairwise orthogonal central idempotents.
Different subfamilies generate different closed two-sided ideals,
since multiplication by an omitted idempotent annihilates the
ideal generated by the others. Take inverse images in $\mathcal L(G)$.
There are at most $2^{\mathfrak c}$ ideals by separability of $G$.
\end{proof}

\subsection{Uniqueness of the unconditional basis}

We use equivalence up to permutation in the sense of
Casazza and Kalton \cite{CKU}. For a set $A$ of individual
coordinates write $X_A=[e_r:r\in A]$.

\begin{theorem}\label{op:unique}
Fix an infinite set $I$ of block indices and put $G=X[I]$.
Every normalized $K$-unconditional basis of $G$ is, after a
permutation, $C_H K^3$-equivalent to its normalized coordinate
basis. The dual $G^*$ also has a unique normalized unconditional
basis up to permutation and equivalence. The coordinate basis of
$G$ is permutatively equivalent to that of $G\oplus_2 G$.

More precisely, if $X_A$ is a coordinate subspace of $G$ and $G$
embeds into $X_A$ with distortion $D$, the two normalized coordinate
bases are permutatively $C_H D$-equivalent.
\end{theorem}

\begin{proof}
Assume such an embedding is given. For $i\in I$ let $A_i$ be the
part of $A$ in block $i$. The proof of Theorem~\ref{op:tests}(1)
gives contractions
\[
 V_i:E_i\longrightarrow P_{A_i} E_i\oplus_2\ell_2^{n_i},
 \qquad \|V_i x\|\ge (C_2D)^{-1} B_i(x)
\]
for a numerical $C_2$. Choose the least integer $R\ge1$ with
$H^R\ge C_3 D^2$, where $C_3$ depends only on $H$ and will be
fixed below.

For $0\le t\le i-R-1$ we claim that
\begin{equation}\label{op:count}
        \#\Big(A_i\cap\bigcup_{u\le t+R}I_{i,u}\Big)>N_{i,t+1}/2 .
\end{equation}
Let $m=N_{i,t+1}$ and define $Z:\mathbb R^m\to
P_{A_i}E_i\oplus_2\ell_2^{n_i}$ by taking as columns the images
under $V_i$ of the normalized coordinates of $I_{i,t+1}$.
If \eqref{op:count} fails, the orthogonal projection $P$ onto the
kernel of the displayed output coordinates of $Z$ has rank at least
$m/2$. For a vector $\epsilon$ of independent signs and $k=k_{i,i-1}$,
\[
 \mathbb E\sigma_k(P\epsilon)^2
 \ge \tr P-\Big(k\sum_j\mathbb E|(P\epsilon)_j|^4\Big)^{1/2}
 \ge m/2-\sqrt{3km}\ge m/4.
\]
Here the rows of $P$ have norm at most one, and $m\ge48k$ by
\eqref{seq:sizes}. The source coordinates have the same ordinary
norm, at most $(2H^{t+1})^{1/2}$. The last tail gives
\[
  \mathbb E\|ZP\epsilon\|^2
       \ge \frac{c_H^2}{8C_2^2D^2}H^{i-t-2}m .
\]
On the target use the quadratic form $W_i[y]+|h|^2$ on pairs
$(y,h)$. Its expected value on $ZP\epsilon$ is at most $m$, since
right multiplication by $P$ contracts every row and the columns
of $Z$ have norm at most one. On the surviving coordinates,
$\nu_i(y)^2\le 2H^i|y|^2\le 2H^{i-t-R-1}W_i[y]$.
Thus the expectation is at most $3H^{i-t-R-1}m$.
Choosing $C_3>24HC_2^2/c_H^2$ proves \eqref{op:count}.

Reserve one coordinate in each nonempty $A_i$. In order of increasing
$t$ as in \eqref{op:count}, assign $I_{i,t}$ to distinct unused
coordinates of $A_i$ at levels between $t$ and $t+R$. This is
possible since $N_{i,t+1}/2>2m_{i,t}+1$, even after omitting all
earlier levels, the previous choices and the reserve. For a match
from $t$ to $u$ the ratio of the norms of the ordinary target and
source vectors is between $1$ and $H^{R/2}$ by \eqref{seq:weight}
and symmetry. Thus, for normalized vectors, the $\nu_i$ terms
compare within $H^{R/2}$ by coordinatewise monotonicity. The
weighted quadratic terms compare within a factor two, since each
normalized coordinate has $W_i$-mass in $[1/2,1]$.

The unassigned source coordinates are at levels $t\ge i-R$.
Their normalized basis is $C H^{R/2}$-equivalent to the Euclidean
basis by \eqref{geom:rough} and the lower bound on $W_i$ just
given. Match them to reserved coordinates in distinct blocks,
which form an isometric Euclidean sequence. The two parts combine
with a factor at most two by unconditionality. Since
$H^{R/2}\le \sqrt{HC_3}D$, the claimed injection follows.

In the opposite direction use inclusion. The Cantor--Bernstein
bijection agrees on one piece with the first injection and on the
other with the inverse of the second. Combining the estimates on
these pieces costs at most another factor two. This proves the
coordinate assertion. Apply Theorem~\ref{seq:classification} to
any normalized $K$-unconditional basis of $G$. Its coefficient
map onto some $X_A$ has distortion at most $(A_H K)^2$, so the
equivalence constant after permutation is at most
$A_H K\cdot C_H(A_H K)^2$.

For the dual, the biorthogonal functionals of a normalized
unconditional basis of $G^*$ form an unconditional basis of $G$
by reflexivity. Their norms are between one and the supremum of
the norms of the singleton projections. Normalize, apply uniqueness
in $G$, and dualize the equivalence.

Finally, for each $i\in I$, inject two copies of $I_{i,t}$ into
$I_{i,t+1}$ for $t<i$. The sizes suffice. Each copy separately
has the preceding comparison with shift one, and the two images
are disjoint. The remaining groups $I_{i,i}$ in both copies are
uniformly Euclidean and can be assigned to one unused coordinate
of $I_{i,0}$ per block. The reverse injection goes into the first
copy. Cantor--Bernstein gives the last assertion.
\end{proof}

\section{Classification of the subspaces}\label{sec:classification}

For a separable Banach space $G$, let $\mathcal S(G)$ be the set
of its infinite-dimensional closed subspaces, with the Effros Borel
structure generated by the sets $\{Y:Y\cap U\ne\varnothing\}$ for
open $U\subset G$. A Borel reduction of one relation to another is
a Borel map preserving and reflecting the relation. On the compact
space $\mathcal P=\prod_{j\ge1}\{0,\ldots,j\}$ define
\begin{align*}
 x\preceq y &\quad\Longleftrightarrow\quad \sup_j(x_j-y_j)<\infty,\\
 x\,E_{K_\sigma}\,y &\quad\Longleftrightarrow\quad
                                  \sup_j|x_j-y_j|<\infty .
\end{align*}
These are universal for $K_\sigma$ quasiorders and equivalence
relations, respectively, under Borel reduction. We recall the
argument below. See Rosendal \cite{Ros} and the use of the
equivalence relation in \cite[Section~6]{OR}.

\begin{theorem}\label{class:main}
Let $G$ be a non-Hilbertian admissible sum.
\begin{enumerate}
\item On $\mathcal S(G)$ each of isomorphism, mutual isomorphic
embeddability and mutual complemented embeddability is Borel
bireducible with $E_{K_\sigma}$.
\item Isomorphic embeddability on $\mathcal S(G)$ is Borel
bireducible with $\preceq$. The same is true of complemented
embeddability on $\mathcal S(X)$.
\end{enumerate}
In particular the first assertion persists in every non-Hilbertian
subspace of every quotient of $X$ or $X^*$.
\end{theorem}

This gives a Banach space counterpart to the complexity assertion
of Oikhberg and Rosendal \cite[Theorem~1.1]{OR}. In particular the
possibility raised on p.~3 of that paper, that isomorphism might be
complete analytic on the subspaces of every separable non-Hilbertian
space, is excluded. The upper bound here gives simultaneous tests
for several relations. For the connection between isomorphism and
common finite-dimensional pavings in asymptotically Hilbertian
spaces see \cite[Section~7]{JLS}.

\subsection{The two model relations}

Let $\mathcal R$ be a $K_\sigma$ quasiorder on a Polish space,
that is, a reflexive transitive relation whose graph is a countable
union of compact sets. Write $\mathcal R=\bigcup_{p\ge1}K_p$ with
$K_p$ compact, increasing and $K_p\circ K_p\subset K_{p+1}$.
One obtains the last condition by adjoining the compact composition
at each step. For a countable base $(U_l)$ put
\[
 a_l(x)=\min\{p:\exists z\in U_l,\ (z,x)\in K_p\},
 \qquad \min\varnothing=\infty .
\]
This function is Borel since the projection of a relatively open
subset of a compact metric space is $\sigma$-compact. Assign each
pair $(l,q)$ of positive integers a distinct index $j\ge q$, and
put $f_j(x)=q-\min(q,a_l(x))$, using zero elsewhere.
If $(x,y)\in K_m$ and $a_l(x)=p<\infty$, then
$a_l(y)\le\max(m,p)+1$. Thus $f(x)\preceq f(y)$.
If $x$ is unrelated to $y$ in this direction, take $p$ with
$(x,x)\in K_p$. For every $q$ choose $U_l$ containing $x$ and
disjoint from the compact section $\{z:(z,y)\in K_q\}$. The
corresponding difference is at least $q-p$. This proves universality
of $\preceq$. For an equivalence relation apply the test in both
directions. The two displayed models are themselves $K_\sigma$
by fixing an integer bound and then taking the union.

\subsection{Upper bounds}

We give details of the measurability in Lemma~\ref{geom:decompose}.
Choose Borel functions $v_j(Y)$ dense in $Y$. For instance, for
each basic ball meeting $Y$, choose successively the first basic
ball of diameter less than $2^{-k}$ meeting $Y$ with closure
contained in the preceding ball. The centers converge to a point
of $Y$ in the starting ball. Use zero for an empty intersection.

The tail intersections $Y_i$ also have Borel dense sequences.
Indeed, for the projection $P_{<i}$ onto the first $i-1$ summands
choose greedily a basis from $(P_{<i}v_j(Y))_j$ for its span.
All choices and the rank are Borel by finite minors. Lifting this
basis by the corresponding $v_j(Y)$ defines a section $L_i$ on
$P_{<i}Y$. Applying $I-L_iP_{<i}$ to the dense sequence gives
the required sequence in $Y_i$. Similarly choose representatives
in $Y_i$ for a basis of $D_i(Y)$ using the $i$th projection.
The quotient norm of any rational combination is Borel, being
the infimum of distances to the dense sequence of $Y_{i+1}$.

For each $i$ choose a finite list of spaces containing zero and
approximating every space of dimension at most $n_i$ within
distortion strictly less than two. In a fixed dimension an Auerbach
basis puts the norm between $\|\cdot\|_\infty$ and $\|\cdot\|_1$.
These norms form a compact family in the topology of uniform
convergence on the Euclidean unit sphere, by equicontinuity and
closedness. This supplies the finite list. Code $D_i(Y)$ by the
first suitable entry of matching dimension. The strict comparison
can be tested by rational invertible matrices, with operator norms
computed on rational vectors. The code is therefore Borel.

On the compact product of the finite lists apply the tests of
Theorem~\ref{op:tests} to corresponding entries. For a fixed integer
bound on all norms, distortions and factorization constants occurring
in a test, each coordinate condition selects a subset of a finite
set, so their intersection is closed. Taking a union over the bound
gives a $K_\sigma$ relation. These tests are quasiorders on the
entire product, and the two-sided inverse test is an equivalence
relation. Indeed the embeddings into spaces enlarged by Hilbert
summands compose, with the final Hilbert part reducible to dimension
$n_i$ by restricting to its image. For the inverse tests use
\[
 I-SS'T'T=(I-ST)+S(I-S'T')T
\]
and the operator ideal inequality, and likewise in the other order.
Replacing each entry by a uniformly isomorphic one preserves all
the tests. Thus the finite lists need not satisfy
\eqref{geom:admissible}. On actual subspaces the tests are exact
by Lemma~\ref{geom:decompose} and Theorem~\ref{op:tests}. This
proves all the upper bounds.

\subsection{Lower bounds on every non-Hilbertian admissible sum}

Choose increasing indices $i_j$ with $b_j=b(G_{i_j})\ge 2^j$.
On $G_{i_j}$ fix a Euclidean norm $|\cdot|_j$ such that
$|u|_j\le\|u\|\le 2b_j|u|_j$. For $0\le t\le j$ set
\[
     \|u\|_{j,t}^2=\|u\|^2+2^{2(j-t)}|u|_j^2,
     \qquad V_{j,t}=(G_{i_j},\|\cdot\|_{j,t}).
\]
Each $V_{j,t}$ is a graph in the sum of $G_{i_j}$ and a Euclidean
space, so it satisfies the same upper bound on $c$. Also
\begin{equation}\label{class:dist}
   2^{-1/2}b_j2^{t-j}\le b(V_{j,t})\le\sqrt5\,b_j2^{t-j}.
\end{equation}
The left side follows by comparing the new norm with the original
one and using multiplicativity of distortion bounds. The right
side follows by comparison with $2^{j-t}|\cdot|_j$ and $b_j\ge2^j$.

Send $x\in\mathcal P$ to the sum $V(x)=(\bigoplus_j V_{j,x_j})_2$
with zero terms off the indices $i_j$. Realize it as a graph sum
in $G\oplus_2\ell_2$ and use a fixed isomorphism onto $G$.
This is Borel since finite rational combinations of graph vectors
give a dense sequence depending on finitely many coordinates.
If $x_j\le y_j$, $V_{j,x_j}$ embeds isometrically in
$V_{j,y_j}$ plus a Hilbert space, by adding the square root of the
difference of the quadratic forms. If $x_j>y_j$ the identity has
distortion at most $2^{x_j-y_j}$. Thus $x\preceq y$ implies
$V(x)\hookrightarrow V(y)$, and bounded absolute difference gives
an isomorphism by the block identities.

Conversely an embedding implies
$b(V_{j,x_j})\lesssim b(V_{j,y_j})$ uniformly in $j$, by
Theorem~\ref{op:tests}(1). Indeed adjoining a Euclidean summand
does not increase Euclidean distortion. Now \eqref{class:dist}
implies $x\preceq y$. This proves the claimed lower bounds for
ordinary embeddability and for all three equivalence relations.
Passing to an isomorphic space preserves the assertions, since a
fixed isomorphism and its inverse send closed subspaces to closed
subspaces and preserve the Borel structure defined by open sets.

\subsection{Complemented embeddings in the weighted space}

For $0\le t\le i$ let $U_{i,t}$ be the span of the first $N_{i,0}$
coordinates in each group $I_{i,s}$ for $i-t\le s\le i$.
Then
\[
                       b(U_{i,t})\asymp_H H^{t/2}.
\]
The upper bound follows from \eqref{geom:rough} and the minimum
weight. For the lower bound restrict to the chosen coordinates in
$I_{i,i-t}$. Their number is at least twice the last cut. The
ordinary unit vectors have norm at most $\sqrt{2H^{i-t}}$, and
the flat Euclidean unit vector has norm at least
$c_H H^{(i-1)/2}/\sqrt2$. Average the comparison form as in
Section~\ref{sec:weighted}.

For $x\in\mathcal P$ let $U(x)=(\bigoplus_i U_{i,x_i})_2\subset X$.
This coordinate choice is Borel. An embedding of $U(x)$ in $U(y)$
forces $x\preceq y$ by Theorem~\ref{op:tests}(1) and the displayed
comparison. Suppose $x_i-y_i\le m$ for all $i$, with $m\ge0$.
When $x_i\le y_i$ use the coordinate inclusion. Otherwise let
$a=x_i-y_i$. Remove the $a$ highest groups of the source and move
each remaining group from $s$ to $s+a$. This is a bijection onto the
target coordinates in that block. By symmetry of $\nu_i$ and
\eqref{seq:weight}, its norm is at most $H^{m/2}$ and the inverse
is contractive. The removed groups together are uniformly Euclidean
with a bound depending only on $H,m$, by \eqref{geom:rough} and
their minimum weights. Coordinate projections split the two parts
with absolute distortion. Thus $U(x)$ embeds complementably in
$U(y)\oplus_2\ell_2\simeq U(y)$. This proves the last assertion
of Theorem~\ref{class:main}.
\hfill$\square$

\subsection{Crude finite representability}

Write $V\prec_f G$ if some $D<\infty$ works as an upper bound on
the distortion of embeddings in $G$ of all finite-dimensional
subspaces of $V$. This is crude finite representability.

\begin{proposition}\label{class:finite}
Let $G$ be an infinite-dimensional admissible sum and $V$ separable.
Then $V\prec_f G$ if and only if $V$ embeds in $G$. In particular
on $\mathcal S(G)$ mutual crude finite representability and
biembeddability coincide.
\end{proposition}

\begin{proof}
Suppose $V\prec_f G$. Take an increasing family of finite-dimensional
subspaces with dense union in $V$ and contractions on them into $G$
bounded below by $D^{-1}$. On the union these maps define a linear
embedding into the ultrapower $G_{\mathcal U}$ for a free ultrafilter
on $\mathbb N$, by using zero before a vector enters the family.
The embedding extends to $V$.

The weak ultralimit is a contractive projection of $G_{\mathcal U}$
onto the constant copy of $G$ by reflexivity. Its kernel $N$ is
Hilbertian. Indeed, any fixed finite head of a representative of
an element of $N$ converges in norm to zero along $\mathcal U$.
For any two elements of $N$ we may therefore delete the first $i-1$
terms in each representative without changing its class. The
parallelogram inequality holds with $1+\delta_i$ for every $i$.
Letting $i$ tend to infinity proves the assertion by \cite{JN}.
In fact $G_{\mathcal U}=G\oplus_2 N$ isometrically, as one sees
first for constant vectors with finite support by the same deletion,
and then by density. Only a separable subspace of $N$ is needed for
the image of $V$. Apply Lemma~\ref{geom:decompose}. The converse
follows by restricting an embedding. For the last assertion use
the isomorphic descriptions of both subspaces given by that lemma.
\end{proof}

\begin{remark}
The ultrapower proof works for arbitrary ultrafilters. For a
possibly nonseparable space finitely representable in $G$, index
the embeddings by its finite-dimensional subspaces and use an
ultrafilter containing every final segment under inclusion.
The same splitting embeds that space in a reflexive sum of $G$
and a possibly nonseparable Hilbert space. Thus every admissible
sum is superreflexive.
\end{remark}

\begin{remark}
For non-Hilbertian $G$ as in Theorem~\ref{class:main}, every
non-Hilbertian subspace is ergodic in the sense of Ferenczi and
Rosendal \cite{FR}. Indeed eventual equality of binary sequences
reduces to $E_{K_\sigma}$ by $a\mapsto (j a_j)_j$. The theorem
gives the stronger reduction of the entire $K_\sigma$ model.
\end{remark}

\section{Consequences of the uniform graph estimate}\label{sec:consequences}

Throughout this section assume Theorem~\ref{graph} and make
the joint choices of Sections~\ref{sec:finish} and~\ref{sec:geometry}.
Let $C$ be the distortion bound in the Main Theorem.

\subsection{Basis and local structure questions}

\begin{theorem}\label{app:lust}
Every infinite-dimensional closed subspace of $X$ and every
infinite-dimensional quotient of $X^*$ has a normalized unconditional
basis with sign constant at most $C$. All the subspaces of $X$ and
all the quotients of $X^*$, including the finite-dimensional ones,
have local unconditional structure with constant at most $C$.
\end{theorem}

\begin{proof}
For $Y\subset X$ infinite dimensional, take an isomorphism
$T:Y\to X_A$ of distortion at most $C$. Pull back the basis and
normalize. The norm of every signed coordinate multiplier on $Y$
with multipliers of modulus at most one is at most $C$. Reflexivity
identifies a quotient $X^*/M$ isometrically with $Y^*$ for
$Y=M_\perp$. The dual of $X_A$ is isometric to the corresponding
coordinate span in $X^*$ since the coordinate projection has norm
one and the basis is shrinking. Dualizing the isomorphism proves
the quotient assertion.

Write $\operatorname{lust}(Z)$ for the least uniform bound, in the
sense of an infimum, on $\|u\|\|v\|$ in the factorizations
$F\xrightarrow{u}U\xrightarrow{v}Z$ of finite-dimensional inclusions
specified in Section~\ref{intro}.
For either infinite-dimensional space $Z$ above, let $T$ denote
its coordinate representation and $P_N$ the first $N$ coordinates
in that representation. Put $U_N=T^{-1}P_NT$. Fix a bounded
projection $P:Z\to F$ and set $R_N=I+(U_N-I)P$. Then
$R_N\to I$ in operator norm by finite dimensionality of $F$.
For large $N$ the maps $P_NT|_F$ and $R_N^{-1}T^{-1}|_{\operatorname{ran}P_N}$
factor the inclusion exactly, since $R_N|_F=U_N|_F$.
The product of norms is at most $C\|R_N^{-1}\|$.

For finite-dimensional $Y\subset X$ choose finitely many unit
functionals on $X$ which $(1+\eta)$-norm $Y$ and let $Z$ be their
common kernel. Then $Y+Z$ is closed and infinite dimensional, and
its projection onto $Y$ along $Z$ has norm at most $1+\eta$.
Compose the factorization of $Y\hookrightarrow Y+Z$ with this
projection and let $\eta\downarrow0$. This factors the identity
of $Y$ with infimum at most $C$. Dualizing gives the same bound
on $Y^*$ and restricting the identity factorization handles every
finite-dimensional inclusion there.
\end{proof}

Under the hypothesis of this section the implications for the
published questions are as follows.
\begin{enumerate}
\item The unconditional basis question, in the form of Odell's
Q4 \cite{Odell}, has a negative answer. The same two questions
about bases and local unconditional structure are stated together
in \cite[p.~257]{ACK} and \cite[p.~17]{KT2}. The local version,
discussed also in \cite[p.~350]{CK}, already fails with one bound
for the whole family of subspaces. The finite-dimensional assertion
concerns factorizations, without a uniform bound on the sign
constants of bases of finite-dimensional subspaces.
\item The stronger Hilbert space implication on p.~3 of \cite{OR}
fails by the Main Theorem. The existence question in
\cite[Remark~5.9]{OR} has an affirmative answer. Every subspace
has a complemented copy in $X$ and has an unconditional basis.
Complementable universality alone was obtained in greater generality
in \cite[Theorem~4.1]{JS}.
\item Casazza \cite[Question~4.1]{Cas} asked whether a Schauder
basis in every subspace implies the weak Hilbert property.
Proposition~\ref{geom:rate} and Theorem~\ref{app:lust} give a
negative answer even for unconditional bases.
\end{enumerate}

The symmetry condition in \cite[Question~13]{JS} is excluded
by the observation after Lemma~\ref{geom:decompose}.

\subsection{Finite powers and the countable sum}

Write $X^{(m)}=(\bigoplus_{j=1}^m X)_2$. By
Theorem~\ref{op:unique} each $X^{(m)}$ is isomorphic to $X$.
In particular, for each fixed $m$ the supremum
\[
           L_m=\sup_{Y\subset X^{(m)}}\operatorname{lust}(Y)
\]
is finite. Nevertheless $L_m\uparrow\infty$. Otherwise every
finite-dimensional subspace of $\ell_2(X)$ would have uniformly
bounded local unconditional structure by projection onto
sufficiently many initial copies, which is an arbitrarily small
perturbation of the identity on that subspace. Factoring these
finite-dimensional identities and then composing with inclusions
would give local unconditional structure in every subspace of
$\ell_2(X)$. This contradicts \cite[Corollary~4.5]{KT2}.
The same corollary shows that $\operatorname{Rad}(X)$, the closed
span in $L_2([0,1],X)$ of the vectors $r_j x$ with $r_j$ the
Rademacher functions, has a subspace without local unconditional
structure. In particular neither countable construction embeds in
$X$. The distortion of any embeddings $X^{(m)}\hookrightarrow X$
must tend to infinity, since an embedding of distortion $D$ gives
$L_m\le CD$.

\subsection{Determination by finite-dimensional subspaces}

Recall the definition of Johnson, Lindenstrauss and Schechtman
\cite[Definition~7.2]{JLS}. A separable Banach space $G$ is
determined by its finite-dimensional subspaces if
\[
             V\prec_f G,\quad G\prec_f V
             \quad\Longrightarrow\quad V\simeq G
\]
for every separable Banach space $V$. Their Conjecture~7.3 asserts
that among infinite-dimensional separable spaces this property
characterizes Hilbert space up to isomorphism.

\begin{proposition}\label{app:subfamily}
For every infinite $A\subset\mathbb N$, the space $G=X[A]$
satisfies the Main Theorem with a common distortion bound.
There are continuum many pairwise incomparable such spaces.
\end{proposition}

\begin{proof}
Every infinite-dimensional closed $Y\subset G$ has a normalized
basis of sign constant at most $C$ by Theorem~\ref{app:lust}.
Apply Theorem~\ref{seq:classification} in $G$. This gives
$Y\simeq X_B$ with $B$ contained in the blocks of $A$ and distortion
at most $(A_H C)^2$. Each $G$ is non-Hilbertian since $b(E_i)\to\infty$.
Use an almost disjoint family in \eqref{op:sets}.
\end{proof}

\begin{theorem}\label{app:jls}
Under Theorem~\ref{graph}, each $G=X[A]$ of
Proposition~\ref{app:subfamily} is determined by its finite-dimensional
subspaces. Hence there are continuum many pairwise incomparable
counterexamples to \cite[Conjecture~7.3]{JLS}.
\end{theorem}

\begin{proof}
Let $V$ be separable with $V\prec_f G$ and $G\prec_f V$.
By Proposition~\ref{class:finite}, $V$ embeds in $G$ and hence
is isomorphic to an admissible sum by Lemma~\ref{geom:decompose}.
Since $\prec_f$ is invariant under isomorphism, the same proposition
gives $G\hookrightarrow V$. Apply Proposition~\ref{app:subfamily}
to the copy of $V$ in $G$. We obtain
$G\hookrightarrow V\simeq X_B\subset G$, so Theorem~\ref{op:unique}
gives $X_B\simeq G$. If $V$ already has an unconditional basis,
Theorem~\ref{seq:classification} applied to its normalized image gives
the same $X_B$ representation without the graph estimate.
\end{proof}

\begin{proposition}\label{app:rigidity}
For each $G=X[A]$ as in Theorem~\ref{app:jls} the following
assertions hold.
\begin{enumerate}
\item Every Banach space uniformly homeomorphic to $G$ is linearly
isomorphic to $G$.
\item For every separable $V\prec_f G$ one has $G\oplus_2 V\simeq G$.
\item In the Polish coding space $\mathcal B$ of
C\'uth, Dole\v{z}al, Doucha and Kurka \cite{CDDK}, the isomorphism
class of $G$ is $G_{\delta\sigma}$ and is not $F_\sigma$.
This answers Question~1 of \cite[Section~6]{CDDK} negatively.
\end{enumerate}
\end{proposition}

\begin{proof}
Ribe's theorem \cite{Ribe} gives mutual crude finite representability
under uniform homeomorphism. The space on the other side is
separable, so Theorem~\ref{app:jls} applies. For (2) we have
$G\oplus_2 G\simeq G$ by Theorem~\ref{op:unique}, and $V$ embeds
in $G$ by Proposition~\ref{class:finite}. Hence $G\oplus_2 V$ and $G$ embed
into each other, and Theorem~\ref{app:jls} applies again. Compare
\cite[Proposition~7.13]{JLS}.

For (3), a common paving means two increasing sequences of
finite-dimensional spaces, with dense unions in the respective
spaces and uniformly bounded Banach--Mazur distances between
corresponding terms. Approximating a basis of a fixed
finite-dimensional subspace in the dense union shows that a common
paving implies mutual crude finite representability. Thus $G$ is
determined by its pavings. The upper bound follows from
\cite[Theorem~2.12]{CDDK}, and \cite[Theorem~2.10]{CDDK} excludes
$F_\sigma$ since $G$ is non-Hilbertian. Here $\mathcal B$ codes
completions of real $c_{00}$ by norms with the topology of pointwise
convergence on finitely supported rational sequences. This concerns
one isomorphism class in $\mathcal B$, whereas Theorem~\ref{class:main}
concerns a relation on $\mathcal S(G)$.
\end{proof}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text. This manuscript was completed after an extended discussion.


\begin{thebibliography}{99}

\bibitem{LLL}
N.~Alon and J.~H. Spencer,
\emph{The Probabilistic Method}, 4th ed.,
Wiley, Hoboken, NJ, 2016, Chapter~5.

\bibitem{ACK}
G.~Androulakis, P.~G. Casazza, and D.~N. Kutzarova,
\emph{Some more weak Hilbert spaces},
Canad. Math. Bull. \textbf{43} (2000), 257--267.

\bibitem{BSS}
J.~Batson, D.~A. Spielman, and N.~Srivastava,
\emph{Twice-Ramanujan sparsifiers},
SIAM J. Comput. \textbf{41} (2012), 1704--1721.

\bibitem{Cas}
P.~G. Casazza,
\emph{Some questions arising from the homogeneous Banach space problem},
Contemp. Math. \textbf{144} (1993),
doi:10.1090/conm/144/1209445. See also arXiv:math/9205207.

\bibitem{CK}
P.~G. Casazza and N.~J. Kalton,
\emph{Unconditional bases and unconditional finite-dimensional
decompositions in Banach spaces},
Israel J. Math. \textbf{95} (1996), 349--373.

\bibitem{CKU}
P.~G. Casazza and N.~J. Kalton,
\emph{Uniqueness of unconditional bases in Banach spaces},
Israel J. Math. \textbf{103} (1998), 141--175.

\bibitem{CDDK}
M.~C\'uth, M.~Dole\v{z}al, M.~Doucha, and O.~Kurka,
\emph{Polish spaces of Banach spaces: complexity of isometry and
isomorphism classes},
J. Inst. Math. Jussieu \textbf{23} (2024), 1919--1957.

\bibitem{FR}
V.~Ferenczi and C.~Rosendal,
\emph{Ergodic Banach spaces},
Adv. Math. \textbf{195} (2005), 259--282.

\bibitem{Hoeffding}
W.~Hoeffding,
\emph{Probability inequalities for sums of bounded random variables},
J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.

\bibitem{Johnson}
W.~B. Johnson,
\emph{Banach spaces all of whose subspaces have the approximation
property}, S\'eminaire d'analyse fonctionnelle, \'Ecole Polytechnique,
1979--1980, Exp.~XVI, 1--11.

\bibitem{JLS}
W.~B. Johnson, J.~Lindenstrauss, and G.~Schechtman,
\emph{Banach spaces determined by their uniform structures},
Geom. Funct. Anal. \textbf{6} (1996), 430--470.

\bibitem{JS}
W.~B. Johnson and A. Szankowski,
\emph{Hereditary approximation property},
Ann. of Math. (2) \textbf{176} (2012), 1987--2001.

\bibitem{JZ}
W.~B. Johnson and M.~Zippin,
\emph{On subspaces of quotients of $(\sum G_n)_{\ell_p}$ and
$(\sum G_n)_{c_0}$},
Israel J. Math. \textbf{13} (1972), 311--316.

\bibitem{JN}
P.~Jordan and J.~von Neumann,
\emph{On inner products in linear, metric spaces},
Ann. of Math. (2) \textbf{36} (1935), 719--723.

\bibitem{KT}
R.~A. Komorowski and N.~Tomczak-Jaegermann,
\emph{Banach spaces without local unconditional structure},
Israel J. Math. \textbf{89} (1995), 205--226.

\bibitem{KTerr}
R.~A. Komorowski and N.~Tomczak-Jaegermann,
\emph{Erratum to ``Banach spaces without local unconditional structure''},
Israel J. Math. \textbf{105} (1998), 85--92.

\bibitem{KT2}
R.~A. Komorowski and N.~Tomczak-Jaegermann,
\emph{Subspaces of $\ell_2(X)$ and $\operatorname{Rad}(X)$ without
local unconditional structure},
Studia Math. \textbf{149} (2002), 1--21.

\bibitem{MSS}
A.~W. Marcus, D.~A. Spielman, and N.~Srivastava,
\emph{Interlacing families II. Mixed characteristic polynomials
and the Kadison--Singer problem},
Ann. of Math. (2) \textbf{182} (2015), 327--350.

\bibitem{Odell}
E.~Odell,
\emph{The homogeneous Banach space problem},
in \emph{Analysis and Logic}, Cambridge University Press, Cambridge,
2003, 252--253, doi:10.1017/CBO9781107360006.038.

\bibitem{OR}
T.~Oikhberg and C. Rosendal,
\emph{Subspace structure of some operator and Banach spaces},
J. Log. Anal. \textbf{3} (2011), Paper No.~2, 1--31.

\bibitem{Ribe}
M.~Ribe,
\emph{On uniformly homeomorphic normed spaces},
Ark. Mat. \textbf{14} (1976), 237--244.

\bibitem{Ros}
C.~Rosendal,
\emph{Cofinal families of Borel equivalence relations and quasiorders},
J. Symbolic Logic \textbf{70} (2005), 1325--1340.

\bibitem{RV}
M.~Rudelson and R.~Vershynin,
\emph{Hanson--Wright inequality and sub-gaussian concentration},
Electron. Commun. Probab. \textbf{18} (2013), no.~82, 1--9.

\end{thebibliography}
\end{document}